\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=25mm,top=22mm,bottom=22mm,footskip=15pt,headheight=14pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs,tabularx}
\definecolor{ink}{HTML}{17384C}
\definecolor{accent}{HTML}{14685F}
\usepackage{titlesec,needspace,enumitem}
\usepackage{tikz-cd}
\usepackage{amsmath,amssymb,amsthm,amscd,mathtools,microtype}
\usepackage{xcolor,titlesec,fancyhdr,needspace}
\usepackage{tikz-cd}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{9pt}{4pt}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={A non-$\mathbb{A}^1$ Grothendieck-Riemann-Roch formula for singular schemes}]{hyperref}
\newcommand{\labelled}[1]{\par\addvspace{4pt}\needspace{2\baselineskip}\noindent{\bfseries\color{accent}#1.}\enspace}
\renewcommand{\sectionmark}[1]{\markright{\thesection.\enspace #1}}
\renewcommand{\subsectionmark}[1]{}
\renewcommand{\headrulewidth}{0.3pt}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}}
\setlist[enumerate]{itemsep=2pt,parsep=1pt,topsep=3pt}
\begin{document}
%\pdfbookmark[1]{Gersten injectivity and exactness}{title}
\title[]{A non-$\mathbb{A}^1$ Grothendieck-Riemann-Roch formula for singular schemes}

\author{Fangzhou Jin}
\date{\today}

\address{School of Mathematical Sciences\\
Key Laboratory of Intelligent Computing and Applications (Ministry of Education)\\
Tongji University\\
Siping Road 1239\\
200092 Shanghai\\
China}
\email{\href{mailto:fangzhoujin@tongji.edu.cn}{fangzhoujin@tongji.edu.cn}}
\urladdr{\url{https://fangzhoujin.github.io/}}

\begin{abstract}
We prove a Grothendieck-Riemann-Roch formula between algebraic K-theory and non-$\mathbb{A}^1$ motivic cohomology, for proper quasi-smooth morphisms of derived schemes without regularity assumptions. The formula in its bivariant form generalizes previous work of SGA6, Riou, Navarro and Navarro-Navarro, as well as the Borel-Moore variant of Baum-Fulton-MacPherson and D\'eglise. The proof makes crucial use of Tang's construction of Gysin morphisms on non-$\mathbb{A}^1$ motivic spectra of Annala-Hoyois-Iwasa.
\end{abstract}

\maketitle
\newtheorem{mainthm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\Vect}{\mathrm{Vect}}
\newcommand{\spfl}{\mathrm{spl}}
\newcommand{\cB}{\mathcal B}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\eul}{\operatorname{eu}}
\newcommand{\MGL}{\mathrm{MGL}}
\newcommand{\Sys}{\operatorname{Sys}}
\newcommand{\Dia}{\mathcal D}
\newcommand{\act}{\diamond}
\newcommand{\Tr}{\operatorname{Tr}}
\definecolor{ink}{HTML}{17384C}
\definecolor{teal}{HTML}{07635E}
%\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
%pdftitle={Grothendieck-Riemann-Roch in MS for oriented motivic spectra}]{hyperref}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink}Non-$\mathbb{A}^1$ GRR formula for singular schemes}
\fancyhead[R]{\small\sffamily\color{teal}\nouppercase{\rightmark}}
\renewcommand{\sectionmark}[1]{\markright{\thesection.\enspace #1}}
\renewcommand{\subsectionmark}[1]{}
\fancyfoot[C]{\small\color{ink}\thepage}
\renewcommand{\headrulewidth}{.3pt}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{10pt}{5pt}
\newtheoremstyle{main}{6pt}{4pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.45em}{}
\newcommand{\point}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\MS}{\mathrm{MS}}
\newcommand{\one}{\mathbf 1}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\kk}{\mathbf K}
\newcommand{\HH}{\mathrm H\mathbb Q}
\newcommand{\PH}{\mathrm{P}\HH}
\newcommand{\cO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\pq}{\mathcal P}
\newcommand{\td}{\operatorname{Td}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tw}[1]{\langle #1\rangle}
\newcommand{\iso}{\xrightarrow{\sim}}
\newcommand{\sh}{\sharp}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\TC}{\mathrm{TC}}
\newcommand{\THH}{\mathrm{THH}}
\newcommand{\tc}{\mathrm{tc}}
\newcommand{\Fil}{\mathrm{Fil}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\RR}{\mathrm R}
\newcommand{\rk}{\operatorname{rk}}
\setlength{\parindent}{0pt}
\setlength{\parskip}{2.25pt plus .5pt minus .5pt}
\setlength{\emergencystretch}{1.4em}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}}
\raggedbottom
%\begin{document}
\thispagestyle{plain}

\section{Main theorem and examples}\label{sec:intro}
All schemes are quasi-compact and quasi-separated (qcqs) derived
schemes, and fiber products are derived. Fix any such base scheme
\(S\). Write \(\MS(S)\) for the Nisnevich category of
\(\PP^1\)-stable motivic spectra over \(S\) with elementary
blowup excision. For \(E\in\MS(S)\) and \(p:X\to S\), write
\(E_X=p^*E\) and set
\[
 T=(\PP^1,\infty),\qquad E\tw a=T^{\otimes a}\otimes E=E(a)[2a],
 \qquad E^{b,a}(X)=[\one_X,E_X(a)[b]]_{\MS(X)}.
\]
We use the geometric convention for the Thom functor. For a
vector bundle \(V\), projective bundles parametrize lines and
\[
             \Th(V)=\PP(V\oplus\cO)/\PP(V).
\]
On perfect complexes \(\Th\) is the symmetric monoidal functor
from the \(K\)-theory space to invertible spectra obtained by
applying the quotient convention of \cite[\S7]{CF} to the
\emph{dual} complex. Thus \(\Th(-V)=\Th(V)^{-1}\).
Equalities of individual maps are in the homotopy category.
We form diagrams and limits in the underlying \(\infty\)-categories.

For a separated \(S\)-map \(g:V\to W\) classically locally of
finite type write
\[
 E^{\rm BM}_{m,n}(V/W)
   =[g_!\one_V,E_W(-n)[-m]]_{\MS(W)}.
\]
We use the bivariant product of Section~\ref{sec:orient},
in the order \(X\to Y\to S\). In particular a class over \(Y\)
acts on Borel--Moore homology over \(S\).

\begin{theorem}[Bivariant Riemann--Roch]\label{thm:change}
Let \(f:X\to Y\) be a proper quasi-smooth map of derived \(S\)-schemes,
\(T_f=L_{X/Y}^\vee\) and \(d=\rk T_f\). Work separately on the
open and closed rank loci if necessary. For each oriented commutative
ring object \(E\) in \(\mathrm h\MS(S)\) the oriented sphere trace
defines a fundamental class
\(\eta_f^E\in E^{\rm BM}_{2d,d}(X/Y)\) by \eqref{eq:biveta},
independent of presentations,
stable under derived base change and satisfying
\(\eta_{gf}^E=\eta_f^E\cdot\eta_g^E\) for composable such maps.
For any unital ring map \(\varphi:E\to F\) between these objects,
\begin{equation}\label{eq:bivmain}
 \boxed{\quad \varphi_*(\eta_f^E)
       =\td_\varphi(T_f)\cap\eta_f^F .\quad}
\end{equation}
The orientations may differ. Here \(\td_\varphi\) is the inverse
Thom ratio of Section~\ref{sec:orient}.
\end{theorem}

\Needspace{12\baselineskip}
\point{Cohomological pushforward}
Extend \(\eta_f^E\) by \(E_Y\)-linearity using proper projection.
This gives the trace \(G_f^E\) and the commutative square in
\(\mathrm h\MS(Y)\)
\begin{equation}\label{eq:navarro}
\begin{tikzcd}[column sep=6em,row sep=2.4em]
 f_*E_X \arrow[r,"G_f^E"]
 \arrow[d,swap,"{f_*(m_{\td_\varphi(T_f)}\,\varphi_X)}"]
 & E_Y\tw{-d} \arrow[d,"{\varphi_Y\tw{-d}}"]\\
 f_*F_X \arrow[r,swap,"G_f^F"] & F_Y\tw{-d}.
\end{tikzcd}
\end{equation}
Here \(m_u\) is multiplication by \(u\). On \(z\in E^{b,a}(X)\)
we obtain
\[
 \boxed{\quad
 \varphi(f_*^E z)=f_*^F\big(\td_\varphi(T_f)\,\varphi(z)\big)
       \quad\text{in } F^{b-2d,a-d}(Y).\quad}
\]

\point{Borel--Moore pullback}
For \(Y\to S\) separated and classically locally of finite type
put \(f_E^!b=\eta_f^E\cdot b\). Multiplying \eqref{eq:bivmain}
on the right by \(\varphi_*b\) gives, for every
\(b\in E^{\rm BM}_{m,n}(Y/S)\),
\begin{equation}\label{eq:bmpull}
 \boxed{\quad
 \varphi_*(f_E^!b)=\td_\varphi(T_f)\cap f_F^!(\varphi_*b)
       \quad\text{in } F^{\rm BM}_{m+2d,n+d}(X/S).\quad}
\end{equation}
Ordinary Borel--Moore pushforward commutes with coefficient
change for every proper map. Theorem~\ref{thm:khancompare}
identifies the Thom-twisted sphere trace after closed--open
excision with Khan's fundamental class, before choosing an
orientation.

\Needspace{19\baselineskip}
\subsection{The Chern character and earlier Riemann--Roch formulas}\label{sec:introchern}

\begin{corollary}[Grothendieck--Riemann--Roch for the Chern character]\label{thm:kgrr}
Let \(f:X\to Y\) be any proper quasi-smooth morphism of qcqs
derived schemes. Put \(T_f=L_{X/Y}^{\vee}\) and \(d=\rk T_f\),
working separately on the open and closed rank loci of \(X\)
if necessary. Write
\(\kk\) for the spectrum of nonconnective algebraic \(K\)-theory,
\(H=\HH=\kk_\Q^{(0)}\) for rational motivic cohomology, and
\(H_m(W)=\bigoplus_{a\in\Z}H^{2a-m,a}(W)\).
For every \(m\in\Z\) the following square commutes.
\begin{equation}\label{eq:main}
\begin{tikzcd}[column sep=5em,row sep=2.4em]
 K_m(X) \arrow[r,"\RR f_*"] \arrow[d,swap,"{\td(T_f)\,\ch_X}"]
 & K_m(Y) \arrow[d,"\ch_Y"]\\
 H_m(X) \arrow[r,swap,"f_*^H"] & H_m(Y)
\end{tikzcd}
\end{equation}
Here \(\RR f_*\) is induced by derived direct image of perfect
complexes, \(\td(L)=x/(1-e^{-x})\) for \(x=c_1^H(L)\), and
\(f_*^H\) lowers weight by \(d\) and degree by \(2d\).
For perfect complexes \(\td\) is given by \eqref{eq:todd}.
Proposition~\ref{prop:bouis} identifies the groups \(H^{b,a}\)
with Bouis's rational motivic cohomology. The square
\eqref{eq:main} is the periodic form of Theorem~\ref{thm:change}
for the Chern character from \(\kk\) to periodized rational
motivic cohomology.
\end{corollary}

\point{Predecessors and scope}
Corollary~\ref{thm:kgrr} extends and unifies several earlier
Riemann--Roch formulas. In degree zero it recovers the rational
\(\gamma\)-filtration formula of SGA~6 for projective complete
intersections over a quasi-compact target with an ample line bundle
\cite[Exp.~VIII, Prop.~3.2 and Th.~3.6]{SGA6}. We give the comparison
in Section~\ref{sec:elementary}. Riou proves the spectrum-level
formula for smooth projective morphisms of smooth schemes over a
perfect field \cite[Th.~6.3.1]{Riou}.

A.~Navarro deduces the classical formula for smooth quasi-projective
varieties over a field by changing the direct image
\cite[\S3, p.~13 of the preprint]{NavG}.
His change of orientation for projective lci morphisms between
finite-dimensional noetherian schemes gives the higher formula for
homotopy invariant \(K\)-theory \(KH\) and Beilinson cohomology \cite[Ths.~3.5 and 3.10]{Nav}.
A.~Navarro and J.~Navarro treat proper maps between smooth schemes
over a finite-dimensional noetherian base, with the higher Chow
group formula over a Dedekind domain
\cite[Th.~3.4 and Cor.~3.6]{NN}.

For a proper \(B\)-map \(f\) between smooth \(B\)-schemes,
\(T_f=T_{X/B}-f^*T_{Y/B}\) and projection give the two-sided formula
\[
   \td(T_{Y/B})\,\ch(\RR f_*x)
         = f_*^H\big(\td(T_{X/B})\,\ch(x)\big).
\]
On regular noetherian schemes the coefficients agree with \(KH\) and Beilinson cohomology
\cite[Remark 9.12]{AHI}. On singular schemes the distinction matters,
as the example in Section~\ref{sec:elementary} illustrates.
Here we use \(K(\Perf)\) and allow derived schemes and proper
quasi-smooth maps without a global smooth factorization.
Tor-independent classical squares remain classical.

For the \(\A^1\)-invariant Gysin construction see D\'eglise, Jin
and Khan \cite[Ths.~3.3.2, 4.2.1 and \S4.3.3(iii)]{DJK}.
Their fundamental classes for smoothable lci morphisms give,
in particular, the cohomological pushforward for proper such maps.

\point{Borel--Moore homology and singular schemes}
Proposition~\ref{prop:module} makes Borel--Moore homology
a module over cohomology in \(\MS\). After \(\A^1\)-localization,
Theorem~\ref{thm:khancompare} recovers the proper quasi-smooth
scheme case of \cite[Th.~3.23 and Cor.~3.25]{KhanBM}.
Compare also D\'eglise's bivariant formula \cite[\S3.3]{Deg}.
Over a field the Borel--Moore theory of homotopy invariant
\(K\)-theory computes \(G\)-theory \cite[Cor.~3.3.7]{JinG}.
Corollary~\ref{cor:khanch} applies the localized class identity to
all such classes, even on singular schemes.

Baum--Fulton--MacPherson construct a transformation
\(\tau_Z:G_0(Z)\to A_*(Z)_\Q\) on classical quasi-projective
schemes, natural for proper maps \cite[Ch.~II]{BFM}.
Corollary~\ref{thm:kgrr} starts with perfect complexes.
Proposition~\ref{prop:bfm} compares the two formulas via
the Cartan map to coherent classes. For quasi-smooth schemes
over an algebraically closed field with quasi-projective
truncations, capping with the virtual class converts the
cohomological pushforward into proper pushforward on Chow homology.

\point{Construction in \(\MS\)}
Our starting point is Tang's \(\PP^1\)-motivic Gysin
map for quasi-smooth closed immersions. Tang constructs it by
compactified deformation to the normal cone, proves its normalization
on zero sections and establishes the composition formula for two
immersions \cite[Construction 3.1, Remark 3.2 and Theorems 3.10 and 3.17]{Tang}.
In Section~\ref{sec:closed} we use his deformation and normalization
to construct the Thom-twisted trace over the ambient scheme.

\Needspace{16\baselineskip}
\subsection{Adams operations and further examples}\label{sec:earlyexamples}

\begin{corollary}[Adams--Riemann--Roch]\label{thm:adams}
Let \(f:X\to Y\) be a proper quasi-smooth morphism of qcqs derived
schemes. For \(0\ne k\in\Z\), let \(\psi^k\) be the stable Adams
operation on \(\kk[1/k]\). For \(m\in\Z\) and \(x\in K_m(X)[1/k]\),
\begin{equation}\label{eq:arr}
 \boxed{\quad
   \psi^k(\RR f_*x)=
     \RR f_*\!\left(\theta^k(L_{X/Y})^{-1}\psi^k(x)\right)
           \quad\text{in }K_m(Y)[1/k].\quad}
\end{equation}
Here \(\theta^k\) is multiplicative for exact triangles of perfect
complexes. On a line \(L\) it is \(P_k([L])\), where
\(P_k(t)=(1-t^k)/(1-t)\in\Z[t,t^{-1}]\).
The formula also holds for the relative groups and supports of
Corollary~\ref{cor:support}, with \(k\) inverted throughout.
\end{corollary}

\point{How Corollary~\ref{thm:adams} follows from Theorem~\ref{thm:change}}
Take \(S=Y\), \(E=F=\kk[1/k]\) with the usual orientation,
and \(\varphi=\psi^k\). In periodic coordinates the Euler
class of a line \(L\) is \(1-[L^\vee]\), and
\[
 \psi^k(1-[L^\vee])
       =(1-[L^\vee])\,P_k([L^\vee]).
\]
Applying \eqref{eq:series} on the universal line gives the
periodic Thom ratio \(\theta^k(L^\vee)\).
Section~\ref{sec:character} extends this calculation to perfect
complexes \(W\) of rank \(r\). The graded ratio is
\(k^{-r}\theta^k(W^\vee)\). Restoring the period \(\beta^r\)
contributes \(k^r\) since \(\psi^k(\beta)=k\beta\).
Theorem~\ref{thm:change} uses the \emph{inverse} periodic ratio,
so the correction is
\[
   \td_{\psi^k}(T_f)
       =\theta^k(T_f^\vee)^{-1}=\theta^k(L_{X/Y})^{-1}.
\]
Theorem~\ref{thm:integral} identifies both periodic \(K\)-theory
pushforwards with \(\RR f_*\). Substitution in \eqref{eq:navarro}
gives \eqref{eq:arr} without rationalizing.

\Needspace{10\baselineskip}
\begin{example}[Integral duality in \(K\)-theory]\label{ex:introdual}
Taking \(k=-1\) in Corollary~\ref{thm:adams} gives, for \(x\in K_m(X)\),
\[
   (\RR f_*x)^\vee=(-1)^d\RR f_*\big([\det L_{X/Y}]\,x^\vee\big).
\]
For an effective Cartier divisor \(i:D\hookrightarrow Y\),
the cotangent complex is \(\cO_D(-D)[1]\), so the correction
is \(-[\cO_D(D)]\). At \(x=1\) this reads
\[
       (i_*1)^\vee=1-[\cO_Y(D)]=-i_*[\cO_D(D)] .
\]
Indeed, dualize the class of the two-term resolution of
\(\cO_D\) and use the divisor sequence twisted by \(\cO_Y(D)\).
See Corollary~\ref{cor:dual} for all degrees.
\end{example}

\Needspace{11\baselineskip}
\begin{example}[The virtual Hirzebruch genus]\label{ex:introhirz}
The change of orientation in Proposition~\ref{prop:hirz} gives
\[
 (1+y)^d\Phi_y(f_*^{\MGL}z)
       =\RR f_*\big(\lambda_y(L_{X/Y})\,\Phi_y(z)\big).
\]
For \(\pi:\PP^1_k\to\Spec k\) over a field and \(z=1\),
we have \(\lambda_y(L_\pi)=1+y[\cO(-2)]\).
Since \(\chi(\cO)=1\) and \(\chi(\cO(-2))=-1\), we get
\[
       \chi_y^{\rm vir}(\PP^1_k)
         =(1+y)\Phi_y(\pi_*^{\MGL}1)=1-y .
\]
\end{example}

\Needspace{12\baselineskip}
\begin{example}[Landweber--Novikov operations]\label{ex:introln}
For the first operation \(S_1\) on algebraic cobordism,
Theorem~\ref{thm:LN} gives
\[
    S_1(f_*^{\MGL}z)=f_*^{\MGL}
             \big(S_1(z)+c_1^{\MGL}(L_{X/Y})\,z\big).
\]
Take the zero section \(s:Y\hookrightarrow\operatorname{Tot}_Y(L)\)
of a line bundle. Then \(L_s=L^\vee[1]\) and \(S_1(1)=0\).
Writing \(x(L)=-c_1^{\MGL}(L^\vee)\) for the geometric Euler
class, we obtain
\[
             S_1(s_*^{\MGL}1)=s_*^{\MGL}x(L).
\]
\end{example}

\Needspace{15\baselineskip}
\begin{example}[Filtered cyclotomic transfer]\label{ex:introtc}
Theorem~\ref{thm:TC} identifies the geometric and categorical
transfers on \(p\)-completed topological cyclic homology
\(\TC_p\). For \(\pi:\PP^1_Y\to Y\) put
\(F^a=\Fil^a\TC_p(Y)\) and let \(\iota_a:F^a\to F^{a-1}\)
be the transition. In the projective bundle decomposition
the filtered transfer is
\[
     \Fil^a\TC_p(\PP^1_Y)\simeq F^a\oplus F^{a-1}
             \longrightarrow F^{a-1},\qquad
                      (u,v)\longmapsto\iota_a(u)+v .
\]
The two generators lift \(1\) and the trace of
\(1-[\cO(-1)]\), both of which integrate to \(1\).
On the associated graded only \(v\) survives, giving the
syntomic Gysin map. The full linear system lifts uniquely.
For a single map this holds between smooth schemes over a
common base. At every prime and in every virtual dimension
there are projective quasi-smooth examples with at least \(p\)
distinct filtered homotopy classes of lifts
(Propositions~\ref{prop:tcsingle} and \ref{prop:tcstrong}).
\end{example}

\subsection{Proof strategy}
All dependence on the orientation occurs in the Thom isomorphism.
The geometric problem is to construct one map
\[
             \Tr_f:f_*\Th(T_f)\longrightarrow\one_Y .
\]
To pass from closed immersions to proper quasi-smooth maps we use
graphs of local embeddings. Gluing them requires coherent composition
along flags of arbitrary length on the intersections.
Proposition~\ref{prop:system} constructs these homotopies by
applying Theorem~\ref{thm:detect} to the consecutive blocks of
a subdivided flag.
Theorems~\ref{thm:proper} and \ref{thm:compose} construct
the trace and prove transitivity by using the same graph for a map
and its composite. Together with the Thom calculation in
Section~\ref{sec:orient}, these two results prove
Theorem~\ref{thm:change} without using Adams operations.

Theorem~\ref{thm:integral} identifies the \(K\)-theory trace
with derived direct image. The zero-section comparison extends to
perfect complexes by group completion. To compare the two given
systems on all closed flags, Lemma~\ref{lem:pathdetect} computes
paths by an end and Theorem~\ref{thm:detect} detects them on
split flags. With this identification,
Theorem~\ref{thm:change} applied to the Chern character and
to \(\psi^k\) gives Corollaries~\ref{thm:kgrr} and
\ref{thm:adams}, respectively, in Section~\ref{sec:character}.
Section~\ref{sec:elementary} gives a second proof for
projective-space embeddings. Section~\ref{sec:chow} extends it
to all proper quasi-smooth maps by descending the Adams formula
and recovering the weight shift.
Sections~\ref{sec:examples} and \ref{sec:tc} develop the
further examples above.

Independently, Theorem~\ref{thm:excision} characterizes
\(\A^1\)-invariance by closed--open Borel--Moore localization
for closed immersions with quasi-compact open complement.
It suffices to test zero sections of trivial lines over smooth
schemes. The same argument compares Borel--Moore modules
without a smooth presentation (Corollary~\ref{cor:bmcompare}).
In Section~\ref{sec:khan} we deform the finite diagram of
charts from Section~\ref{sec:charts}. Its special fiber reduces
the comparison with Khan to flags of vector subbundles.
After exceptional direct image to the line over the target,
closed--open localization and homotopy invariance recover the
comparison at \(1\).

\labelled{Acknowledgments}
The author would like to thank Nanjun Yang for raising the question, and Jin Cao, Fr\'ed\'eric D\'eglise, Adeel Khan, Alberto Navarro and Longke Tang for helpful discussions. He is supported by the National Natural Science Foundation of China Grant Nr.12471014.

\labelled{AI disclosure}
The basic ideas to work on the subject as well as the formulation of the main theorems are due to human, while the text is primarily generated by commercially available versions of large language models (LLMs). The author assumes full responsibility for the mathematical statements, proofs, and references.

\section{The orientation calculation}\label{sec:orient}

\point{Thom classes of perfect complexes}
For a perfect complex \(W\) of rank \(r\) use the orientation in the form
\[
         t_E(W):E_X\tw{-r}\iso \Th(-W)\otimes E_X .
\]
For clarity, in the quotient convention this is the Thom class of
\(W^\vee\). To construct it for a perfect complex take the
tautological morphism from the Thom invertible of the rank-zero
class \(W^\vee-r[\cO]\) to \(\MGL_X\) in the colimit of
\cite[\S7]{CF}, then use the orientation
\(\MGL_X\to E_X\) of \cite[Theorem 7.5]{CF}.
Untwisting and extending by multiplication gives the displayed
map. It is invertible by multiplication with the opposite virtual
class. Indeed direct sum in the colimit induces the multiplication
of \(\MGL\), and the zero class gives its unit. This proves
multiplicativity and naturality on perfect classes without a
global resolution by vector bundles. The classes on bundles are
the usual ones by \cite[Proposition 7.4]{CF}.

\point{The correction}
Let \(\gamma_\varphi(W)\in F^{0,0}(X)^\times\) be the ratio of
the image Thom class to the given one. Thus
\[
 (\Th(-W)\otimes\varphi_X)t_E(W)
       =t_F(W)\,m_{\gamma_\varphi(W)}\,\varphi_X\tw{-r}.
\]
Indeed after extension of the image class by \(F\)-multiplication,
the Thom isomorphism for \(F\) identifies it with a unique scalar.
The scalar is multiplicative and invertible by using \(-W\).
Set \(\td_\varphi(W)=\gamma_\varphi(W)^{-1}\).
In the geometric Euler coordinate
\(x=\eul_F(L)=-c_1^F(L^\vee)\), if
\(\varphi(\eul_E(L))=\Psi_\varphi(x)\), then
\begin{equation}\label{eq:series}
            \td_\varphi(L)=x/\Psi_\varphi(x).
\end{equation}
For ordinary graded orientations \(\Psi_\varphi(x)=x+O(x^2)\).
To prove the formula, pull back along the zero section for the
universal line. Multiplication by \(x\) is injective in the
power series ring of \cite[Theorem 6.3]{CF}. The Euler sign is
\cite[(6.2)]{CF}. This division therefore takes place universally,
even when the particular Euler class on \(X\) is a zero divisor.
For periodic coordinates the linear coefficient may be a unit
other than one if the periods differ.

\point{Composition of bivariant classes}
Let \(X\xrightarrow f Y\xrightarrow q S\) be separated and
classically locally of finite type. Write \(E[u]\) temporarily
for a specified shift and Tate twist, with \(u=(-m,-n)\)
meaning \(E(-n)[-m]\). Given \(\alpha:f_!\one_X\to E_Y[u]\)
and \(\beta:q_!\one_Y\to E[v]\), define \(\alpha\cdot\beta\) by
\begin{equation}\label{eq:bivprod}
 (qf)_!\one_X\xrightarrow{q_!\alpha}q_!E_Y[u]
 \simeq E[u]\otimes q_!\one_Y
 \xrightarrow{1\otimes\beta} E[u]\otimes E[v]
 \xrightarrow{\mu}E[u+v].
\end{equation}
The same formula uses any terminal base. For a triple product
both parenthesizations move the first two coefficient factors
outside the remaining direct images by projection, then multiply
the three factors in their original order. This proves associativity
by the projection formula for composites. The unit for the identity
is the ring unit. Left multiplication by a cohomology class
is the cap action, and applying a unital ring map preserves the
product. We use \cite[Cor.~4.30 and Prop.~4.32]{Zhang} throughout.

\begin{proof}[Proof of Theorem~\ref{thm:change} and its two consequences given Theorems~\ref{thm:proper} and \ref{thm:compose}]
Let \(\iota_E:\one_X\to E_X\) be the unit. Define
\[
 w_E(f)=
 \big(t_E(-T_f)\tw{-d}\big)\iota_E:
 \one_X\longrightarrow\Th(T_f)\otimes E_X\tw{-d}.
\]
Apply the sphere trace with coefficients by projection. Under
\(f_!\simeq f_*\) this defines
\begin{equation}\label{eq:biveta}
 \eta_f^E:\ f_!\one_X
 \xrightarrow{f_!w_E(f)}
 f_!(\Th(T_f)\otimes E_X)\tw{-d}
 \xrightarrow{\Tr_f(E_Y)\tw{-d}} E_Y\tw{-d}.
\end{equation}
The unit and derived base change follow from normalization
and base change of the trace and Thom classes.
For \(X\xrightarrow{f}Y\xrightarrow{g}Z\) the cotangent triangle
identifies the twist for \(gf\) with those for \(f\) and
\(f^*T_g\), ordered as in \eqref{eq:compose}.
Thom multiplicativity identifies \(w_E(gf)\) with their product.
Move the pulled-back factor \(w_E(g)\) past the inner trace by
projection and use \eqref{eq:transitive}. The resulting composite
is precisely \eqref{eq:bivprod} for \(\eta_f^E,\eta_g^E\).

Coefficient change commutes with the second arrow in
\eqref{eq:biveta}. On the first it contributes
\(\gamma_\varphi(-T_f)=\td_\varphi(T_f)\), acting on \(X\)
before the trace. This proves \eqref{eq:bivmain}. For a closed
immersion the factor is \(\td_\varphi(N_f)^{-1}\), and for an
orientation-preserving map it is one.

Extending \eqref{eq:biveta} by multiplication, that is, applying
\(\id\otimes\eta_f^E\) to \(E_Y\otimes f_!\one_X\) and then
multiplying, gives
\begin{equation}\label{eq:oriented}
 G_f^E:f_*E_X
   \xrightarrow{\, f_* (t_E(-T_f)\tw{-d})\,}
 f_*(\Th(T_f)\otimes E_X)\tw{-d}
   \xrightarrow{\,\Tr_f(E_Y)\tw{-d}\,} E_Y\tw{-d}.
\end{equation}
The cap action on the class extends to precomposition by
\(f_*m_u\). Hence the same extension using \(\varphi_Y\) on the
free factor gives \eqref{eq:navarro}. Taking sections gives
the stated cohomological equality. This construction gives
the projection formula and
\(G_{gf}^E=(G_g^E\tw{-d_f})\circ g_*G_f^E\).
For periodic coefficients the Thom isomorphisms absorb the shifts
using the chosen periods.

Finally
\[
 \varphi_*(\eta_f^E\cdot b)=
   (\td_\varphi(T_f)\cap\eta_f^F)\cdot\varphi_*b
   =\td_\varphi(T_f)\cap(\eta_f^F\cdot\varphi_*b).
\]
This proves \eqref{eq:bmpull} for arbitrary \(b\).
Proper pushforward precomposes with the pullback unit under
proper comparison, so commutes with postcomposition by
\(\varphi\).
\end{proof}

\Needspace{14\baselineskip}
\point{Borel--Moore homology as a module}
Let \(p:X\to S\) be separated and classically locally of finite
type. Use \(p_!\dashv p^!\) in \(\MS\) as in
\cite[Th.~1.1, Cor.~4.30 and Prop.~4.32]{Zhang}.
For a commutative ring \(E\) put
\[
 \mathsf C_E(X)=p_*E_X,\qquad
 \mathsf B_E(X/S)=p_*p^!E
       \simeq\underline{\operatorname{Hom}}_S(p_!\one_X,E).
\]
The equivalence is adjunction and projection. Thus
\(E^{\rm BM}_{m,n}(X/S)=[p_!\one_X,E(-n)[-m]]\).
For proper \(p\) one can replace \(p_!\) by \(p_*\).

\begin{proposition}[Cap product]\label{prop:module}
The object \(\mathsf B_E(X/S)\) is a module over
\(\mathsf C_E(X)\). Change of coefficients is semilinear, and
for \(p=qf\) with \(f:X\to Y\) proper, proper covariance
satisfies the projection formula
\[
 f_*^{\rm BM}(f^*z\cap b)=z\cap f_*^{\rm BM}b .
\]
More generally \(E^{r,a}(X)\) acts by lowering the homological
indices by \((r,a)\). For rings in the homotopy category these are
module identities there. For commutative algebras in the
underlying \(\infty\)-category the modules are coherent.
\end{proposition}
\begin{proof}
The \(E_X\)-action on \(p^!E\) is adjoint to
\[
 p_!(p^*E\otimes p^!E)\simeq E\otimes p_!p^!E
       \xrightarrow{1\otimes\epsilon}E\otimes E
       \xrightarrow{\mu}E .
\]
Equivalently, the projection formula makes \(p_!\) linear
over \(\MS(S)\), so its right adjoint is lax linear.
Taking mates of the projection isomorphisms for finite products
gives the action above with one counit for every arity.
Pasting of mates gives the module identities and naturality
in \(E\). Apply the lax monoidal \(p_*\). Proper covariance is
\(q_*(f_*f^!q^!E\to q^!E)\). This counit is \(E_Y\)-linear
by the same formula and composition of counits, giving the claim.
\end{proof}

\point{The fundamental class}
For \(p\) proper quasi-smooth of virtual dimension \(e\),
the adjoint of \(G_p^E\) is \(E_X\)-linear by \eqref{eq:oriented}
and projection. Its value at \(1\) is
\([X/S]_E=\eta_p^E\) of \eqref{eq:biveta}. Hence for
\(z\in E^{b,a}(X)\) the cap product is represented by
\[
 p_*\one_X\xrightarrow{p_*z}p_*E_X(a)[b]
          \xrightarrow{G_p^E(a)[b]} E(a-e)[b-2e].
\]
Precomposing \eqref{eq:navarro} with \(p_*z\) gives
\[
 \varphi_*(z\cap[X/S]_E)=
   \bigl(\td_\varphi(T_p)\,\varphi(z)\bigr)\cap[X/S]_F .
\]
For \(p=qf\) with \(q,f\) proper quasi-smooth,
transitivity gives
\[
 f_*^{\rm BM}(z\cap[X/S]_E)=(f_*^E z)\cap[Y/S]_E .
\]
Indeed precompose the displayed representative with the unit
\(q_*\one_Y\to q_*f_*\one_X\) and factor \(G_p^E\) through
\(q_*G_f^E\). Change of coefficients commutes with proper
covariance by postcomposition. The Todd factor measures the
change of fundamental class. No cap product isomorphism is required.

\point{The homotopy invariant module}
Write \(L_X:\MS(X)\rightleftarrows\mathrm{SH}(X):R_X\)
for \(\A^1\)-localization and its fully faithful right adjoint
\cite[Conventions]{AHI}. One may also take Borel--Moore homology in
\(\mathrm{SH}\) and retain the action of the original theory.
Indeed \(L_X E_X\simeq p^*_{\mathrm{SH}}L_SE\), since pullback
preserves the generating affine-line equivalences. Thus
\[
             R_X(p^!_{\mathrm{SH}}L_SE)
\]
is an \(E_X\)-module by the preceding construction in
\(\mathrm{SH}\), lax monoidality of \(R_X\) and restriction
along \(E_X\to R_XL_X E_X\). Its sections compute the
homotopy invariant Borel--Moore groups by adjunction. The same
argument gives the projection formula for this module.
Corollary~\ref{cor:bmcompare} identifies it with \(p^!E\)
when \(E\) is \(\A^1\)-local over \(S\).

\Needspace{10\baselineskip}
\begin{remark}[A limitation for additive operations]
The multiplicativity condition cannot simply be dropped.
Take the periodized rational motivic spectrum \(P H\) of
Section~\ref{sec:character}. Projection onto weight zero followed by
inclusion preserves the unit as a class. Over a field
let \(p:\PP^1\to\Spec k\) and view \(h=c_1^H(\cO(1))\) as a
periodic class. The periodized trace sends \(h\) to \(1\)
by Section~\ref{sec:elementary}. The endomorphism kills \(h\)
and fixes \(1\), so no multiplier after applying the endomorphism
on the source can make this square commute.
\end{remark}

\section{Exchange and twisted direct image}\label{sec:exchange}
For a smooth map \(p\) use \(p_\sh\dashv p^*\) with counit
\(\epsilon_p\). We use smooth base change and projection for
\(p_\sh\), and derived proper base change and projection for
\(f_*\) from \cite[Theorems 4.24--4.26, Corollary 4.30 and
Proposition 4.32]{Zhang}. The smooth--proper mate below will be
used on diagrams, so we specify the map.

\begin{lemma}[Smooth and proper exchange]\label{lem:exchange}
In a cartesian square
\[
 \begin{CD}
 D @>{g}>> M\\
 @V{q}VV @VV{p}V\\
 X @>{f}>> Y
 \end{CD}
 \qquad (p\text{ smooth},\ f\text{ proper}),
\]
the mate
\(\mathrm{Ex}:p_\sh g_*\to f_*q_\sh\)
is an equivalence. Its \(f^*\)-adjoint is
\(f^*p_\sh g_*\simeq q_\sh g^*g_*\to q_\sh\).
\end{lemma}
\begin{proof}
For projective \(f\) this is \cite[Theorem 4.25]{Zhang}.
For clarity we explain the reduction for this particular mate.
All functors involved preserve colimits. For the direct images one
can use compact generation, since pullback preserves the compact
generators and the functors are exact. Work locally on \(Y\) using
open base change. Cover \(X\) by opens \(U\) over each of which there is
a projective \(\pi:\widetilde X\to X\) that is an isomorphism over \(U\)
and makes \(f\pi\) projective \cite[Lemma 4.33]{Zhang}.
For the classical input see \cite[Cor.~2.6]{Conrad} and the
discussion in Section~\ref{sec:chow}.
No quasi-smoothness is required of \(\pi\).

By the open cover resolution it suffices to test on objects \(h_\sh C\)
with \(h:W\to D\) smooth whose composite with \(q\) lands in such a \(U\).
Use tildes for the base changes along \(\pi\) and put
\(\pi_D:\widetilde D\to D\). For these objects, projective exchange
for \(\pi_D\) identifies \(h_\sh C\simeq\pi_{D*}\widetilde h_\sh C\),
since \(W\times_X\widetilde X=W\).
On \(\widetilde h_\sh C\) the exchange for \(f\pi\) is the pasting
\[
 p_\sh g_*\pi_{D*}
   \xrightarrow{\mathrm{Ex}_f} f_*q_\sh\pi_{D*}
   \xrightarrow{f_*\mathrm{Ex}_\pi} f_*\pi_*\widetilde q_\sh .
\]
The composite and the second arrow are invertible, proving the assertion.
Pasting holds for the indicated maps by the formula for their adjoints.
\end{proof}

\point{The twist and its order}
For a proper quasi-smooth map \(a:Z\to M\) put
\[
 T_a=L_{Z/M}^\vee,\qquad a_\act(D)=a_*(\Th(T_a)\otimes D).
\]
We use these functors in \(\MS\) and also in modules over an
absolute commutative ring spectrum. For \(b:W\to Z\) of the same type,
transitivity followed by projection gives
\begin{equation}\label{eq:compose}
 \Th(T_{ab})\simeq b^*\Th(T_a)\otimes \Th(T_b),\qquad
 (ab)_\act\simeq a_\act b_\act .
\end{equation}
For a string the filtration of its cotangent complex has the
successive pulled-back cotangent complexes as graded pieces.
Its subquotient filtrations give the comparison for all subintervals.
Use the resulting \(S_\bullet\)-simplices of perfect complexes
with the monoidal functor \(A\mapsto\Th(A^\vee)\) on the
\(K\)-theory space. The first quotient is the pullback of the
outer cotangent complex, so this gives exactly the order in
\eqref{eq:compose}. For the application of this filtration to
\(K\)-theory see Section~\ref{sec:lift}. In a cartesian square \(v^*a_\act\simeq
a'_\act w^*\) by proper exchange and base change of cotangent
complexes. These identifications respect composition since the
whole filtration pulls back. For a quasi-smooth closed immersion
\(a\), \(\Th(T_a)=\Th(-N_a)\) with \(N_a=(L_{Z/M}[-1])^\vee\).

\section{Immersions and compactified deformation}\label{sec:closed}
For \(a:R\to M\) put \(F(R)=a_*\one_R\) in \(\MS(M)\).
Use units of pullback for restrictions, and write
\(F(R,D)=\fib(F(R)\to F(D))\). Coefficients \(C\in\MS(M)\) replace
\(\one_R\) by \(a^*C\), giving \(F_C\).
For the projective maps used here \(F_C=F\otimes C\) by projection.
Local projectivity over \(M\) suffices, since the projection and
base change maps can be tested on an open cover of the target.

\begin{lemma}[The closed trace]\label{lem:closed}
A quasi-smooth closed immersion \(i:X\hookrightarrow M\) has a geometric
map, compatible with derived base change,
\[
                 \tau_i:i_*\Th(-N_i)\longrightarrow\one_M .
\]
Write \(\tau_i(C):i_*(\Th(-N_i)\otimes i^*C)\to C\) for its extension by projection.
\end{lemma}
\begin{proof}
\emph{Excision.}
The square of restrictions for the blowup of a quasi-smooth closed
immersion, its center and exceptional divisor is cartesian for \(F\).
Here are details for the unit. Locally the immersion is a derived pullback
of the zero section of affine space. The blowup and exceptional divisor
pull back with it \cite[Theorem 4.1.5]{KR}, so projective base change
\cite[Theorem 4.24]{Zhang} reduces to the universal square over
\(\A^c_B\) with center \(B\). For a smooth test \(W/\A^c_B\)
and any Tate shift, mapping from its motive into the four terms gives
evaluation of the corresponding shifted unit over \(B\) on the four
base changes to \(W\). Indeed all vertices of the universal square are
smooth over \(B\), and the identification is smooth adjunction.
This is smooth blowup excision over \(B\). The tests generate.
Rank zero is immediate on open and closed pieces. Projection gives the
assertion with coefficients.

\emph{Construction.}
Let \(N=N_i\), \(B=\Bl_{X\times 0}(M\times\PP^1)\),
\(A_0=\Bl_X M\) the strict transform of the zero fiber,
\(D=\PP(N\oplus\one)\) and \(D_\infty=\PP(N)\).
Apply excision to the two blowups and take the relative fiber.
The identical center terms cancel, giving a cofiber sequence
\begin{equation}\label{eq:dnc}
 F(M\times\PP^1,M\times0)\longrightarrow F(B,A_0)
    \xrightarrow{\rho} F(D,D_\infty)\simeq i_*\Th(-N) .
\end{equation}
The last identification follows by smooth adjunction over \(X\) and
invertibility of \(\Th(N)\). Evaluation at \(1\) on the middle term is
null on the first term by the reduced point homotopy on \((\PP^1,0)\).
Use the normalized homotopy of \cite[Remark 2.7, Proposition 2.15
and Construction 3.1]{Tang} in \(\MS\).
Passing to the cofiber defines \(\tau_i\) with
\(\tau_i\rho=\operatorname{ev}_1\).
Projective exchange identifies the whole diagram under derived base change,
including the chosen homotopy, which is pulled back from the prime base.

\end{proof}

\begin{lemma}[Sections and normalization]\label{lem:section}
Let \(s\) be a section of a smooth separated map \(q:D\to X\).
Then \(\Th(T_s)=\Th(-s^*T_q)\) and
\begin{equation}\label{eq:b}
 b_s(B):q_\sh s_\act B
      \xrightarrow{q_\sh\tau_s(q^*B)}q_\sh q^*B
      \xrightarrow{\epsilon_q} B
\end{equation}
is an equivalence. For the zero section \(z\) of
\(q:\operatorname{Tot}(V)\to X\) the corresponding map
\(q_\sh z_*\one\to\Th(V)\) is inverse to the symmetric monoidal
comparison
\[
 \Theta_V:\Th(V)\iso q_\sh z_*\one
\]
of \cite[Propositions 4.38--4.39]{Zhang}, naturally in the bundle
and base.
\end{lemma}
\begin{proof}
Projection reduces to \(B=\one\). For the zero section write
\(D=\operatorname{Tot}(V)\), \(\bar D=\PP(V\oplus\cO)\) and
\(D^\times=D-z(X)\). The map \(\Theta_V\) is the composite
\[
 \bar D/\PP(V)\longrightarrow \bar D/(\bar D-z(X))
       \simeq D/D^\times\longrightarrow q_\sh z_*\one .
\]
We write quotients for relative suspension spectra over \(X\).
The middle equivalence is Zariski excision. The last map is induced
by the unit and the zero restriction of \(z_*\one\) off the section.
The affine and compactified targets agree by
Lemma~\ref{lem:exchange} for the open inclusion and the compactified
zero section. All of these maps pull back under arbitrary base
change by smooth and projective exchange. This holds also for
the monoidal comparisons. The common compactifications of
\cite[Proposition 3.6]{CF} used in \cite[Proposition 4.39]{Zhang}
and their boundary diagrams pull back with the bundles. The
trivializations on the boundary come from restriction to zero
objects.

Let \(\beta_V:q_\sh z_*\one\to\Th(V)\) correspond to
\(b_z(\one)\) by the projection formula. Composing the last arrow
above with \(\beta_V\) gives Tang's relative collapse. Indeed for
each vertex \(a:R\to D\) of the deformation the left adjoint of
\(a_*(qa)^*\) is \((qa)_\sh a^*\), since \(qa\) is smooth. Taking
mates in \eqref{eq:dnc} recovers the relative cofibers and the
point homotopy of the collapse. Precomposition by the unit gives
its value at \(\one_D\). Do this also on \(D^\times\), where the
center is empty. More explicitly the two tests are the square
of restrictions for \(\one_D\) and \(j_\sh\one_{D^\times}\),
where \(j:D^\times\hookrightarrow D\). On the latter the adjoint
of the unit lands in \(j^*z_*\one=0\). Passing to the relative
cofiber thus retains the prescribed nullhomotopy on the complement.
By \cite[Proposition 2.19 and Theorem 3.10]{Tang}
this relative collapse retracts the first map. Hence
\(\beta_V\Theta_V\simeq\id\). This uses normalization on the
quotient, so there is no need to cancel the quotient map.
The construction and the normalization homotopy are natural for
isomorphisms and pullbacks of bundles.

For general \(s\), work locally on \(X\). A neighborhood of the
section admits relative \'etale coordinates with the section over
zero. Remove the remaining sheets over zero, using that the section
of the separated \'etale fiber is open and closed. For any such
\'etale neighborhood \(e\) inducing an isomorphism over the section,
\(e_\sh e^*s_*C\to s_*C\) is invertible by closed base change and
Lemma~\ref{lem:exchange}. The trace pulls back and smooth counits
compose, so this replacement preserves \eqref{eq:b}. Apply this to
the open neighborhood and to its coordinate map to affine space.
\end{proof}

\section{The calculation on one chart}\label{sec:graph}

\begin{lemma}[An open section]\label{lem:open}
Let \(j:U\hookrightarrow X\) be open and let \(s:U\hookrightarrow D\)
be closed with \(qs=j\), where \(q:D\to X\) is smooth and separated.
The map \(q_\sh s_\act j^*B\to B\) defined as in \eqref{eq:b}
identifies its source with \(j_\sh j^*B\) over \(B\).
\end{lemma}
\begin{proof}
Write \(e:D|_U\to D\) for the open inclusion and \(\bar s\)
for the section over \(U\). Then \(s\) is quasi-smooth and
\(e_\sh\bar s_*\simeq s_*\) by Lemma~\ref{lem:exchange}.
The given map becomes \(j_\sh b_{\bar s}(j^*B)\) followed by
the open counit, by base change and adjunction. Apply
Lemma~\ref{lem:section}.
\end{proof}

\begin{lemma}[The graph]\label{lem:graph}
Let \(f:X\to Y\) be proper quasi-smooth and let \(i:U\hookrightarrow M\)
be a closed immersion over \(Y\), with \(j:U\hookrightarrow X\)
open and \(p:M\to Y\) smooth separated. Put
\[
 \begin{tikzcd}[column sep=3em,row sep=1.8em]
 D=X\times_Y M\arrow[r,"g"]\arrow[d,swap,"q"]&M\arrow[d,"p"]\\
 X\arrow[r,swap,"f"]&Y
 \end{tikzcd}
 \qquad s=(j,i):U\hookrightarrow D .
\]
Then \(s\) is closed, \(gs=i\), and there is a natural equivalence
\begin{equation}\label{eq:graph}
 p_\sh i_*(\Th(T_s)\otimes j^*B)=p_\sh g_*s_\act j^*B
 \xrightarrow{\mathrm{Ex}} f_*q_\sh s_\act j^*B
 \iso f_*j_\sh j^* B .
\end{equation}
After composing with the open counit its \(p_\sh\)-adjunct is
\begin{equation}\label{eq:graphadj}
 g_*s_\act j^*B\xrightarrow{g_*\tau_s(q^*B)}
           g_*q^*B\xrightarrow{\sim}p^*f_*B .
\end{equation}
\end{lemma}
\begin{proof}
Closedness follows from \(i\) closed and \(X/Y\) separated.
Apply Lemmas~\ref{lem:exchange} and \ref{lem:open}.
The adjunct of exchange on \(C\) is the unit
\(g_*C\to g_*q^*q_\sh C\) followed by inverse smooth base change.
The triangle identity now gives \eqref{eq:graphadj}.
\end{proof}

\begin{proposition}[One-chart comparison]\label{prop:graph}
If \(U=X\), put \(Q=p_\sh i_\act\one_X\).
Use \(\Th(T_i)\simeq \Th(T_s)\otimes \Th(T_f)\) by \eqref{eq:compose} and symmetry.
The sphere trace on this presentation is
\begin{equation}\label{eq:span}
 f_*\Th(T_f) \xleftarrow[\sim]{B_f} Q
              \xrightarrow{A_f}\one_Y ,
\end{equation}
where \(B_f\) is \eqref{eq:graph} on \(\Th(T_f)\) and \(A_f\) is adjoint
to \(\tau_i\). Suppose a theory has twisted traces \(R_a:a_\act E\to E\)
for proper quasi-smooth maps, compatible with composition and smooth
base change, agreeing with \(\tau\) extended to \(E\) on \(s,i\).
Then its trace \(R_f\) is \((A_f B_f^{-1})(E)\).
\end{proposition}
\begin{proof}
Use the additivity identifications on the source. The square of
smooth adjuncts in \(\MS(M)\) is
\[
\begin{tikzcd}[column sep=4.5em,row sep=2.2em]
 i_\act E_X\simeq g_\act s_\act E_X
    \arrow[r,"g_\act R_s"] \arrow[d,swap,"{\operatorname{adj}_p B_f(E)}"]
 &g_\act E_D\arrow[d,"R_g"]\\
 p^*f_\act E_X\arrow[r,swap,"p^*R_f"] & E_M .
\end{tikzcd}
\]
In fact the left map is the upper map followed by inverse exchange
by \eqref{eq:graphadj} and projection of \(\Th(T_g)=q^*\Th(T_f)\).
The right map corresponds to \(p^*R_f\) by base change. The top
then right composite is \(R_i=\operatorname{adj}_p A_f(E)\).
Taking adjuncts proves the result. The only inverse used in the
span is the graph equivalence.
\end{proof}

\section{Natural trace maps on flags}\label{sec:flags}

We compute a space of natural operations before constructing
composition data. The parameters will always be \emph{whole flags},
even when the map under consideration uses only their two endpoints.

Write \(\cF_n\) for the stack of flags
\[
             Z_n\hookrightarrow Z_{n-1}\hookrightarrow\cdots
                    \hookrightarrow Z_1\hookrightarrow Z_0=M
\]
of quasi-smooth closed immersions over the variable derived scheme
\(M\). Maps of flags are cartesian over the map of ambients.
Let \(a:Z_n\to M\) be the composite and put
\(\Th(T_a)=\Th(-N_a)\).
For an absolute commutative ring spectrum \(E\), meaning a family
with coherent identifications \(v^*E_M\simeq E_{M'}\) for all
\(v:M'\to M\), set
\begin{equation}\label{eq:univ}
 \cC_E(n)=\lim_{\cF_n^{\rm op}}
       \Map_{\MS(M)}(a_*\Th(T_a),E_M),\qquad
 \cB_E(n)=\lim_{\cF_n^{\rm op}}
       \Map_{\MS(Z_n)}(\one,E_{Z_n}).
\end{equation}
The limits are over the categories of elements of the indicated
stacks, using pullback and projective base change. Here \(\Map\) denotes a mapping space.
By free modules and projection the first space can equally be
computed with \(E\)-linear maps from \(a_*(\Th(T_a)\otimes E_{Z_n})\).
Both entries are sheaves in \(M\). Both are unchanged on restricting
to an open neighborhood of \(Z_n\), by descent and vanishing on the
open complement. These assertions involve no localization triangle.

A \emph{split flag} for \(V_1,\ldots,V_n\) on \(S\) is
\[
 Z_j=\operatorname{Tot}_S\Big(\bigoplus_{b>j}V_b\Big)\quad(0\le j\le n)
\]
with successive zero sections. Write \(\cC_E^{\spfl}(n)\) for families
on these flags, natural in \(S\) and the bundles. Thus in the split
index we only require change of base and bundle isomorphisms.
Define \(\cB_E^{\spfl}(n)\) in the same way.

\begin{theorem}[Detection on split flags]\label{thm:detect}
Restriction induces equivalences
\[
 \cB_E(n)\iso\cB_E^{\spfl}(n),\qquad
 \cC_E(n)\iso\cC_E^{\spfl}(n).
\]
The result concerns natural families. It does not imply absolute
purity for an individual singular immersion.
\end{theorem}

\subsection*{A presentation by coordinate flags}

\begin{lemma}[Coordinate charts]\label{lem:atlas}
Suppose a map of space-valued sheaves on \(\cF_n\) is an equivalence
on flags with empty last term and on coordinate flags in opens of
affine spaces over \(\Z\), allowing extra free coordinates.
Then it induces an equivalence on spaces of cartesian families.
\end{lemma}
\begin{proof}
Use a collection of charts indexed by \(\mathbf c=(c_1,\ldots,c_n)\).
For \(U=\A^{\sum c_j}_{\Z}\) take \(L_j\) given by the first \(j\)
blocks of coordinates. The corresponding representables over \(\cF_n\),
together with the substack of flags with empty last term, cover in the sense of
effective epimorphisms of Zariski sheaves. Indeed, near a point of
\(Z_n\) choose successive derived regular presentations
\cite[\S2.3]{KR}. Lift the equations at each stage to functions on
the ambient affine, retaining homotopies on the preceding stage.
This is possible since closed immersions are surjective on \(\pi_0\)
of affine rings. Shrink the ambient at the point as necessary.
Concretely the \(j\)-th term is \(Z_{j-1}\times_M Z(b_j)\),
where \(Z(b_j)\) is the derived zero scheme of the lifted block
on \(M\). Thus all the earlier equations are retained.
The result identifies the flag with a derived pullback of \(L_\bullet\).

It remains to check the higher intersections of these charts.
Fix the first chart \(U\). For \(S\to U\) affine put \(Z_j=S\times_U L_j\).
A second system of blocks with an identification of flags consists
of functions for block \(j\) with nullhomotopies on \(Z_j\), subject
to the condition that the resulting map of flags is an equivalence.
Indeed the arrow to the new \(j\)-th zero scheme is a lift of the
preceding arrow, and its additional datum is precisely that nullhomotopy.
Thus before this condition the parameters are products of copies of
\[
 \Omega^\infty\Gamma(S,I_j|_S),\qquad
 I_j=\fib(\cO_U\longrightarrow\cO_{L_j}) .
\]
Here \(\cO_{L_j}\) is pushed to \(U\), and the fiber is in modules.
In particular this description retains the higher homotopies
in the choices of equations.

Each \(I_j\) has a finite connective free resolution given by
the truncated Koszul complex. Realize it by a simplicial finite free
module \(F_\bullet\) by Dold--Kan. If \(S=\Spec A\) over \(U=\Spec R\),
then
\[
 \Omega^\infty\Gamma(S,I_j|_S)
   \simeq \big|[m]\longmapsto
       \Omega^\infty(A\otimes_R F_m)\big|.
\]
This uses derived tensor product and preservation of realizations
by the underlying space functor on connective modules. Each term
is represented by an affine space over \(U\). For a multiple intersection
take one such choice for each further chart, using the first chart
as common reference. Finite products commute with these realizations.

The equivalence condition cuts out an open in each level. To see
this, compare the two perfect algebras of each stage as modules on
the parameter scheme. The cofiber of the comparison is perfect,
and its vanishing locus is open and commutes with base change.
The corresponding open subfunctor is pulled back levelwise since
colimits of sheaves of spaces are universal. Thus the resulting
levels carry the original coordinate flag in opens of affine spaces.
One can cover these opens by quasi-compact opens. Intersections
involving the substack with empty last term are handled by the
empty-term hypothesis, by testing on all their representable points.
This computes every term in the \v Cech nerve. Mapping the resulting colimit in
the slice over \(\cF_n\) into either sheaf proves the lemma.
\end{proof}

\begin{lemma}[Reduction to the last term]\label{lem:divide}
Multiplication before the closed trace of the composite gives an
equivalence \(\cB_E(n)\simeq\cC_E(n)\). The same holds on split flags.
\end{lemma}
\begin{proof}
The map sends \(u\) to
\(\tau_a(E_M)\circ a_*(\id_{\Th(T_a)}\otimes u)\).
It is cartesian as a map of sheaves by the construction of
Lemma~\ref{lem:closed}. On a coordinate flag the last term is an
open in the affine space of extra coordinates. Restrict the ambient
to the inverse image of this open under the coordinate projection.
Now \(a\) is a closed section of a smooth separated map \(q\) onto
\(Z_n\). By smooth adjunction the asserted map is precomposition
with \(b_a(\one)\) of Lemma~\ref{lem:section}, hence an equivalence.
Apply Lemma~\ref{lem:atlas}. The same adjunction works directly on
any split flag.
\end{proof}

\subsection*{Flags with a section}

Write \(\cF_n^\bullet\) for the stack of flags over \(S=Z_0\) with
a section \(e:S\to Z_n\) over \(S\). For a presheaf of spaces \(D\)
on schemes, the space of cartesian families with value \(D(Z_n)\)
is \(\Map(\cF_n^\bullet,D)\). In fact the universal last term is
the colimit of the representables \(Z_n\) over the category of
flags. Indeed, pull back the universal last term along each
representable \(M\to\cF_n\). This gives \(Z_n\), since an \(S\)-point
is a map \(S\to M\) together with a lift to \(Z_n\).
The colimit description follows by universality of colimits applied
to the Yoneda presentation of \(\cF_n\).

\begin{lemma}[Two projective-line deformations]\label{lem:marked}
Let \(D(S)=\Map_{\MS(S)}(\one,E_S)\) for an absolute spectrum \(E\).
The map from tuples of bundles to \(\cF_n^\bullet\) obtained by pulling
the split flag back to its last term and marking the diagonal induces
an equivalence
\[
                 \Map(\cF_n^\bullet,D)\iso\Map(\Vect^n,D).
\]
\end{lemma}
\begin{proof}
Write \(e_j:S\to Z_j\) for the induced sections. Put
\[
 W_j=e_j^*L_{Z_j/S}[-1],\qquad
 Q_j=e_j^*L_{Z_j/Z_{j-1}}[-1].
\]
Transitivity gives a filtration \(0=W_0\subset W_1\subset\cdots
\subset W_n\) of bundles with quotients \(Q_j\).
Write \(v:\Vect^n\to\cF_n^\bullet\) for the map in the statement.
On its image \(W_j=\bigoplus_{b\le j}V_b^\vee\), by base change
of the conormal sequence of the coordinate subbundles. Thus
\(r:(Z_\bullet,e)\mapsto(Q_j^\vee)_j\) satisfies \(rv\simeq\id\).
We compare the identity with \(vr\).

\emph{First deformation.}
Apply the normal deformation of \cite[\S3]{HKR} functorially to
the arrows \(e_j:S\to Z_j\), including \(e_0=\id\).
Use the equivariant family on \(\A^1\), or equivalently the family
on \(\Theta=[\A^1/\mathbb G_m]\). It gives a marked flag over
\(S\times\Theta\) in the sense of families after scheme pullback.
The maps of arrows \(\id_S\to e_j\to\id_S\)
induced by the section and projection supply the marking and
structure map throughout. The fiber at \(1\) is the given flag. At \(0\) with a trivialized
parameter line it is
\begin{equation}\label{eq:linearflag}
               Z_j^{\rm lin}=\Spec_S\Sym(W_j[1]).
\end{equation}
Indeed \(L_{S/Z_j}\simeq e_j^*L_{Z_j/S}[1]\) by the section,
so the conormal complex of \(e_j\) is \(W_j[1]\).
Use \cite[Proposition 3.16]{HKR} with the augmentation marking.

We check that the whole deformation stays in the flag problem.
Locally on \(S\) the original marked flag is the derived pullback
of a coordinate flag by a tuple of functions with a chosen
nullhomotopy of the entire tuple, given by the marking. That path
identifies it, as a marked flag, with the pullback by zero.
Consequently the \(Z_j\) are simultaneously the self-intersections
of the zero sections in the partial coordinate spaces, with maps
induced by projections. The deformation functor preserves limits
\cite[Corollary 3.11]{HKR}. For the arrow from \(S\) to a coordinate
space by zero the deformation is the coordinate space times
\(\A^1\), mapping to the original space by multiplication by the
parameter. In fact, on a test with parameter \(t\), a coordinate
with a specified nullhomotopy modulo \(t\) is an element of the
fiber of \(\cO\to\cO/(t)\). This fiber is \(\cO\) with map
multiplication by \(t\), even for a zero divisor, by the derived
Cartier divisor description in \cite[Proposition 3.5]{HKR}.
Applying limit preservation to the self-intersections gives the
same split marked flag over \(\A^1\). This proves quasi-smoothness
and representability locally and hence globally. The construction
commutes with change of \(S\) by \cite[Proposition 3.12]{HKR}.
Pull back along \(\PP^1\to\Theta\) classified by
\(\cO(1)\) with a coordinate section. At its zero and at a point
where it equals \(1\), choose the coordinate trivializations.

\emph{Second deformation.}
Use the filtered Rees bundles for \(W_0\subset\cdots\subset W_n\),
with the induced filtrations on all \(W_j\). In degree \(a\geq 0\)
the graded \(\cO_S[t]\)-module for \(W_j\) is \(W_{\min(a,j)}\),
and it is zero for \(a<0\). Multiplication by \(t\) is the
filtration map. These bundles are subbundles in succession,
as seen after locally splitting the filtration, and are equivariant.
They give a family on \(\Theta\) with fibers \(W_j\) and
\(\bigoplus_{a\le j}Q_a\). Apply \eqref{eq:linearflag} to this family
and use the same \(\PP^1\). Its split end is \(vr\), since the
self-intersection of a zero section has algebra \(\Sym(Q[1])\)
for conormal bundle \(Q\).

Finally the two evaluations \(D(S\times\PP^1)\to D(S)\) are
naturally homotopic by the point homotopy of Section~\ref{sec:closed}
and smooth adjunction. This remains true on mapping out of a
presheaf by taking the limit over its points. The two families give
\((vr)^*\simeq\id\), and \(rv\simeq\id\) already holds on bundles.
The deformations need only be natural for cartesian changes of
the full flag of fixed length. We will use the restriction map
itself for the face comparisons in Section~\ref{sec:systems}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:detect}]
There is a commutative square
\[
\begin{tikzcd}[column sep=4em,row sep=1.6em]
 \Map(\cF_n^\bullet,D)\simeq\cB_E(n)
     \arrow[r,"v^*"]\arrow[d,swap,"\sim"]&
 \Map(\Vect^n,D)\simeq\cB_E^{\spfl}(n)\arrow[d,"\sim"]\\
 \cC_E(n)\arrow[r,swap,"\mathrm{res}"]&\cC_E^{\spfl}(n).
\end{tikzcd}
\]
Indeed the last term of a split flag is \(S\). Its identity
point corresponds under Yoneda to the diagonal marking after
pullback to \(S\), which explains the top arrow. The vertical
maps of Lemma~\ref{lem:divide} use only the trace of the composite,
so commute with restriction before any composition law has been
chosen. Apply Lemma~\ref{lem:marked}.
\end{proof}

\Needspace{7\baselineskip}
\section{Coherent composition of closed traces}\label{sec:systems}

We need a natural choice of the higher composition homotopies, even
for immersions that admit no simultaneous global coordinates.
For instance, a path from \(\tau_{ab}\) to
\(\tau_a\circ a_\act\tau_b\) is only the first of these choices.
We describe the spaces of choices intrinsically.

\point{Lifts of a flag}
For this construction take \(E\) to be an absolute commutative
algebra in the underlying \(\infty\)-categories, in particular
\(\one\) or \(\kk\). For a flag \(\sigma\) let
\(\Dia_\sigma\to\Delta^n\) be the coCartesian fibration of the
diagram of categories
\[
 \Mod_{E_{Z_n}}\MS(Z_n)\longrightarrow\cdots
              \longrightarrow\Mod_{E_{Z_0}}\MS(Z_0)
\]
with functors \(a_\act\) as in \eqref{eq:compose}. Order the
vertices from \(Z_n\) to \(Z_0\). A lift is a section with specified
identifications of its vertices with the free modules \(E_{Z_j}\).
We impose no coCartesian condition on its edges. An edge over \(a\)
is thus a map \(a_\act E\to E\).

The space of lifts is the homotopy fiber of evaluation on vertices
after taking the core of the section category. Pullback of the
whole transport category gives the change of a lift under cartesian
changes of the flag.

\point{Systems}
Here is the indexing category used for coherence. Use nonempty
finite ordinals and injections, with the arrows reversed. Form
the Grothendieck construction \(\mathcal I\) of the diagram
\([n]\mapsto\cF_n^{\rm op}\) with transition functors given by
taking subchains. Thus an arrow out of a flag selects a nonempty
subchain and then makes a cartesian change of that subchain.
The two operations commute up to the canonical pullback
identifications. For a flag \(\sigma\) let \(\mathcal L_E(\sigma)\)
be the space of lifts of its full simplex. Restriction of a lift and
base change make this a functor on \(\mathcal I\). Set
\[
                 \Sys_E=\lim_{\sigma\in\mathcal I}\mathcal L_E(\sigma).
\]
This records the face identifications, including their compatibilities
under repeated restriction. We use strict chains, so impose no
degeneracy conditions. The definition also makes sense with proper
quasi-smooth arrows in place of closed immersions.

For split flags an interior omission adds adjacent bundles. A
subinterval from \(Z_b\) to \(Z_a\), \(b>a\), is split for
\(V_{a+1},\ldots,V_b\) pulled back to \(Z_b\). These descriptions
respect further restriction by finite direct sum and pullback.
They define the split index and restriction to it.

\Needspace{8\baselineskip}
\begin{lemma}[Extension of composition data]\label{lem:coherent}
On quasi-smooth closed immersions
\(\Sys_E\to\Sys_E^{\spfl}\) is an equivalence of spaces.
In particular it detects and lifts paths between systems.
\end{lemma}
We prove this lemma after the proposition. We first construct
the composition data with the individual deformation maps
specified. Tang's compactified deformation and zero-section
normalization provide these maps and their normalization
\cite[Construction 3.1 and Th.~3.10]{Tang}. His product theorem
\cite[Th.~3.9]{Tang} concerns external products, and his
composition theorem \cite[Th.~3.17]{Tang} treats two immersions.
The higher composition problem is discussed in
\cite[Remark A.33]{Tang}. We obtain the higher homotopies
by retaining intermediate vertices as parameters.

\Needspace{9\baselineskip}
\begin{proposition}[Normalized composition]\label{prop:system}
The closed traces of Lemma~\ref{lem:closed} admit coherent
composition data natural under cartesian changes of flags.
Fix the split system constructed below. The space of lifts
together with their identifications on restriction is contractible.
\end{proposition}
\begin{proof}
For \(z_V:S\to D_V=\operatorname{Tot}_S(V)\) with projection
\(q_V\), smooth adjunction and projection give an equivalence
\[
 \Map_{D_V}((z_V)_\act\one,\one)
       \simeq\Map_S((q_V)_\sh(z_V)_*\one,\Th(V)).
\]
Take the edge \(e(V)\) corresponding to \(\Theta_V^{-1}\).
By Lemma~\ref{lem:section}, Tang's normalized collapse identifies
the deformation trace of \(z_V\) with this edge, naturally in
the bundle. For the product coherences we use the monoidal
comparison \(\Theta\) itself.

\emph{Products of arrows.}
Use the total category over \(S\)-schemes with quasi-smooth
closed arrows and transports \(a_\act\). External products over
\(S\) act on this category by
\[
 (a\times_S b)_\act(C\boxtimes D)
          \simeq a_\act C\boxtimes b_\act D .
\]
For the direct images the inverse map is adjoint to the tensor
of pulled-back counits. It is invertible by factoring the product
as two base changes and using projection. The same formula for a
finite set of factors is compatible with substitution and
composition by the composite counit formula. For the twists use
the direct sum of cotangent filtrations in \eqref{eq:compose}.
On a split filtration the additivity simplices are those of the
successive partial sums, by the split filtration map into
\(S_\bullet\Perf\). In particular the order for a block is the
outer factor first.

Smooth base change and projection identify the product on the
adjuncts with tensor product of maps
\((q_V)_\sh(z_V)_*\one\to\Th(V)\). Indeed the source comparison is
obtained by applying the smooth projection to the product
comparison for the zero sections. This is the product
in \cite[Proposition 4.38]{Zhang}. The target
comparison is the direct sum rule for \(\Th\). The identifications
use the same finite tensors of counits for every grouping.
Consequently Lemma~\ref{lem:section} supplies the equivalences
\(\boxtimes_{j\in B}e(V_j)\simeq e(\bigoplus_{j\in B}V_j)\)
as a monoidal family of \emph{arrows}, including the coherences
for substitution of blocks.

\emph{All faces.}
On \(n\to\cdots\to0\) pull \(e(V_j)\) back along the map to
\([1]\) that switches at \(j\to j-1\). Take the external product
of these \(n\) diagrams. Its vertex at \(k\) is the unit on
\(Z_k\). Its restriction to \(k_b\to\cdots\to k_0\),
\(k_0<\cdots<k_b\), has exactly three kinds of factors,
\[
\begin{array}{c|l}
 j\le k_0 & \text{constant on the source over }S\\
 k_{a-1}<j\le k_a & \text{switch at } k_a\to k_{a-1}\\
 j>k_b & \text{constant on the target over }D_{V_j}.
\end{array}
\]
The first factors are units, the last make the base change to
\(Z_{k_b}\), and the middle ones combine by the block equivalences.
For successive restrictions the blocks are unions of consecutive
blocks, and moving a block into the last group is pullback along
the corresponding total space. The substitution and base-change
compatibilities above give the identifications for every string
of restrictions. This produces a point of \(\Sys_{\one}^{\spfl}\).

\emph{Keeping the deformation maps fixed.}
For a string \(X_0\to\cdots\to X_n\), in forward order
\(X_i=Z_{n-i}\), we already have the trace of every composite
by Lemma~\ref{lem:closed}. We keep these arrows throughout.
For instance, the four subdivisions of three arrows
\[
\begin{tikzcd}[column sep=3em,row sep=1.25em]
 \{0,1,2,3\}\arrow[r]\arrow[d]&\{0,2,3\}\arrow[d]\\
 \{0,1,3\}\arrow[r]&\{0,3\}
\end{tikzcd}
\]
require a homotopy between the two ways of using binary
comparisons. In this display the entries are the retained
vertices. We will take a limit over subdivisions to impose
these homotopies and all their higher analogues at once.

Let \(\mathcal A\) have objects \(\lambda=([n],C)\) where
\(C\) is a set of marked vertices containing \(0,n\).
Allow \(n=0\). An arrow to \(\mu=([m],D)\) is a strictly
increasing map
\[
       \alpha:[a,b]\longrightarrow[m],\qquad
       a,b\in C,\quad\alpha(a)=0,\quad\alpha(b)=m,\quad
       D\subseteq\alpha(C\cap[a,b]).
\]
Thus one may discard end blocks, insert unmarked parameters
and remove interior marks. Compose partial maps on the preimage
of the next domain. Its endpoints are marked since every target
mark has a marked preimage.

We give the precise diagram of spaces on \(\mathcal A\).
It matters that an arrow between two adjacent marks has as
parameters just the portion of the original flag between them.
For \(\lambda\) let \(\mathcal W_\lambda\) consist of
\[
       (U,\sigma),\qquad U=[i,j],\quad i,j\in C,\quad
       \sigma\text{ a flag on all vertices of }U .
\]
Arrows restrict to a smaller interval with marked endpoints
and then make a cartesian change. Over a fixed interval the
index is therefore \(\cF_{j-i}^{\rm op}\). A singleton is allowed.
For \(\alpha:\lambda\to\mu\) pull an interval \([u,v]\) back
to \([\alpha^{-1}u,\alpha^{-1}v]\) and restrict its flag along
\(\alpha\) on this interval. These functors classify a cartesian
fibration \(p:\mathcal W\to\mathcal A\). There is a functor
\[
      e:\mathcal W\to\mathcal I,\qquad
      (\lambda,U,\sigma)\longmapsto \sigma|_{C\cap U}.
\]
Indeed a cartesian lift over \(\alpha\) selects the preimages
of the target marks. An arrow in a fiber selects an interval
and changes base. These prescriptions agree on composites
since selection commutes with base change.

Write \(H=p_*e^*\mathcal L_E\) for right Kan extension. We claim
\begin{equation}\label{eq:blocks}
 H([n],C)\simeq
    \prod_{\substack{i<j\\\text{consecutive in }C}}\cC_E(j-i),
       \qquad
 \lim_{\mathcal A}H\simeq\Sys_E .
\end{equation}
We use \(E=\one\) for the construction. Both formulas hold
with the split indices as well.

\emph{Computing the factors.}
The fiber of \(p\) at \(\lambda\) is initial in
\((\lambda\downarrow p)\) by cartesian lifting. Thus
\(H(\lambda)\) is the limit over \(\mathcal W_\lambda\).
On this fiber \(e^*\mathcal L_E\) is right Kan extended from
the full subcategory of intervals between consecutive marks.
In fact, for \((U,\sigma)\) the arrows to that subcategory
form one component for each such interval in \(U\). Each has
initial object the restriction of \(\sigma\) before change of
base. The resulting map to the product is restriction of the
lift on the marked vertices to its consecutive edges. It is
an equivalence by the spine inclusion
\cite[Ex.~1.5.7.7 and Prop.~4.1.4.4]{Ker}. Indeed, map the
spine and simplex into the transport category over the ordinal,
then take the fiber at the prescribed vertices. The spine is
the union of the edges along those vertices, so this fiber is
the product of the edge spaces. For a singleton the empty
product is contractible. Taking the limit over
each of the separate intervals gives the first formula.
The full flag on the interval remains a parameter, even though
the lift there is just one arrow.

For clarity, consider an arrow \(\alpha:\lambda\to\mu\) and
consecutive marks \(u<v\) of \(\mu\). On a flag on \([u,v]\),
pull back along \(\alpha\) to the interval between their preimages.
Evaluate the lift on all source marks in that interval and
restrict it to the two endpoints. This is the \((u,v)\)-component
of \(H(\alpha)\). Thus removing a mark composes two arrows,
whereas discarding an end block forgets its arrow. We use the
Kan extension itself for these maps and their composites, so
no choices of inverses to the spine restrictions enter.

\emph{Recovering the original flags.}
To prove the second formula we must still compare the indices.
First restrict \(\mathcal W\) to its full subcategory
\(\mathcal W^0\) where \(U=[0,n]\). Trimming to \(U\) defines
a retraction \(r\) onto this subcategory. On an arrow with
target interval \(V\), restrict the partial injection to the
preimage of \(V\), which lies in the source interval by definition
of a morphism of \(\mathcal W\). There is a natural arrow from
the identity to inclusion after \(r\), given by discarding the
two ends. It maps to the identity under \(e\). Thus restriction
and pullback along \(r\) are inverse on limits of \(e^*\mathcal L_E\).

Now \(e_0=e|_{\mathcal W^0}\) is initial. Here are details of
the lifting argument. Given an arrow from the marked flag
selecting \(L\subseteq C\) and then changing base, keep the
whole interval \([\min L,\max L]\), mark just \(L\), and apply
that base change to the whole interval. This is a coCartesian
lift for \(e_0\). To verify the assertion, an ensuing selection
\(L'\subseteq L\) has domain exactly the interval spanned by
\(L'\) in the original ordinal. Hence any partial injection
over the composite factors uniquely on ordinals through the
displayed trimming and unmarking. On that interval the remaining
factorization is the universal property of cartesian change of
flags. More explicitly, restriction to a subchain retaining
both ends is a map of right fibrations over the ambient scheme
index, or of left fibrations after taking opposites. A change
of the selected flag thus lifts by pulling back the whole flag,
and is coCartesian over the change of the selected flag.
This remains true after restricting to the smaller interval,
since the restricted square is again cartesian. For split flags
the base is the scheme carrying the bundles. Pull back each
summand and use the given isomorphisms on the block sums.
In forward order the interval \([i,j]\) has base \(X_i\).
Under \(S'\to S\) this becomes \(S'\times_S X_i\), and the
retained summands are pulled back to this new base. This
identifies restriction before and after the change of base,
also for nested intervals.

The fiber over a flag has initial object that very flag with
all vertices marked. The map to any refinement is the inclusion
of its marks with the specified identification on them.
For any \(\rho\in\mathcal I\) the inclusion of this fiber into
\((e_0\downarrow\rho)\) has a left adjoint by the coCartesian
lifts just described. Thus the comma category is weakly
contractible. Quillen's Theorem~A \cite[Th.~7.2.3.1]{Ker}
proves initiality. This proves \eqref{eq:blocks}, naturally for
restriction to split flags.

\emph{The normalized lift.}
Let \(\mathcal A_1\subset\mathcal A\) consist of
\(([n],\{0,n\})\) for \(n\ge1\). On this index we have a
specified point \(t\) of the limit of \(H\), namely Tang's
deformation trace of the composite on every flag. Indeed a map
of such shapes retains the endpoints and only inserts parameters.
In fact \(([1],\{0,1\})\) is initial in \(\mathcal A_1\).
Thus specifying \(t\) amounts to giving the natural family on
single immersions, and its value on a longer flag is obtained
by taking the composite immersion. Likewise on the split index,
the normalization path of Lemma~\ref{lem:section} on a single
bundle identifies \(t|_{\spfl}\) with the restriction of the
split system on all of \(\mathcal A_1\). On a longer flag this
is the path for the total bundle \(\bigoplus V_j\).

Consider the square
\begin{equation}\label{eq:normalizedblocks}
\begin{tikzcd}[column sep=3em,row sep=1.6em]
 \displaystyle\lim_{\mathcal A}H\arrow[r]\arrow[d]&
 \displaystyle\lim_{\mathcal A}H^{\spfl}\arrow[d]\\
 \displaystyle\lim_{\mathcal A_1}H\arrow[r]&
 \displaystyle\lim_{\mathcal A_1}H^{\spfl}.
\end{tikzcd}
\end{equation}
The horizontal maps are equivalences. Indeed the natural map
of Kan extensions is, at each shape, the product of the restriction
maps of Theorem~\ref{thm:detect} by the first formula of
\eqref{eq:blocks}. The square is therefore cartesian. Apply it
to \(t\), the specified split system and their identification.
The resulting space of lifts is contractible. The second formula
of \eqref{eq:blocks} gives the desired system with the prescribed
deformation arrows. The fiber over the split system alone is
also contractible by the top equivalence. We have not identified
the resulting binary homotopy with Tang's particular homotopy.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:coherent}]
For general \(E\) the top arrow of \eqref{eq:normalizedblocks}
is still an equivalence by the same product calculation.
By \eqref{eq:blocks} it is restriction of systems. The assertion
on paths follows by taking fibers over their endpoints.
\end{proof}

\Needspace{14\baselineskip}
\subsection*{Comparing two given systems}

For the integral and Adams comparisons we need only a path between
two systems that already exist. The following argument uses the
end formula for natural transformations. It is independent of
the construction by marked intervals in \eqref{eq:blocks}.

\begin{lemma}[Comparison on closed flags]\label{lem:pathdetect}
Let \(F,G\) be two systems on closed flags with the same prescribed
vertices \(E\) and the same transport \(P_a\), either \(a_\act\)
or \(a_*\). Order a flag \(\sigma\) in the direction of its arrows
by \(X_i=Z_{n-i}\), and write \(P_{ij}\) for transport along
\(X_i\to X_j\). Suppose that for each \(n\) restriction to split
flags is an equivalence on the space
\[
 B^n(P)=\lim_{\sigma\in\cF_n^{\rm op}}
       \Map_{E_{X_n}}(P_{0n}E_{X_0},E_{X_n}).
\]
Then restriction induces an equivalence on path spaces from
\(F\) to \(G\) with the vertices fixed. For \(P_a=a_\act\)
the hypothesis holds by \eqref{eq:univ} and
Theorem~\ref{thm:detect}.
\end{lemma}

\begin{proof}
\emph{One flag.}
Let \(\mathcal P_n\) be the nonempty subsets of \([n]\)
ordered by inclusion. Marking \(C\) with extremes \(i,j\) gives
\[
 M_\sigma(C)=\Map_{\Dia_\sigma}(F_\sigma(i),G_\sigma(j))
            \simeq\Map_{E_{X_j}}(P_{ij}E_{X_i},E_{X_j}).
\]
There is just one arrow \(i\to j\) in the base. The first
expression supplies the functoriality by the mapping-space
bifunctor. In the convention of \cite[Ex.~2.5 and Def.~2.6]{GHN},
\(\mathrm{Tw}([n])^{\rm op}\) is the poset of intervals ordered
by inclusion. Taking the interval hull is left adjoint to
including intervals in \(\mathcal P_n\), hence initial. Thus
\cite[Prop.~5.1]{GHN} gives
\[
 \Map_{\mathrm{Sect}(\sigma)}(F_\sigma,G_\sigma)
          \simeq\lim_{\mathcal P_n}M_\sigma .
\]
Indeed imposing that a transformation lie over the identity
takes a fiber over the contractible endomorphism space of
\(\id_{[n]}\).

\emph{Restriction of the end.}
For an injection \(\alpha\), the extremes of \(\alpha C\)
are the images of the extremes of \(C\), even if \(\alpha\)
skips intermediate vertices. The end formula respects this
restriction on the entire cone. Explicitly, a transformation
\(H:[n]\times[1]\to\Dia_\sigma\) gives the cone
\[
 \mathrm{Tw}([n])^{\rm op}
   \xrightarrow{\,(-,\,0\to1)\,}
       \mathrm{Tw}([n]\times[1])^{\rm op}
   \xrightarrow{\mathrm{Tw}(H)^{\rm op}}
       \mathrm{Tw}(\Dia_\sigma)^{\rm op}
\]
over \(F_\sigma^{\rm op}\times G_\sigma\), since the final
twisted arrow category classifies mapping spaces
\cite[Rem.~2.3 and proof of Prop.~5.1]{GHN}. This description
is natural under precomposition on the ordinal and postcomposition
by a functor of transports, including pullback by proper exchange.

\emph{All flags.}
Write a marking as an injection \(c:[l]\hookrightarrow[n]\).
Let \(\mathcal D\) consist of pairs \((\sigma,c)\). An arrow
to \((\tau,d)\) consists of an arrow \(\sigma\to\tau\) in
\(\mathcal I\) selecting \(\alpha:[m]\hookrightarrow[n]\)
and changing base, and an injection \(\beta\) with
\(c=\alpha d\beta\). The preceding naturality defines a functor
\(M(\sigma,c)=M_\sigma(\operatorname{im}c)\) on this
Grothendieck construction. It enlarges the marking to
\(\operatorname{im}(\alpha d)\), then restricts.

Compute \(\lim_{\mathcal D}M\) along the two projections
\[
 \mathcal I\xleftarrow{\,u\,}\mathcal D
           \xrightarrow{\,p\,}\Delta_{\rm inj},\qquad
 u(\sigma,c)=\sigma,\qquad p(\sigma,c)=[l].
\]
Both are cartesian fibrations. The lifts into \((\tau,d)\)
use \((\sigma,\alpha d)\) for \(u\) and \((\tau,d\beta)\)
for \(p\), by the factorization above. Thus right Kan extension
is computed on fibers, whose inclusions into the comma categories
have right adjoints by cartesian lifting. Along \(u\) we obtain
the ends above, so the limit parametrizes compatible transformations.

In the fiber of \(p\) over \([l]\), selection
\((\sigma,c)\mapsto\sigma|_c\) is left adjoint to fully
marking flags in \(\cF_l^{\rm op}\), since a map to a fully
marked flag must select exactly \(c\) before changing base.
Selection is therefore initial, and its unit is sent by \(M\)
to an equivalence. Hence \((p_*M)([l])\simeq B^l(P)\).
For any \(\beta:[r]\hookrightarrow[l]\) put \(i=\beta(0)\),
\(j=\beta(r)\). On a full flag \(\sigma\) the structure map
takes a family \(h\) to
\[
 P_{0l}E\xrightarrow{P_{il}F_{0i}}P_{il}E
 \xrightarrow{P_{jl}(h_{\sigma|_\beta})}P_{jl}E
 \xrightarrow{G_{jl}}E .
\]
This is cartesian lifting followed by enlargement to the full
marking. Inner faces retain both endpoints. Dropping either end
introduces the corresponding outer arrow. The formula includes
\(i=j\), and all iterated faces come from \(M\).

Restriction to split flags preserves the lifts and full markings,
so the comparison of the \(p_*M\) diagrams is the hypothesized
equivalence in each degree. The vertex diagram alone uses
singleton markings, hence has limit \(B^0(P)\). Take fibers
of degree-zero evaluation at the identity family. All resulting
transformations are equivalences, detected at the vertices.
Since cores and fibers commute with limits, these fibers are the
required path spaces.
\end{proof}

\section{Descent and transitivity of the sphere trace}\label{sec:charts}

\begin{theorem}[The proper trace]\label{thm:proper}
For every proper quasi-smooth \(f:X\to Y\) there is a trace
\(\Tr_f:f_\act\one_X\to\one_Y\), independent of charts and
stable under derived base change. It is \eqref{eq:span} on a
global smooth presentation and \(\tau_f\) for a closed immersion.
A system of twisted proper traces agreeing coherently with the
normalized closed system recovers this trace after extension of
coefficients.
\end{theorem}

We give the diagram construction once for an arbitrary finite
poset. For descent we use the poset of intersections, and for
composition its product with the ordered pair \(0<1\).

\point{Sections over a poset}
We use one description of sections twice. For a finite poset \(D\)
write \(D_{j/}\) for the targets of arrows out of \(j\) and \(D_{/j}\)
for the sources of arrows into \(j\). Include \(j\) in both.
For a cartesian fibration classified by \(F:D^{\rm op}\to
\mathrm{Cat}_\infty\), and a coCartesian one classified by
\(G:D\to\mathrm{Cat}_\infty\), the spaces of all sections are,
respectively,
\begin{equation}\label{eq:sections}
 \operatorname{Nat}_{D^{\rm op}}(D_{-/},F),\qquad
 \operatorname{Nat}_{D}(D_{/-},G).
\end{equation}
Here \(\operatorname{Nat}\) denotes the mapping space in the
functor category. This is the section formula of
\cite[Theorem 4.5, Proposition 7.1 and Corollary 7.7]{GHN},
after taking cores. In the first formula one pulls the diagram
on \(D_{j/}\) into the fiber at \(j\). In the second one pushes
the diagram on \(D_{/j}\) into that fiber. Evaluation at the identity
recovers the section. In both formulas restriction along
\(d:D'\to D\) precomposes the component at \(d(j)\) with the
induced functor of slices. This follows directly from the transport
description. In particular the formulas retain all face comparisons.

\point{Diagrams of embeddings}
Let \(a_i:T_i\hookrightarrow M_i\) be a \(D\)-diagram of
quasi-smooth closed immersions over \(S\), with \(p_i:M_i\to S\)
smooth separated. For \(j\to i\) assume \(r_{ji}:M_j\to M_i\)
smooth separated and \(T_j\to T_i\) quasi-smooth. Then
\begin{equation}\label{eq:common}
 h_{ji}:T_j\longrightarrow W_{ji}:=T_i\times_{M_i}M_j
\end{equation}
is a quasi-smooth closed immersion. Indeed it is closed on
classical truncations since its composite with the closed
immersion \(W_{ji}\to M_j\) is \(a_j\). Its cotangent complex
is the cofiber of the map from the pullback of
\(\Omega_{W_{ji}/T_i}\) to \(L_{T_j/T_i}\), hence has amplitude
\([-1,0]\). The map is locally of finite presentation since
\(T_j\) and \(W_{ji}\) are so over \(T_i\).

\begin{lemma}[Augmentation and graphs]\label{lem:chartdiagram}
There is an augmented diagram in \(\MS(S)\)
\[
           Q^S_i=p_{i\sh}a_{i\act}\one
                    \xrightarrow{\alpha_i^S}\one_S ,
\]
where \(\alpha_i^S\) is adjoint to \(\tau_{a_i}\).
Let \(u:Y\to S\) be proper quasi-smooth and let the \(T_i\)
map compatibly to \(Y\). Suppose the graphs
\(\bar a_i:T_i\hookrightarrow \bar M_i=Y\times_S M_i\)
are quasi-smooth closed immersions. For their diagram over \(Y\)
there is an equivalence of underlying diagrams
\begin{equation}\label{eq:graphdiag}
                         Q^S\simeq u_\act Q^Y .
\end{equation}
The constructions are natural under restriction to subposets,
isomorphisms of diagrams and arbitrary derived base change.
The equivalence \eqref{eq:graphdiag} is compatible with iteration
of graphs. It compares the diagrams before augmentation.
\end{lemma}
\begin{proof}
\emph{The section.}
At \(j\) form a diagram of closed immersions indexed by
\(D_{j/}\) with one extra terminal vertex,
\[
           (j\to i)\longmapsto W_{ji},\qquad *\longmapsto M_j .
\]
For \(j\to i\to l\) the arrow \(W_{ji}\to W_{jl}\) is a pullback
of \(h_{il}\). Apply the closed system of
Proposition~\ref{prop:system} to this entire diagram. Indeed the
nerve of a finite poset is the homotopy colimit of its strict
chains along faces. In order of increasing dimension each new
simplex is attached along its boundary, a cofibration. Hence
the space of lifts is the limit of the spaces of lifts on those
chains, naturally for subposets and cartesian changes.

Transport the lift to the terminal fiber \(\MS(M_j)\) by the
remaining composites \(v_\act\). This sends \(b_\act C\to C'\)
to \((vb)_\act C\simeq v_\act b_\act C\to v_\act C'\).
The result is a diagram \(L_j:D_{j/}\to\MS(M_j)_{/\one}\)
whose value at \(j\to i\) is \(r_{ji}^*(a_{i\act}\one\to\one)\).
For \(k\to j\), the entire augmented diagram of schemes for
\(j\) pulls back to the restriction of the one for \(k\), since
\[
                  M_k\times_{M_j}W_{ji}\simeq W_{ki}.
\]
Hence \(r_{kj}^* L_j\simeq L_k|_{D_{j/}}\). For any string
the comparison is induced by the same pullback of the whole
diagram and the same filtered additivity \eqref{eq:compose}.
This gives the first natural transformation of \eqref{eq:sections}
with values in the slices over the units. Its section has
\(A_i=a_{i\act}\one\) and arrows
\begin{equation}\label{eq:transition}
 A_j\simeq\widetilde a_{i\act}(h_{ji})_\act\one
 \xrightarrow{\widetilde a_{i\act}\tau_{h_{ji}}}
 \widetilde a_{i\act}\one\simeq r_{ji}^* A_i ,
\end{equation}
where \(\widetilde a_i\) is the base change to \(M_j\).

\emph{Transport to the base.}
Adjoin \(M_\infty=S\) over one extra terminal vertex of \(D\).
The fibration of the categories \(\MS(M_i)\) with transitions
\(r^*\) is also coCartesian, with transports \(r_\sh\).
Transport the underlying section to \(\infty\) and use
\(p_{i\sh}\one\to\one_S\) for the augmentation. This gives
\(Q^S\) and \(\alpha^S\).

\emph{Graphs.}
Write \(u_j:\bar M_j\to M_j\) for the projections, including
\(u_\infty=u\). Before the extra ambient vertex the two
diagrams of closed immersions at \(j\) are canonically identical,
\[
             T_i\times_{\bar M_i}\bar M_j
                \simeq T_i\times_{M_i}M_j=W_{ji}.
\]
By the last face of the closed system their unaugmented lifts
therefore agree before transport. The transport to \(M_j\)
factors through that to \(\bar M_j\) followed by \((u_j)_\act\),
by \eqref{eq:compose}. This comparison respects all the slice
restrictions above by proper base change.

The functors \((u_j)_\act\) over the enlarged poset preserve
cartesian arrows by proper base change. They also preserve
coCartesian arrows. Indeed for any \(r:M_j\to M_i\), including
\(i=\infty\), the corresponding mate is
\[
             r_\sh (u_j)_\act \longrightarrow
                      (u_i)_\act\bar r_\sh .
\]
It is invertible by Lemma~\ref{lem:exchange} and projection,
since \(\Th(T_{u_j})=\bar r^*\Th(T_{u_i})\). Thus transport to \(\infty\)
gives \eqref{eq:graphdiag} on the entire diagram. For successive
graphs these functors compose by \eqref{eq:compose}. The comparison
with transport along each string is the one between coCartesian
lifts with fixed source, unique up to contractible choice.
This proves iteration compatibility. Pulling back the construction
uses the same \(W_{ji}\) after base change, proper base change
for their transports and smooth base change for \(r_\sh\).
Restriction uses the slice functors in \eqref{eq:sections}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proper}]
Take a finite open cover \(U_a\) of \(X\) with closed immersions
\(U_a\hookrightarrow M_a\) over \(Y\), where the \(M_a\) are smooth
separated over \(Y\). For existence use affine opens over affine
opens of \(Y\) and relative affine spaces there. Let \(\pq\)
be the nonempty subsets ordered by reverse inclusion. Set
\[
 j_I:U_I=\bigcap_{a\in I}U_a\hookrightarrow X,\qquad
 M_I=\prod_{a\in I,Y}M_a,\qquad i_I:U_I\hookrightarrow M_I .
\]
The product immersion is closed by pulling the multiple diagonal
of \(X/Y\) back to the product of the opens and then using the
product of the closed immersions. Transitivity gives cotangent
amplitude \([-1,0]\), and relative differentials vanish for a
closed immersion. For \(L\supset I\) the map \(U_L\to U_I\)
is open, so the transition hypothesis holds. The graphs
\(s_I:U_I\hookrightarrow X\times_Y M_I\) are closed by
Lemma~\ref{lem:graph} and quasi-smooth by Lemma~\ref{lem:open}.

Apply Lemma~\ref{lem:chartdiagram} to the embeddings and their
graphs. Denote the respective diagrams by \(Q^Y\) and \(Q^X\).
This gives two cones on one diagram,
\begin{equation}\label{eq:cones}
     f_\act\one_X\xleftarrow{\,f_\act\alpha^X\,}
     f_\act Q^X\simeq Q^Y\xrightarrow{\,\alpha^Y\,}\one_Y .
\end{equation}
\emph{Open descent.}
We check the left cone before applying \(f_\act\). By
Lemma~\ref{lem:open}, \(Q^X_I\simeq O_I:=j_{I\sh}\one_{U_I}\)
over \(\one_X\). For every \(L\to I\), open adjunction gives
\[
       \Map_X(Q^X_L,O_I)\iso\Map_X(Q^X_L,\one_X).
\]
In the end formula for natural transformations this is an
equivalence at every object of the twisted arrow category of
\(\pq\). Taking the limit therefore gives
\[
 \Map_{\mathrm{Fun}(\pq,\MS(X))}(Q^X,O)
 \iso
 \Map_{\mathrm{Fun}(\pq,\MS(X))}(Q^X,\operatorname{const}\one_X).
\]
Hence the cone lifts to the open diagram in a contractible space of ways
and every lift is an objectwise equivalence. The colimit of \(O\)
is \(\one_X\) by open descent, or by adjoining one open at a time
and using the two-open pushout on the union and its intersections.
The nerve of \(\pq\) has finitely many nondegenerate simplices,
so exactness suffices for \(f_\act\) to preserve this colimit.
We obtain
\begin{equation}\label{eq:glueb}
       f_\act\one_X\xleftarrow[\sim]{B_f}\colim_{\pq} Q^Y
                       \xrightarrow{A_f}\one_Y,\qquad
                   \Tr_f=A_f B_f^{-1}.
\end{equation}

\emph{Independence.}
For one chart this is \eqref{eq:span}. For a closed immersion
choose \(M=Y\). Its graph over \(X\) is the identity, whose trace
is the identity by the rank-zero split normalization. Thus
\(\Tr_f=\tau_f\). For two covers use their concatenation as an
indexed cover. Both subdiagrams preserve the two cones and induce
equivalences on colimits by the left cone. This proves independence.
The pulled-back diagrams give the two cones after any derived base
change by smooth and proper exchange and cartesianness of the
closed system. Affineness is immaterial after choosing the charts.

\emph{Comparison.}
Let \(R_a:a_\act E\to E\) be a
system on proper quasi-smooth flags, with a path on closed flags
to the extension of the normalized system. Tensor
\eqref{eq:cones} with \(E\) and use projection. The path compares
both cones simultaneously by restriction to the same shorter flags.
For each \(L\), in the diagram on \(\pq_{L/}\) for the graphs
\(s_I\), append the proper projection \(X\times_Y M_L\to M_L\)
after the ambient vertex. Apply the given system and transport
to \(M_L\). Omitting the intermediate ambient gives the cone for
\(i_I\), while keeping it gives the graph cone followed by
the pullback of \(R_f\). For instance at one index, with
\(g_I:X\times_Y M_I\to M_I\) and \(p_I:M_I\to Y\), this is the
triangle of smooth adjuncts
\[
\begin{tikzcd}[column sep=4em,row sep=1.8em]
 (i_I)_\act E \simeq (g_I)_\act(s_I)_\act E
       \arrow[r,"(g_I)_\act R_{s_I}"]\arrow[dr,swap,"R_{i_I}"]&
 (g_I)_\act E\simeq p_I^* f_\act E \arrow[d,"p_I^*R_f"]\\
 & E_{M_I}.
\end{tikzcd}
\]
The two terminal vertices and their edge pull back together on
the slices. Thus \eqref{eq:sections} gives a homotopy of cones.
After smooth adjunction and colimits,
\(A_f(E)=R_f B_f(E)\), proving the assertion.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[Transitivity on the sphere]\label{thm:compose}
For arbitrary proper quasi-smooth maps
\(X\xrightarrow f Y\xrightarrow g Z\), put \(h=gf\).
Under \eqref{eq:compose} there is an identification
\begin{equation}\label{eq:transitive}
 \boxed{\displaystyle
    \Tr_h=\Tr_g\circ g_\act(\Tr_f):
           h_\act\one_X\simeq g_\act f_\act\one_X
             \longrightarrow\one_Z .}
\end{equation}
In particular the inner trace in this formula is applied with
coefficient \(\Th(T_g)\) before \(g_*\). Also \(\Tr_{\id}=\id\).
\end{theorem}
\begin{proof}
The identity case follows from the closed normalization. We prove
the composition formula directly with two rows of charts.

\emph{Compatible covers.}
Choose affine opens \(V_a\) covering \(Y\) over affine opens of
\(Z\), embedded as closed subschemes of smooth separated
\(N_a/Z\). Over each \(V_a\) choose
a finite affine cover of \(f^{-1}V_a\) with closed embeddings into
affine spaces over \(V_a\). Repeat the label of \(V_a\) for each
such chart, retaining an empty chart if the inverse image is empty.
After relabelling we have a common index set and
\[
 \begin{tikzcd}[column sep=3.2em,row sep=1.7em]
 U_a\arrow[r,hook]\arrow[d]&V_a\times_Z L_a\arrow[r,hook]\arrow[d]&
 M_a=N_a\times_Z L_a\arrow[d]\\
 V_a\arrow[r,equal]&V_a\arrow[r,hook]&N_a ,
 \end{tikzcd}
 \qquad L_a=\A^{d_a}_Z .
\]
Take intersections \(U_I,V_I\) in \(X,Y\) and products
\(M_I,N_I\) over \(Z\). Write \(c_I:U_I\hookrightarrow M_I\)
and \(b_I:V_I\hookrightarrow N_I\). These are charts for \(h\)
and \(g\). Crucially, for \(f\) use
\[
              e_I=(f,c_I):U_I\hookrightarrow Y\times_Z M_I .
\]
These are exactly the intersection charts of the individual
graphs over \(Y\). They are closed by separatedness of \(Y/Z\)
and quasi-smooth since \(U_I\to Y\) is quasi-smooth and the
ambient is smooth over \(Y\). The graph over \(X\) of \(e_I\) is the graph
over \(X\) of \(c_I\), by
\(X\times_Y(Y\times_Z M_I)=X\times_Z M_I\).

\emph{The mixed arrows.}
Use \(D=\pq\times[1]\) over \(Z\), with row zero \(c\) and row one
\(b\). For \((L,0)\to(I,1)\), \(L\supseteq I\), the map
\(U_L\to V_I\) is a restriction of \(f\), hence quasi-smooth,
and \(M_L\to N_I\) is a smooth separated projection. Thus
\eqref{eq:common} gives the quasi-smooth closed immersion
\(U_L\hookrightarrow V_I\times_{N_I}M_L\) for every mixed
arrow. The two rows map compatibly to \(Y\) via \(f\) and the
open inclusions. Their graphs over \(Y\) are \(e_I\) and
\(t_I:V_I\hookrightarrow Y\times_Z N_I\), respectively.

\emph{The two augmentations.}
Take colimits over \(\pq\) in each row. Denote the maps between
rows over \(Z\) and over \(Y\) by
\[
    \lambda:C_c\to C_b,\qquad \mu:C_e\to C_t,
    \qquad C_c=\colim_{\pq}Q_c^Z,\quad C_e=\colim_{\pq}Q_e^Y ,
\]
and similarly for \(b,t\). Applying \eqref{eq:graphdiag} to
\(\pq\times[1]\) identifies \(\lambda\) with \(g_\act\mu\), since
\(g_\act\) preserves these finite colimits. Let
\(\epsilon_t:C_t\xrightarrow{\sim}\one_Y\) be the augmentation
for the graphs of the \(V_I\). The two augmentations give
\[
             A_g\lambda=A_h,\qquad \epsilon_t\mu=A_f .
\]
The graph over \(X\) is common to \(e\) and \(c\), so iteration in
\eqref{eq:graphdiag} gives \(B_h=g_\act B_f\) under
\(C_c\simeq g_\act C_e\). Also \(B_g=g_\act\epsilon_t\).
Consequently
\(B_g\lambda=g_\act A_f=g_\act(\Tr_f)\,B_h\).
Thus both squares commute,
\begin{equation}\label{eq:tworows}
\begin{tikzcd}[column sep=4.2em,row sep=2.5em]
 h_\act\one_X\arrow[d,swap,"g_\act\Tr_f"]&
 C_c\arrow[l,"B_h","\sim"']\arrow[d,"\lambda"]
      \arrow[r,"A_h"]&\one_Z\arrow[d,equal]\\
 g_\act\one_Y & C_b\arrow[l,"B_g","\sim"']
      \arrow[r,swap,"A_g"]&\one_Z .
\end{tikzcd}
\end{equation}
Inverting the two horizontal equivalences gives
\eqref{eq:transitive}. This uses the comparison on the mixed
arrows as well as on the individual rows.
\end{proof}

\Needspace{8\baselineskip}
\begin{proposition}[Compatibility on longer flags]\label{prop:tower}
The sphere traces admit a system on all proper quasi-smooth flags
in the sense of Section~\ref{sec:systems}. Its restriction to
closed flags is identified with Proposition~\ref{prop:system}.
\end{proposition}
\begin{proof}
Write \(\mathcal I_{\rm pr}\) for the proper flag index of
Section~\ref{sec:systems} and \(\mathcal L(\sigma)\) for the
space of lifts with vertices identified with the units. We will
construct a natural map of spaces
\begin{equation}\label{eq:presmap}
             B\mathcal R(\sigma)\longrightarrow\mathcal L(\sigma)
                    \qquad(\sigma\in\mathcal I_{\rm pr}),
\end{equation}
where \(B\mathcal R\) denotes the classifying space of a category
of presentations. We verify naturality before using contractibility.

\point{Presentations and their restriction}
Write \(\sigma=(X_0\to\cdots\to X_n)\) in the direction of its
arrows, with composites \(f_{ij}\). A presentation \(P\) is a
finite list of commuting diagrams over \(X_n\),
\[
\begin{tikzcd}[column sep=2.8em,row sep=1.5em]
 U_{a,0}\arrow[r]\arrow[d,hook]&U_{a,1}\arrow[r]\arrow[d,hook]&
 \cdots\arrow[r]&U_{a,n}\arrow[d,hook]\\
 M_{a,0}\arrow[r]&M_{a,1}\arrow[r]&\cdots\arrow[r]&M_{a,n}.
\end{tikzcd}
\]
At each \(i\), the \(U_{a,i}\) cover \(X_i\) by quasi-compact
opens. The upper arrows restrict the arrows of \(\sigma\), the
vertical arrows are closed immersions and the lower arrows and
\(M_{a,n}\to X_n\) are smooth separated. To obtain a list, start
with affine opens of \(X_n\) and work backwards as in
Theorem~\ref{thm:compose}. At each step embed an affine chart
in an affine space over the next open, taking the product of the
next ambient with that affine space over \(X_n\). Repeat later
labels as necessary and allow empty opens. In \(\mathcal R(\sigma)\)
a morphism is an increasing injection of label sets with
isomorphisms of the retained diagrams, including their structure
maps. We keep the spaces of these identifications.

An arrow \(\gamma:\sigma\to\sigma'\) selects
\(\delta:[m]\hookrightarrow[n]\) followed by a cartesian change
to \(\sigma'=(Y_0\to\cdots\to Y_m)\), with
\(v_i:Y_i\to X_{\delta i}\). Use the same labels and put
\begin{equation}\label{eq:facecharts}
 U'_{a,i}=Y_i\times_{X_{\delta i}}U_{a,\delta i},\qquad
 M'_{a,i}=Y_m\times_{X_n}M_{a,\delta i}.
\end{equation}
Here \(Y_m\to X_n\) is \(f_{\delta m,n}v_m\).
The embedding uses both the map to \(Y_m\) and the old embedding.
Indeed it is the base change along \(v_m\) of the graph over
\(X_{\delta m}\). This graph is closed by separatedness and
quasi-smooth by transitivity. The ambient arrows are smooth
separated by composition and base change.

In particular, an inner face composes the intervening maps, an
initial omission discards rows, and omission of the last vertex
changes the ambient by a graph. The opens in the last case remain
the opens of the retained rows. For a further face and base change
ending at \(Z_l\), the ambient comparison is
\[
 Z_l\times_{Y_m}(Y_m\times_{X_n}M_{a,\delta i})
          \simeq Z_l\times_{X_n}M_{a,\delta i}
\]
at a retained row \(i\) of \(\sigma'\). The corresponding comparison
of opens takes place at the retained vertex. These identifications
preserve the embedding maps by their two projections and satisfy
all iterated comparisons by the universal property of pullbacks.
They act label by label, so define
\(\mathcal R:\mathcal I_{\rm pr}\to\mathrm{Cat}_\infty\).

\point{A lift for a presentation}
Let \(\pq_P\) be the nonempty subsets of the labels in reverse
inclusion. Write \(U_{I,i}\) for the intersection in \(X_i\) and
\(M_{I,i}\) for the product over \(X_n\). For each \(k\) use the
diagram of graphs over \(X_k\)
\begin{equation}\label{eq:rows}
       U_{I,i}\hookrightarrow X_k\times_{X_n}M_{I,i},
              \qquad (I,i)\in\pq_P\times[k].
\end{equation}
The product maps are closed by separatedness of \(X_i/X_n\),
and the graphs by separatedness of \(X_k/X_n\). Each is quasi-smooth
by transitivity. On \((L,i)\to(I,j)\) the map of opens restricts
\(f_{ij}\) and the ambient map is smooth separated. Apply
Lemma~\ref{lem:chartdiagram} and take colimits in \(\pq_P\).
We obtain an augmented diagram
\(\widehat D^k(P)=(D^k(P)\to\one_{X_k})\) on \([k]\).
Only the last component
\(D^k_k(P)\to\one_{X_k}\) is required to be invertible. This
is open descent for the graphs of the opens of \(X_k\), as in
Theorem~\ref{thm:proper}.

For \(k\le l\) the diagram \eqref{eq:rows} is the graph over
\(X_k\) of the first \(k+1\) rows at \(l\). Thus on underlying
diagrams, by \eqref{eq:graphdiag} and exactness,
\begin{equation}\label{eq:prefix}
       (f_{kl})_\act D^k(P)\simeq D^l(P)|_{[k]} .
\end{equation}
Iteration in Lemma~\ref{lem:chartdiagram} gives the comparisons
for all chains \(k\le l\le\cdots\). Since \([n]_{/k}=[k]\),
these are exactly the data of the second formula in
\eqref{eq:sections} with transports \((f_{kl})_\act\).
They give a section whose vertices are identified with the units
by the last augmentations. On an edge \(i\to j\) the source is
identified by \((f_{ij})_\act(D^i_i\to\one_{X_i})\), and the
arrow \(D^j_i\to D^j_j\) followed by the last augmentation is
the augmentation at \(i\). These are \(B_{f_{ij}}\) and
\(A_{f_{ij}}\) in \eqref{eq:glueb}. Hence the edge is \(\Tr_{f_{ij}}\).

\point{Naturality of the lift}
For the combined arrow \(\gamma\) above, put \(P'=\gamma P\).
For \(i\le k\le m\) the diagram \eqref{eq:rows} for \(P'\)
is the pullback along \(v_k\) of the selected rows at \(\delta k\).
The two identities proving this are
\[
\begin{aligned}
 U'_{I,i}&\simeq Y_k\times_{X_{\delta k}}U_{I,\delta i},\\
 Y_k\times_{Y_m}M'_{I,i}
   &\simeq Y_k\times_{X_{\delta k}}
      (X_{\delta k}\times_{X_n}M_{I,\delta i}).
\end{aligned}
\]
The first uses the cartesian square of vertices \(i,k\).
The second uses commutation of products with pullback. They
identify the graph maps as well, so on \emph{augmented} diagrams
we have
\begin{equation}\label{eq:allfaces}
 \widehat D^k(P')\simeq
       v_k^*\big(\widehat D^{\delta k}(P)\circ\delta_{\le k}\big),
 \qquad \delta_{\le k}:[k]\hookrightarrow[\delta k].
\end{equation}
This identifies the last augmentations, including when
\(\delta m<n\). After forgetting the augmentations it intertwines
\eqref{eq:prefix} by proper base change
\((f'_{kl})_\act v_k^*\simeq v_l^*(f_{\delta k,\delta l})_\act\)
and naturality of the graph comparison. This is precisely restriction
of the section in \eqref{eq:sections}. For a string of arrows the
same equations are the iterated pullback identities of
\eqref{eq:facecharts} applied to the whole diagram \eqref{eq:rows}.

An inclusion of lists \(P\to P^+\) induces maps
\(\widehat D^k(P)\to\widehat D^k(P^+)\) by restriction to the
retained subsets followed by the colimit map. At the last vertex
these maps are equivalences over the unit by open descent.
By \eqref{eq:prefix} they are equivalences on every row. They
therefore give paths in the space of lifts with the specified
vertex identifications. For nested inclusions these are maps of
colimits induced by the composite inclusion of subposets. Moreover
\eqref{eq:allfaces} holds before taking colimits on each retained
subposet. Thus restriction along \(\gamma\) and enlargement of
the list commute on the diagrams themselves. Functoriality of
colimits supplies the comparisons for arbitrary strings of
inclusions interspersed with flag maps. Explicitly, over
\(\gamma\) an inclusion \(\gamma P\to R\) gives the comparison
\[
 v_k^*\big(\widehat D^{\delta k}(P)\circ\delta_{\le k}\big)
       \xleftarrow[\sim]{\eqref{eq:allfaces}}
       \widehat D^k(\gamma P)\xrightarrow{\sim}\widehat D^k(R).
\]
This constructs \eqref{eq:presmap}, since a functor into a space
factors through the classifying space.

\point{Removing the presentation}
For each fixed \(\sigma\) concatenate with one presentation
\(P_0\). The natural maps
\[
          P\longrightarrow P\amalg P_0\longleftarrow P_0
\]
contract \(B\mathcal R(\sigma)\). No compatible choice of \(P_0\)
as \(\sigma\) varies is needed. The canonical map
\(B\mathcal R\to *\) is an objectwise equivalence of functors,
so precomposition gives an equivalence
\[
  \lim_{\mathcal I_{\rm pr}}\mathcal L
   =\operatorname{Nat}(*,\mathcal L)
       \iso\operatorname{Nat}(B\mathcal R,\mathcal L).
\]
The preimage of \eqref{eq:presmap} gives the required system.
Contractibility here concerns descent of this specified family.

On closed flags the one-label presentation \(U_i=X_i,\ M_i=X_n\)
is natural by \eqref{eq:facecharts}. At \(X_k\) the ambient is
\(X_k\) at every row. Omitting the extra terminal vertex in the
construction of Lemma~\ref{lem:chartdiagram} recovers the original
closed lift transported to \(X_k\). The last augmentation is
\(\tau_{\id_{X_k}}\simeq\id\) by rank-zero normalization.
These identifications respect \eqref{eq:allfaces}, so the
restriction agrees as a system with Proposition~\ref{prop:system}.
The assertion concerns face maps and cartesian changes. It imposes
no degeneracy conditions.
\end{proof}

\section{Application to direct image in algebraic K-theory}\label{sec:lift}

Take \(\kk=\mathrm{KGL}\), representing nonconnective \(K\)-theory
of perfect complexes. To compare traces by Theorem~\ref{thm:proper}
we need a path of systems on closed flags. We construct direct image on whole flags,
use products to compare the two systems on split flags, and
apply the path criterion of Lemma~\ref{lem:pathdetect}.
This comparison needs no extension of a system from split flags.

\begin{lemma}[Periodic modules]\label{lem:periodic}
Let \(\mathcal D_S\) be the category of Nisnevich sheaves of spectra
on smooth \(S\)-schemes satisfying elementary blowup excision,
before inverting \(T\). Put \(A_S(U)=K(U)\), with Bott class
\(b:T\to A_S\) given by \(1-[\cO(-1)]\). We have
\(\kk_S\simeq(\Sigma^\infty_T A_S)[b^{-1}]\). The zeroth \(T\)-level
\[
 \omega_S:\Mod_{\kk_S}\MS(S)\longrightarrow\Mod_{A_S}(\mathcal D_S)
\]
identifies the source with the full subcategory of \(D\) for which
the adjoint \(D\to\underline{\mathrm{Hom}}(T,D)\) of the
\(b\)-action is invertible. For any finite family,
\begin{equation}\label{eq:multilinear}
 \Map_{\kk_S}\Big(\bigotimes_{\kk_S,i} C_i,D\Big)
 \simeq
 \Map_{A_S}\Big(\bigotimes_{A_S,i}\omega_S C_i,\omega_S D\Big).
\end{equation}
The same statements hold rationally.
\end{lemma}
\begin{proof}
Write \(A=A_S\). Localize \(\Mod_A(\mathcal D_S)\) at
\(T\otimes A\to A\) tensored with free modules on generators.
Adjunction gives the stated local objects. Free resolutions and
colimits give the same localization using all modules, so it is
symmetric monoidal.

To identify it, a colimit-preserving symmetric monoidal functor
out of \(\Mod_A(\mathcal D_S)\) amounts to such a functor \(F\)
out of \(\mathcal D_S\) and an algebra map \(F(A)\to\one\).
The extension sends \(C\) to \(\one\otimes_{F(A)}F(C)\), as is
checked on free modules and their bar resolutions. Factoring
through the localization requires that
\(F(T)\to F(A)\to\one\) be invertible. Thus \(F\) factors through
\(\MS(S)=\mathcal D_S[T^{-1}]\), and the algebra map factors
through \(B=(\Sigma^\infty_T A)[b^{-1}]\). This is exactly the
universal property of \(\Mod_B\MS(S)\). The right adjoint is
zeroth \(T\)-level with restriction of scalars.

The localized unit \(B\) has zeroth level \(A\), since \(A\) is
already local by the projective line formula. The algebra \(\kk_S\) has zeroth
level \(A\) and invertible Bott action
\cite[\S5.2 and 5.3.2--5.3.3]{AI}. Hence \(B\to\kk_S\) induced by
the identity of \(A\) is an equivalence by full faithfulness on
\(B\)-modules. Now \eqref{eq:multilinear} is monoidal adjunction,
compatible with substitution. Rationally the same proof applies,
since evaluation on smooth motives commutes with rationalization
by compactness.
\end{proof}

For any \(v:S'\to S\), a \(\kk_{S'}\)-module \(D\) and \(U\) smooth
over \(S\), adjunction gives
\begin{equation}\label{eq:zerodirect}
   (\omega_S v_*D)(U)=(\omega_{S'}D)(U\times_S S').
\end{equation}
Indeed the free module on the smooth motive of \(U\) pulls back
to the free module on its base change. Scalars act through ordinary
pullback \(K(U)\to K(U\times_S S')\). Its adjoint \(v^*\kk_S\to
\kk_{S'}\) is the absolute equivalence, since it pulls back line
bundles and the Bott class in the presentation of
\cite[Theorem 5.3.3]{AI}. These identifications respect products
and composition by pullback of the same tests.

\begin{proposition}[The perfect-complex trace]\label{prop:perf}
For a proper quasi-smooth \(a:R\to S\) there is a map of
\(\kk_S\)-modules
\[
       R_a:a_*\kk_R\longrightarrow\kk_S,\qquad
       (\omega_S R_a)(U)=K(\RR a_{U*}) .
\]
These maps form a system as in Section~\ref{sec:systems} with
transport \(a_*\) in place of \(a_\act\). The lift of a product
of flags over a common base is naturally equivalent to the
external product of their lifts, compatibly with grouping factors.
\end{proposition}
\begin{proof}
\emph{Direct image on spans.}
Use spans \(X\xleftarrow{p}W\xrightarrow{q}Y\), with \(q\)
proper quasi-smooth, composed by derived pullback. We use the
lax symmetric monoidal functor to spectra
\begin{equation}\label{eq:kspan}
       X\longmapsto K(X),\qquad (p,q)\longmapsto K(\RR q_*p^*).
\end{equation}
To construct it apply \cite[Theorem 5.17]{CLL} to
quasi-coherent complexes on qcqs derived schemes with \(I\) the
equivalences and \(P=E\) all maps. Pullbacks have right adjoints
satisfying base change and projection by \cite[Remark 1.11]{Khan}.
The cancellation, factorization and truncation hypotheses are
immediate, and the mixed exchange involves an equivalence.
Restrict the resulting functor to spans with the indicated right legs and then
to perfect complexes. This works by \cite[Remark 1.14 and
Lemma 1.15]{Khan}, since quasi-smooth maps are locally of finite
presentation and of finite Tor-amplitude. External tensor products
preserve perfect complexes and are exact separately. Apply lax
symmetric monoidal nonconnective \(K\)-theory
\cite[Corollaries 1.6--1.7]{BGT}. For spans over a base, pull the
external product back along the diagonal. This is natural in the
spans since their middle terms pull back to the relative products.

\emph{The lift.}
For \(X\to S\) put \(\mathcal K_S(X)(U)=K(X\times_S U)\).
By \eqref{eq:zerodirect} this is the zeroth level of the direct
image of \(\kk_X\). For spans over \(S\), apply \eqref{eq:kspan}
after product with \(U\) over \(S\). Backward spans for maps of
tests give naturality by the pullback rule. Products over \(U\)
with the identity span of \(U\) give \(A_S\)-linearity.

For a flag \(X_0\to\cdots\to X_n\) with composites \(a_{ij}\),
use Lemma~\ref{lem:periodic} to lift the whole \([k]\)-diagram of
these modules to a diagram \(D^k\) over \(X_k\). On \(U/X_k\) it is
\begin{equation}\label{eq:kprefix}
 K(X_i\times_{X_k}U)
 \xrightarrow{K(\RR(a_{ij}\times_{X_k}U)_*)}
 K(X_j\times_{X_k}U),\qquad i\le j\le k .
\end{equation}
Thus \(D^k_i=(a_{ik})_*\kk_{X_i}\), with \(D^k_k=\kk_{X_k}\).
For \(k\le l\) we have \((a_{kl})_*D^k\simeq D^l|_{[k]}\) by
\eqref{eq:zerodirect}, since on \(U/X_l\) the test at \(k\)
is \(U\times_{X_l}X_k\). These identifications are associative
by pullback. Now \eqref{eq:sections} gives the lift, with
every face obtained by selecting the corresponding rows.

For a cartesian change of flags with \(v:Y_k\to X_k\), define
the comparison at \(k\) by its adjoint under \(v^*\dashv v_*\).
On \(U/X_k\) use the pullbacks
\[
 K(X_i\times_{X_k}U)\longrightarrow
 K(Y_i\times_{X_k}U),\qquad i\le k .
\]
These are the adjoints of proper exchange by the pullback unit
and \eqref{eq:zerodirect}. They compare the whole diagrams by
composition of backward and forward spans in \eqref{eq:kspan}.
Successive changes compose the backward spans, also on the tests
at earlier vertices. Taking mates gives the cartesian comparisons
even for nonsmooth \(v\).

\emph{Products.}
Let \(X_\bullet=\prod_B X^\alpha_\bullet\). At \(X_k\) pull the
factor diagrams back by the projections and tensor over \(\kk_{X_k}\).
Their comparison with the product diagram has components
\begin{equation}\label{eq:kproduct}
 \boxtimes_{\alpha,B}(a^\alpha_{ik})_*\kk_{X_i^\alpha}
       \xrightarrow{\ \kappa_i\ }(a_{ik})_*\kk_{X_i}.
\end{equation}
The map is adjoint to the tensor of the pulled-back counits.
It is invertible by proper base change and projection, one factor
at a time. Projection for modules follows from the free case by
bar resolutions since the direct images preserve colimits.
Under \eqref{eq:multilinear}, on \(U/X_k\) it is the
multilinear pairing
\[
 \bigotimes_{\alpha,K(U)} K(W_\alpha)
       \longrightarrow K\Big(\prod_U W_\alpha\Big),
 \qquad W_\alpha=U\times_{X_k^\alpha}X_i^\alpha .
\]
Indeed the counit formula pulls each input to the product and
multiplies there. These are the backward spans for the projections
and multiplication in \eqref{eq:kspan}. Localizing the presheaf
tensor gives the sheaf pairing. No equivalence of the displayed
test spectra is required.

By \eqref{eq:kspan} these pairings are natural transformations
on \([k]\), with the forward spans of \eqref{eq:kprefix} as arrows.
For transport to \(l\ge k\), put \(U_k=U\times_{X_l}X_k\) on
each test \(U/X_l\). Pulling the inputs from
\(U\times_{X_l^\alpha}X_i^\alpha\) to
\(U_k\times_{X_k^\alpha}X_i^\alpha\) and multiplying over \(U_k\)
gives the pairing over \(U\), since both use the same projections
from \(U\times_{X_l}X_i\). The comparisons for iterated
transport and regrouping are the substitution maps of the same
lax monoidal functor. Thus \eqref{eq:kproduct} compares lifts
by \eqref{eq:sections}, including their face and base-change data.
\end{proof}

\Needspace{12\baselineskip}
\point{The zero section and the Bott class}
Let \(q:\operatorname{Tot}(V)\to S\) be a vector bundle with
zero section \(z\). Set
\begin{equation}\label{eq:korientation}
 r_V=\epsilon_q\,q_\sh R_z:
       q_\sh z_*\kk_S\longrightarrow\kk_S,\qquad
 \ell_V=r_V(\Theta_V\otimes\id):
       \Th(V)\otimes\kk_S\longrightarrow\kk_S .
\end{equation}
Projection identifies \(q_\sh z_*\kk_S\) with
\(q_\sh z_*\one\otimes\kk_S\). Under smooth adjunction the product
comparison \eqref{eq:kproduct} for zero sections is the tensor
of the adjuncts \(r_V\). Indeed the source comparison is induced
by the same tensor of counits as in \cite[Prop.~4.38]{Zhang},
and the smooth counits compose. This holds for every grouping
of the factors. Hence \(r\) is symmetric monoidal, and so is
\(\ell\) by Lemma~\ref{lem:section}.

Compactify \(z\) to \(\bar z:S\to D=\PP(V\oplus\cO)\).
The map \(R_{\bar z}\) restricts to \(R_z\) on the affine
chart and to zero off the section. By the unit description of
\(\Theta_V\) in Lemma~\ref{lem:section}, the class of \(\ell_V\)
in \(K_0(D,\PP(V))\) is therefore \([\bar z_*\cO_S]\) with its
zero restriction at infinity. The section is cut out by the
projection \(\cO(-1)\to V\), so the Koszul resolution gives
\[
 [\bar z_*\cO_S]=\lambda_{-1}(V^\vee\otimes\cO(-1)),
 \qquad \bar z^*[\bar z_*\cO_S]=\lambda_{-1}(V^\vee).
\]
The first class determines its relative lift since restriction
to \(\PP(V)\) is split surjective in every degree by the
projective bundle formula. For the trivial line, \(\ell_{\cO}\)
is multiplication by the Bott class \(1-[\cO(-1)]\) on
\(\PP^1\), an equivalence by Lemma~\ref{lem:periodic}.
Direct sums and Zariski descent now show that \(\ell_V\) and
hence \(r_V\) are equivalences for every \(V\).

\Needspace{10\baselineskip}
\point{Extending a path to perfect complexes}
Work in commutative monoids in Zariski sheaves of spaces on
derived schemes. Write \(\mathcal P(S)\) for the Picard space of
\(\kk_S\)-modules and \(\mathcal K\) for the sheafification of
the connective \(K\)-theory space of perfect complexes. The first
is a sheaf by descent for modules and invertibility, and is
grouplike. By Zariski-local group completion \cite[\S7]{CF},
restriction is an equivalence of \emph{spaces}
\[
 \Map_{\mathrm{CMon}}(\mathcal K,\mathcal P)
     \xrightarrow{\sim}
 \Map_{\mathrm{CMon}}(\Vect,\mathcal P).
\]
Use the two points \(A\mapsto\Th(A^\vee)\otimes\kk\) and the
constant unit. On bundles the arrows \(\ell_{A^\vee}\) give a
path between their restrictions. Indeed \eqref{eq:kproduct}
compares the zero sections for every finite direct sum, including
permutations and substitutions, and \(\Theta\) is monoidal.
The Koszul calculation above checks invertibility of these
arrows. Taking path spaces with these endpoints fixed therefore
extends the specified path, with its restriction, in a contractible
space of ways. Write
\[
 v_A:\Th(A^\vee)\otimes\kk\xrightarrow{\sim}\kk,\qquad
 u_W=v_{W^\vee}:\Th(W)\otimes\kk\xrightarrow{\sim}\kk .
\]
In particular \(u_V\simeq\ell_V\) for a bundle \(V\).
Here duality acts on the \(K\)-theory space, and \(v\) can be
applied directly to cotangent complexes.

\point{Identifying the orientation}
The maps \(v_A\) give a ring map \(\mathrm{PMGL}\to\kk\)
by the periodic Thom colimit of \cite[\S7]{CF}. Its entry at
\(A\) uses \(\Th(A^\vee)\) in our convention. The trivial line
gives the Bott class. For \(A=L\) a line, the zero-section
restriction is \(1-[L]\), so \(c(L)=[L]-1\) by
\cite[Prop.~6.8]{CF}. This calculation holds for the universal
line by the projective bundle formula on finite projective
spaces and surjectivity in the adjacent degree \cite[Th.~5.3]{CF}.
By \cite[Cor.~7.8]{CF} the ring map agrees in the homotopy
category with the periodic orientation of Section~\ref{sec:orient}.
At \(A=W^\vee\) of rank \(r\) the periodic colimit restores the
factor \(\beta^r\) to the Thom class of \(A-r[\cO]\). Thus
\(u_W\) represents the adjoint of \(t_{\kk}(W)\) after periodization.
We use this uniqueness only to identify individual classes.

\Needspace{12\baselineskip}
\point{Cotangent filtrations and all faces}
Here is how the path \(v\) compares the two transports in
\eqref{eq:compose}. Let \(\sigma\) be a proper quasi-smooth flag
\(Z_n\to\cdots\to Z_0\) with composites \(a_{ji}:Z_j\to Z_i\).
On \(Z_n\) form the diagram
\[
 D^\sigma_{ij}=a_{nj}^*L_{Z_j/Z_i}\quad(0\le i\le j\le n),
 \qquad D^\sigma_{ij}\longrightarrow D^\sigma_{ik}
                  \longrightarrow D^\sigma_{jk}\quad(i\le j\le k).
\]
To obtain the whole diagram at once, put
\(C_i=a_{ni}^*L_{Z_i/\Spec\Z}\) in quasi-coherent complexes.
The maps \(C_i\to C_j\) form a diagram by functoriality of
the absolute cotangent complex, and
\(D^\sigma_{ij}\simeq\operatorname{cofib}(C_i\to C_j)\)
by transitivity. Only these cofibers need be perfect. Thus
the \(D^\sigma_{ij}\) are the subquotients of the single
filtration \(D^\sigma_{00}\to\cdots\to D^\sigma_{0n}\).
This gives an object
of \(S_n\Perf(Z_n)\) in the sense of \cite[\S7.1]{BGTU}.
For every \(\alpha:[m]\hookrightarrow[n]\) the subquotient
diagram of the selected flag satisfies
\[
 a_{n,\alpha(m)}^*D^{\sigma|_\alpha}_{ij}
        \simeq D^\sigma_{\alpha(i),\alpha(j)} .
\]
Omitting the ambient takes quotients by the discarded initial
piece. Omitting the source pulls the shorter diagram back to
\(Z_n\). An inner omission groups successive quotients. For
nested selections these identifications compose by pullback
of the same relative cotangent complexes. They also commute
with cartesian changes of the flag. We use the formula on each
subflag over its own source, without detecting maps by pullback
to \(Z_n\).

More explicitly, use the simplex of
\(\lvert(S_\bullet\Perf(Z_n))^\simeq\rvert\) represented by
this diagram. All its vertices are zero and its \((i,j)\)-edge
is \(D^\sigma_{ij}\). This realization deloops the connective
\(K\)-theory space, naturally for exact functors and direct
sums \cite[\S7.1]{BGTU}. Map it to \(B(\mathcal K(Z_n))\)
by delooping the sheafification map and apply \(Bv\).
For \(n=2\)
it compares \(v_{L_{Z_2/Z_0}}\) with
\(a_{21}^*v_{L_{Z_1/Z_0}}\otimes_{\kk}v_{L_{Z_2/Z_1}}\).
In every dimension its restrictions are the comparisons just
described on the subquotient diagrams. The use of \(v\) keeps
the outer factor first. For each interval \([i,j]\) apply
\((a_{ji})_*\) over its own source \(Z_j\). Projection moves
each pulled-back factor past the inner direct images, exactly
as in \eqref{eq:compose}. These are natural equivalences of
functors, so they carry the whole simplex and its faces to the
comparison of \(a_\act\) with \(a_*\) whose edge is
\(a_*(v_{L_a}\otimes_{\kk}\id)\). Direct sums give the same
compatibility for external products.

\Needspace{12\baselineskip}
\begin{theorem}[Integral comparison]\label{thm:integral}
With periodic coordinate \(c(L)=[L]-1\), the geometric
\(K\)-theory trace of Theorem~\ref{thm:change}, with the period
absorbed, is \(R_f\) for every proper quasi-smooth \(f\).
\end{theorem}
\begin{proof}
Transport Proposition~\ref{prop:perf} by the preceding
identification. This gives the twisted proper system
\[
          \widetilde R_a=R_a\circ a_*v_{L_a}
                         =R_a\circ a_*u_{T_a}.
\]
Theorem~\ref{thm:proper} requires a path from its restriction
to closed flags to the given system \(\tau\otimes\kk\).
For this comparison the long-edge spaces of
Lemma~\ref{lem:pathdetect} are exactly \(\cC_{\kk}(n)\) by
proper projection and free module adjunction. Thus
Theorem~\ref{thm:detect} reduces the problem to a path on split
flags. This uses only the existence and split normalization
of the system of Proposition~\ref{prop:system}.

For the zero section \(z\), apply \(v\) to the triangle
\(V^\vee\to0\to L_z\) for \(qz=\id\). It identifies \(v_{L_z}\)
with the dual of \(\ell_V^{-1}\). Under smooth adjunction,
moving \(\Th(-V)\) to the target, the edge \(\widetilde R_z\)
therefore corresponds to
\begin{equation}\label{eq:monpath}
  \ell_V^{-1}r_V
   =\big(r_V(\Theta_V\otimes\id)\big)^{-1}r_V
   \simeq\Theta_V^{-1}\otimes\id_{\kk_S}.
\end{equation}
The right side represents the normalized edge of
Proposition~\ref{prop:system}. The triangle respects direct
sums, and cancellation takes place among monoidal equivalences.
Thus \eqref{eq:monpath} is a path of monoidal families of arrows.

For \(V_1,\ldots,V_n\) pull these paths back along the switches
at \(j\to j-1\) and take their external product. Its endpoints
are the two split systems by \eqref{eq:kproduct}, unitality of
\eqref{eq:kspan} and the construction of the normalized system.
For a retained chain \(b_m>\cdots>b_0\), the factors with
\(j\le b_0\) are units, those with \(j>b_m\) give base change
to \(Z_{b_m}\), and those with \(b_{i-1}<j\le b_i\) give
the path for the sum over that block. The same rule includes
a singleton. Regrouping these blocks and pulling back once
more agree with a single restriction by monoidality and
naturality of the path. This gives the required path of split
systems with fixed vertices.

Lift it by Lemma~\ref{lem:pathdetect} and apply
Theorem~\ref{thm:proper}. We obtain
\(\Tr_f(\kk_Y)\simeq R_f\circ f_*u_{T_f}\).
The first arrow of \eqref{eq:oriented} after periodization is
\(f_*(u_{T_f}^{-1})\), since \(t_{\kk}(-T_f)\) is adjoint
to \(u_{-T_f}\). The factors cancel.
\end{proof}

\Needspace{11\baselineskip}
\section{Application to rational motivic cohomology}\label{sec:character}

Put \(H=\kk_\Q^{(0)}\) and \(P H=\bigoplus_{a\in\Z} H\tw a\).
By \cite[Proposition 9.13, Theorem 9.16 and Remark 9.20]{AHI}
there is an equivalence of absolute commutative ring spectra
\begin{equation}\label{eq:ch}
 \ch:\kk_{\Q}\iso P H,\qquad
 \ch^{-1}|_{H\tw a}=\beta^a\cdot\iota ,
\end{equation}
where \(\iota:H\to\kk_\Q\) is the weight-zero inclusion.
The period \(u:T\to P H\) of weight one corresponds to
\(\beta=[\cO(1)]-1=1-[\cO(-1)]\) on \(\PP^1\). Write \(\ch_a\)
for the projection to weight \(a\), allowing rationalization
on the source. The unit of \(\MS(S)\) is compact, so evaluation
on \(S\) gives the direct sum in \eqref{eq:main} in every degree.

\point{The additive coordinate}
For a line bundle \(L\), put \(x_L=\ch_1([L])\). Then
\[
                   c_1^H(L)=x_L,\qquad \ch([L])=\exp(x_L).
\]
First take \(L=\cO(1)\) on a finite projective space, where
\([L]-1\) is nilpotent. Since \(\psi^2([L])=[L]^2\),
\(\log[L]\) has eigenvalue \(2\), hence pure weight one
\cite[Example 9.6 and Proposition 9.13(iv)]{AHI}. Exponentiating
gives the formula there. It holds universally, weight by weight,
since \(\mathrm{Pic}\simeq\colim_N\PP^N\) in \(\MS\) and the
projective bundle formula gives surjective restrictions in every
degree \cite[Theorem 5.3]{CF}. The same argument on finite products
gives additivity under tensor product. The restriction on \(\PP^1\)
is normalized by \(\beta\), so \(x_L\) defines the additive orientation.

\point{Todd components}
For a perfect complex \(W\) define
\begin{equation}\label{eq:todd}
 \begin{aligned}
  \log\frac{z}{1-e^{-z}}&=\sum_{j>0} b_j z^j,\\
  \td_t(W)&=\exp\!\left(\sum_{j>0} b_j\,j!\,\ch_j([W])\,t^j\right),
     &\td_a(W)&=[t^a]\,\td_t(W).
 \end{aligned}
\end{equation}
Each coefficient is a finite polynomial, zero for \(a<0\).
Additivity of \(\ch_j\) gives multiplicativity for triangles.
For a line bundle the series is \(t x_L/(1-e^{-t x_L})\).
In particular \(\td_t(\cO)=1\). We justify setting \(t=1\)
for arbitrary perfect complexes in the next lemma.

\begin{lemma}[Thom comparison for perfect complexes]\label{lem:thom}
For every perfect \(W\) on a qcqs derived scheme \(S\), the series
\(\td_t(W)\) is a polynomial and \(\td(W)=\td_t(W)|_{t=1}\)
is a unit. With the periods \(\beta,u\), the Thom isomorphisms
\(t_E(W):E_S\iso\Th(-W)\otimes E_S\) of Section~\ref{sec:orient}
satisfy
\begin{equation}\label{eq:thom}
 (\Th(-W)\otimes\ch)t_{\kk}(W)
      =t_{P H}(W)\,m_{\td(W)^{-1}}\ch .
\end{equation}
\end{lemma}
\begin{proof}
\emph{A single weight.}
Write \(\theta_E:\MGL\to E\) for the orientation map.
On the smooth site of \(S\) let \(B=K^{\rk=0}\) be the space of
rank-zero classes with universal class \(\xi\). The diagonal
of \(B\) induces the Thom diagonal
\(\Delta:\MGL\to\MGL\otimes\Sigma^\infty_+B\) on the colimit of
\(\Th(\xi^\vee)\) in \cite[\S7]{CF}.
We claim that for each integer \(a\)
\begin{equation}\label{eq:univthom}
 \ch_a\theta_{\kk}
   =\theta_H\smile\td_a(-\xi^\vee):
                 \MGL\longrightarrow H\tw a .
\end{equation}
On the right apply \(\Delta\), the two indicated maps and
multiplication in \(H\). The second map is defined on \(B\) by
\eqref{eq:todd}, using duality, inversion in \(K\) and the maps
\(\ch_j\). This constructs both sides before evaluating on a
particular perfect complex.

\emph{Detection on universal bundles.}
By \cite[Theorem 6.3 and Propositions 7.1, 7.4]{CF} it suffices
to restrict to \(\MGL(n)\), where \(\xi=A-\cO^n\) for the
universal rank \(n\) bundle \(A\) on \(\Vect_n\).
Indeed the Thom isomorphisms identify the restriction tower
with the Chern class power series rings, with the last variable
set to zero. Surjectivity also in the adjacent degree kills
\(\lim^1\). Pullback to \(\mathrm{Pic}^n\) with
\(A=\bigoplus_i L_i^\vee\) is injective by the same calculation.
After suspension by \(T^n\) we may further restrict along the zero
section of \(A^\vee\). Under the \(H\)-Thom isomorphism this
multiplies by \((-1)^n c_n^H(A)=\prod_i x_i\), \(x_i=x_{L_i}\),
a non-zero-divisor in the universal power series ring
\cite[(6.2)]{CF}.

By the Koszul calculation of Section~\ref{sec:lift} the
periodic \(K\)-Euler class is \(\prod_i(1-[L_i]^{-1})\). The normalized class of \(A-\cO^n\)
uses the inverse of the trivial rank \(n\) Thom class, hence a
factor \(\beta^{-n}\). Thus the left side of \eqref{eq:univthom}
after suspension and restriction takes weight \(a+n\) of the
periodic Euler class. The required equality is
\[
 [t^{a+n}]\prod_i(1-e^{-t x_i})
   =\left(\prod_i x_i\right)
      [t^a]\prod_i\frac{1-e^{-t x_i}}{t x_i}
   =\left(\prod_i x_i\right)\td_a(-A^\vee).
\]
All coefficient extractions are formal. This proves
\eqref{eq:univthom} without cancelling an Euler class on \(S\).

\emph{Evaluation.}
On a rank \(r\) locus take \(\xi=W^\vee-r[\cO]\).
Precompose \eqref{eq:univthom} with \(\Th(\xi^\vee)\to\MGL_S\).
The diagonal evaluates its second factor at \(\xi\).
Since \(\theta_{P H}\) is the weight-zero inclusion of
\(\theta_H\), the \(H\)-Thom isomorphism now gives
\[
  \pr_a\gamma_{\ch}(W)=\td_a(-\xi^\vee)=\td_a(-W).
\]
The ratio belongs to \((P H)^{0,0}(S)\), a direct sum by
compactness. Hence \(\td_t(-W)\) has finite support.
Apply this also to \(-W\). The two polynomials are inverse by
\eqref{eq:todd}, proving the assertion and \eqref{eq:thom}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:kgrr}]
Apply the periodic form of Theorem~\ref{thm:change} over \(Y\)
to \(\ch_Y\). By Theorem~\ref{thm:integral} the upper trace is
derived direct image after rationalization. The lower trace
periodizes \(G_f^H\) by projection and preservation of coproducts
by \(f_*\). Lemma~\ref{lem:thom} gives the correction
\(\gamma_{\ch}(-T_f)=\td(T_f)\). Thus in \(\mathrm h\MS(Y)\)
\begin{equation}\label{eq:internal}
   \boxed{\qquad \ch_Y R_f
      =G_f^{P H}\, f_*\big(m_{\td(T_f)}\,\ch_X\big).\qquad}
\end{equation}
Here the left character includes rationalization. Taking global
sections and \(\pi_m\) gives \eqref{eq:main}, with integral input.
In output weight \(a\), on a rank \(d\) locus, this reads
\begin{equation}\label{eq:weights}
 \ch_a(\RR f_*x)=
 \sum_{j\geq 0} f_*^H\!\left(\td_j(T_f)\,
                                  \ch_{a+d-j}(x)\right).
\end{equation}
The sum is finite by the lemma. For varying rank sum the
contributions from the finitely many open and closed loci.
\end{proof}

\begin{proposition}[Identification of the weights]\label{prop:bouis}
For every qcqs derived scheme \(S\) and \(a\in\Z\) there is a
natural equivalence of spectra
\begin{equation}\label{eq:bouis}
 \Q(a)_{\mot}(S)[2a]\iso
     \operatorname{map}_{\MS(S)}(\one_S,H_S\tw a).
\end{equation}
Here the left side is Bouis's rational motivic complex, viewed
with the displayed shift as a spectrum, and is zero for \(a<0\).
In particular
\(H^b(\Q(a)_{\mot}(S))\simeq H^{b,a}(S)\), compatibly with
products and first Chern classes.
\end{proposition}
\begin{proof}
\emph{The comparison map.}
By \cite[Theorems 4.1, 4.46 and Corollary 4.60]{Bou}, the
motivic filtration is indexed by nonnegative weights and admits
a natural multiplicative splitting over \(\Q\). At filtration
degree zero this gives
\[
 s:\bigoplus_{j\ge0}\Q(j)_{\mot}(S)[2j]\iso K(S)_\Q .
\]
Normalize the splitting to induce the identity on graded pieces
by precomposing with the inverse of its associated graded.
Write \(s_j\) for its components, zero for \(j<0\).
The map in \eqref{eq:bouis} is \(\ch_a s_a\).

Transport multiplication by \(2^j\) on summand \(j\) along \(s\).
This gives a natural algebra automorphism \(\sigma\) of rational
\(K\)-theory. Indeed the splitting is in filtered
\(E_\infty\)-rings \cite[proof of Proposition 4.14]{Bou} and
\(j\mapsto 2^j\) is a character of the grading.
We first determine \(\sigma\) on
\(b=1-[\cO(-1)]\) over \(\PP^1_\Z\). The reduced group
\(\widetilde K_0(\PP^1_\Z)_\Q\) is one-dimensional.
Its weight-one summand is nonzero by the projective line formula
\cite[Theorem 4.7]{BouP} applied to the weight-zero unit over
\(\Z\). Thus \(b\) is pure of weight one and \(\sigma(b)=2b\).
Moreover its image in the first graded piece is
\(c_1^{\mot}(\cO(1))\) by \cite[Construction 4.3 and Remark 4.4]{BouP}.
Only this calculation over \(\Z\) uses the projective line formula
for motivic complexes.

\emph{Comparison of weights.}
Restrict \(\sigma\) to smooth \(S\)-schemes. By pullback the
Bott class still goes to twice itself. Hence the algebra map
\(\Sigma^\infty_T A_{S,\Q}\to\kk_{\Q,S}\) adjoint to \(\sigma\)
extends across Bott inversion by Lemma~\ref{lem:periodic}.
The resulting endomorphism of \(\kk_{\Q,S}\) has zeroth level
\(\sigma\) by adjunction. It fixes \(\iota\) since \(H\) is an
idempotent algebra \cite[Theorem 9.16]{AHI}. Consequently on
\(\beta^j\iota\) it acts by \(2^j\) for every \(j\in\Z\).

For every \(m\), on \(\pi_m\) we have
\[
       2^a\ch_a s_j=\ch_a\sigma s_j=2^j\ch_a s_j .
\]
Thus the isomorphism \(\ch s\) between the two direct sums is
diagonal. Each \(\ch_a s_a\) is an isomorphism on all homotopy
groups, including the zero groups for \(a<0\). This proves
\eqref{eq:bouis}. Products agree since \(\ch s\) is multiplicative.
Take \(m=2a-b\) for the assertion on groups.

Finally Bouis's first Chern class \cite[Definition 4.1]{BouP}
and \(x_L\) agree on \(\cO(1)\) over \(\PP^1_\Z\) by the Bott
calculation. This determines their reduced universal classes
in \(H^{2,1}(\mathrm{Pic})\) over \(\Z\). Indeed by
\cite[Theorem 6.3]{CF} the coefficient of \(x^j\) for \(j>1\)
has negative weight \(1-j\), hence vanishes. This comparison
on the smooth site suffices for all derived schemes. The stack
of lines is the Zariski sheafification of the bar construction
\(B\mathbf G_m\), whose terms are smooth tori over \(\Z\),
and both classes are natural maps to a sheaf of spaces.
\end{proof}

\Needspace{9\baselineskip}
\begin{corollary}[Relative groups and supports]\label{cor:support}
Let \(f:X\to Y\) be proper quasi-smooth and \(v:Y'\to Y\) arbitrary.
Put \(X'=X\times_Y Y'\) and write \(v_X:X'\to X\).
For \(K\) and for each shifted motivic complex use the convention
\(C(X,X')=\fib(C(X)\to C(X'))\). For all \(m\in\Z\) we have
\[
  \ch(\RR f_*x)=f_*^H\big(\td(T_f)\ch(x)\big),
  \qquad x\in K_m(X,X'),
\]
with target \(\bigoplus_a H^{2a-m,a}(Y,Y')\).
This also holds from supports in \(Z\subset |X|\) to supports in
\(W\subset |Y|\) for closed subsets with quasi-compact open
complements and \(f(Z)\subset W\).
\end{corollary}

\begin{proof}
For \(C\in\MS(Y)\) form the restriction arrow of spectra and its fiber
\begin{equation}\label{eq:relsections}
 \Gamma_v(C)=\fib\!\left(
  \operatorname{map}_{\MS(Y)}(\one_Y,C)\longrightarrow
  \operatorname{map}_{\MS(Y')}(\one_{Y'},v^*C)\right).
\end{equation}
This exact functor commutes with direct sums and localization
of coefficients by compactness of both units and exactness of
colimits of spectra. For \(D\in\MS(X)\), adjunction and proper exchange
identify the entire restriction arrow for \(f_*D\) with that for
\(D\) along \(v_X\). Hence
\(\Gamma_v(f_*D)\simeq\Gamma_{v_X}(D)\).

Apply this functor to \eqref{eq:internal}. On \(K\)-theory the
comparison in the restriction square is the base change equivalence
\(Lv^*\RR f_*\simeq\RR f'_*Lv_X^*\) on perfect complexes by
Proposition~\ref{prop:perf}, where \(f':X'\to Y'\).
On the other side use \eqref{eq:bouis} on the two terms.
An absolute class \(u\) acts by \(\Gamma_{v_X}(m_u)\).
This proves the formula and compatibility with the boundary maps,
since the restriction arrow and its fiber are functorial in the
coefficient map. In particular no choice of a homotopy between
two maps of absolute cohomology spectra is required.

Take \(Y'=Y\setminus W\). Localization identifies the \(K\)-fibers
with the \(K\)-theory of perfect complexes supported on \(W\)
and \(f^{-1}W\) \cite[Th.~1.50, Rem.~1.51 and Th.~2.9]{Khan}.
The base change equivalence identifies the induced map with
direct image of those complexes, since their restrictions are zero.
For \(Z\subset f^{-1}W\) first enlarge supports by restriction to
the smaller open complement. This commutes with the character and
the absolute action by functoriality of \eqref{eq:relsections}.
No purity isomorphism for either support is needed.
\end{proof}

For the relative formulas in homotopy invariant theory compare
\cite[Ths.~3.8 and 3.16]{Nav} and \cite[Cor.~3.8]{NN}, which
assume that \(v\) is proper or \(f\) is smooth. Here the use of
derived pullback allows arbitrary \(v\).

\Needspace{9\baselineskip}
\subsection*{The Bott class and the Adams operation}
\point{The cannibalistic class on perfect complexes}
For a nonzero integer \(k\), put \(E=\kk[1/k]\).
For \(k>0\) the Laurent polynomial \(P_k(t)\) is
\(1+t+\cdots+t^{k-1}\), and \(P_{-k}(t)=-t^{-k}P_k(t)\).
In either case \(P_k(1)=k\). On the rank-zero space
\(B=K^{\rk=0}\) of Lemma~\ref{lem:thom} define
\(\vartheta_k\in E^{0,0}(B)^\times\) by
\[
 \vartheta_k(A-n)=k^{-n}\prod_{i=1}^n P_k([L_i])
   \qquad\text{on }\mathrm{Pic}^n,\qquad A=\bigoplus_i L_i .
\]
Indeed \(\Vect_\infty\to B\) induces an equivalence on suspension
spectra by the proof of \cite[Prop.~7.1]{CF}.
By \cite[Th.~6.3]{CF} each expression is a symmetric power series
in the \([L_i]-1\), with constant term one, so defines a unit on
\(\Vect_n\). Adding a trivial line leaves it unchanged. As in
Lemma~\ref{lem:thom} the surjective restriction towers give a unique
class on \(B\). The same argument on products of two bundle
stacks gives detection on \(B\times B\). This proves
multiplicativity under direct sum by concatenating the two lists
of lines. For a change of base, the pullback of the rank-zero
space maps to the new rank-zero space. On the pulled-back bundle
stacks both classes have the displayed formula, so detection gives
naturality. For a perfect complex \(A\) of rank \(r\) on
\(X\), evaluate on its rank-zero class and set
\[
     \theta^k(A)=k^r\,\vartheta_k([A]-r[\cO])
                      \in K_0(X)[1/k]^\times .
\]
Additivity in \(K\) makes this multiplicative for exact triangles.
No resolution of \(A\) by global bundles is needed.

\Needspace{8\baselineskip}
\begin{proof}[Proof of Corollary~\ref{thm:adams}]
By \cite[Example 9.6]{AHI}, \(\psi^k([L])=[L]^k\) and
\(\psi^k(\beta)=k\beta\). With the Thom diagonal of
\eqref{eq:univthom} we claim
\[
    \psi^k\theta_E=\theta_E\smile\vartheta_k
                         \qquad\text{on }\MGL .
\]
Use the same detection as in Lemma~\ref{lem:thom}, now with
\(A=\bigoplus L_i\) in the quotient convention. The geometric
bundle is \(A^\vee\), so its periodic Euler class is
\(\prod_i(1-[L_i])\), a non-zero-divisor on the product of universal line stacks.
For \(A-n\) the equality after zero-section restriction is exactly
\[
 (k\beta)^{-n}\prod_i(1-[L_i]^k)
   =\beta^{-n}\prod_i(1-[L_i])\cdot k^{-n}\prod_i P_k([L_i]).
\]
Evaluate on \(W^\vee-r[\cO]\), \(r=\rk W\).
Restoring the period \(\beta^r\) contributes \(k^r\), so the
periodic Thom ratio is
\(\gamma_{\psi^k}(W)=\theta^k(W^\vee)\).
In \eqref{eq:oriented} the argument is \(-T_f\), giving
\(\theta^k(-L_{X/Y})=\theta^k(L_{X/Y})^{-1}\).

Apply the periodic form of Theorem~\ref{thm:change} and
Theorem~\ref{thm:integral} after inverting \(k\).
Taking sections gives \eqref{eq:arr}. Applying
\eqref{eq:relsections} instead gives the relative statement,
with \(\psi^k\) induced on the fiber. It commutes with enlargement
of supports by the same restriction argument.
\end{proof}

For instance, if \(L_{X/Y}=[A^{-1}\to A^0]\) in degrees
\(-1,0\), the factor in \eqref{eq:arr} is
\(\theta^k(A^{-1})/\theta^k(A^0)\). For a quasi-smooth closed
immersion this gives \(\theta^k(N^\vee)\). On supported
\(K\)-theory we use the stable operation on the localization fiber.
Compare the classical projective formula on smooth quasi-projective
varieties \cite[Cor.~4.5 of the preprint]{NNA} and Riou's rational
formula for smooth projective maps between regular schemes
\cite[Th.~6.1.2.1 and Cor.~6.1.2.2]{Riou}.

\Needspace{15\baselineskip}
\subsection*{Comparison with Baum--Fulton--MacPherson}

Let \(Z\) be a derived scheme of finite type over an algebraically
closed field \(k\), with quasi-projective classical truncation
\(i_Z:Z_0\to Z\) and bounded coherent structure sheaf. Quasi-smoothness
over \(k\) implies the boundedness condition
\cite[Cor.~6.1]{Khan}. Write \(A_*, A^*\) for rational
Chow homology and Chow cohomology in the conventions of
\cite[Ch.~II]{BFM}, and \(\ch^A\) for the classical character.
We compare total groups in degree zero. In particular
\(H_0(Z)=\bigoplus_a H^{2a,a}(Z)\) is the cohomological group
of Corollary~\ref{thm:kgrr}.

Let \(\operatorname{car}_Z:K_0(Z)\to G_0(Z)\) send a perfect
complex to its coherent class. The map
\(i_{Z*}:G_0(Z_0)\to G_0(Z)\) is invertible by d\'evissage,
with inverse the alternating sum of coherent homotopy sheaves
\cite[Cor.~3.4 and Rem.~6.3]{Khan}. Using the rational
isomorphism \eqref{eq:ch}, define
\[
 \begin{aligned}
 \rho_Z &: H_0(Z)\longrightarrow A^*(Z_0),
       &\rho_Z&=\ch^A\,i_Z^*\,\ch_Z^{-1},\\
 \Lambda_Z &: H_0(Z)\longrightarrow A_*(Z_0),
       &\Lambda_Z&=\tau_{Z_0}\,(i_{Z*})^{-1}
                      \operatorname{car}_Z\,\ch_Z^{-1}.
 \end{aligned}
\]
Here \(\tau\) is the homological Riemann--Roch transformation
of Baum--Fulton--MacPherson, extended rationally. Neither
comparison is assumed to be invertible.

\begin{proposition}[Cohomology and virtual classes]\label{prop:bfm}
For a proper quasi-smooth map \(f:X\to Y\) between such schemes,
write \(f_0:X_0\to Y_0\) for its truncation. For \(\alpha\in H_0(X)\),
\[
 f_{0*}\Lambda_X(\alpha)
      =\Lambda_Y\bigl(f_*^H(\td(T_f)\alpha)\bigr).
\]
If \(X\) and \(Y\) are quasi-smooth over \(k\), there is a
commutative square
\[
\begin{tikzcd}[column sep=5em,row sep=2.5em]
 H_0(X)\arrow[r,"f_*^H"]\arrow[d,swap,"{\rho_X(-)\,\cap [X]^{\rm vir}}"]
 & H_0(Y)\arrow[d,"{\rho_Y(-)\,\cap [Y]^{\rm vir}}"]\\
 A_*(X_0)\arrow[r,swap,"f_{0*}"] & A_*(Y_0).
\end{tikzcd}
\]
The virtual classes are those of \cite[\S3.5]{KhanBM},
transported to the classical truncations.
For classical local complete intersections they are the ordinary
fundamental cycles.
\end{proposition}
\begin{proof}
\emph{The Cartan map.}
For \(\alpha=\ch_X(x)\), derived direct image gives both
pushforwards on perfect complexes and on coherent classes, and
\(fi_X=i_Yf_0\). Thus the Cartan maps and the truncation
isomorphisms commute with these pushforwards. Proper naturality
in \cite[Ch.~II]{BFM} and Corollary~\ref{thm:kgrr} give
\[
 f_{0*}\Lambda_X(\alpha)
   =\Lambda_Y\bigl(\ch_Y(\RR f_*x)\bigr)
   =\Lambda_Y\bigl(f_*^H(\td(T_f)\alpha)\bigr).
\]
In addition, for any \(Z\) as above and \(\alpha\in H_0(Z)\),
\begin{equation}\label{eq:bmcartan}
 \Lambda_Z(\alpha)=\rho_Z(\alpha)\cap
       \tau_{Z_0}(\cO_Z^{\rm vir}),\qquad
 \cO_Z^{\rm vir}=\sum_j(-1)^j[\pi_j\cO_Z] .
\end{equation}
Indeed \(i_{Z*}\cO_Z^{\rm vir}=[\cO_Z]\) in \(G_0(Z)\).
Apply projection along \(i_Z\) to the perfect factor, then
the module formula \cite[Ch.~II, condition (1)]{BFM}.

\emph{The action on the classical truncation.}
Let \(D=Z_0\). For \(v\in K_0(D)_\Q\) write
\(\ch^{\mot}(v)\) for its character through \(KH_0(D)\)
in \(\mathrm{SH}\) as in \cite[\S3.5]{KhanBM}. We need only
the identity, for \(b\in G_0(D)_\Q\),
\begin{equation}\label{eq:twoactions}
 \ch^{\mot}(v)\cap\tau_D(b)=\tau_D(vb)
                     =\ch^A(v)\cap\tau_D(b).
\end{equation}
The second equality is the module formula above. For the first,
Khan's Borel--Moore character equals \(\tau_D\)
\cite[after (3.27)]{KhanBM} and is semilinear by
Proposition~\ref{prop:module} in \(\mathrm{SH}\).
To check that the action through \(KH\) is tensor product,
take the zero section \(s\) of a line \(L\). The periodic Euler
class \(1-[L^\vee]\) acts by \(s^!s_*\)
\cite[Cor.~4.2.3]{DJK}. On \(G_0\) this is derived pullback
after coherent pushforward \cite[Cor.~3.3.7]{JinG}, hence
\(b\mapsto b-[L^\vee]b\) by the Koszul complex. This settles
lines. Both actions commute with smooth pullback. Pullback
to a flag bundle is injective on \(G_0\) since
\(\RR\pi_*\cO=\cO\), so splitting settles bundles, which
generate \(K_0(D)\).

For perfect \(W\) on \(Z\), set
\(v_W=i_Z^*\ch_Z^{-1}(\td(W))\). Its two characters are the
respective Todd classes of \(i_Z^*W\). Indeed by naturality,
multiplicativity and splitting on \(D\) this reduces to a line.
For \(L=\cO(1)\) on projective space both characters send
\(\log[L]\) to the first Chern class by normalization
and \cite[Rem.~9.12]{AHI}. The logarithm is finite by the
projective bundle formula. By ample twisting, any line
on \(D\) is \(L_1\otimes L_2^\vee\) with both \(L_i\)
globally generated. Pullback and additivity now give the assertion
by the series
\(x/(1-e^{-x})\).

\emph{The virtual class.}
For \(Z/k\) quasi-smooth set \(T_Z=T_{Z/k}\).
Transport Khan's inverse Todd formula \cite[Th.~6.12]{Khan},
\cite[(3.27)]{KhanBM}
to \(D\) by derived invariance \cite[Th.~2.19(ii)]{KhanBM}.
Proper naturality along \(i_Z\) sends the coherent class
\(\cO_Z^{\rm vir}\) to \([\cO_Z]\), and projection restricts
the inverse Todd class to \(D\). Hence \eqref{eq:twoactions}
applied just to \(v_{-T_Z}\) and \(\cO_Z^{\rm vir}\) gives
\[
 [Z]^{\rm vir}
  =\ch^{\mot}(v_{-T_Z})\cap\tau_D(\cO_Z^{\rm vir})
  =\rho_Z(\td(T_Z)^{-1})\cap\tau_D(\cO_Z^{\rm vir}).
\]
For classical lci \(Z\) the last expression is the ordinary
cycle by \cite[Ch.~IV, Prop.~1.4]{BFM}. Since \(\rho_Z\)
is multiplicative, \eqref{eq:bmcartan} yields
\[
 \rho_Z(\alpha)\cap[Z]^{\rm vir}
         =\Lambda_Z(\td(T_Z)^{-1}\alpha).
\]
Apply the first assertion with \(\td(T_X)^{-1}\alpha\).
The equality \(T_X=T_f+f^*T_Y\) and projection give
\(f_*^H(\td(T_f)\td(T_X)^{-1}\alpha)
=\td(T_Y)^{-1} f_*^H\alpha\), proving the square.
\end{proof}

For a classical projective lci morphism even between singular
quasi-projective schemes, the cohomological formula of
\cite[Ch.~IV, \S3, Cor.~1]{BFM} also gives
\(\rho_Y f_*^H=f_*^A\rho_X\), where \(f_*^A\) is their Gysin map.
Indeed the two sides agree on
\(\td(T_f)\ch_X(x)\) by the two Riemann--Roch formulas,
and these classes exhaust \(H_0(X)\) for rational \(x\).
The homological transformation \(\tau\) itself is defined on
all coherent classes and for all proper maps. The comparison
above addresses its restriction along the Cartan map.

\Needspace{11\baselineskip}
\section{A second proof for projective factorizations}\label{sec:elementary}
Suppose \(f=pi\) with \(i:X\hookrightarrow M=\PP^n_Y\)
quasi-smooth and \(p\) the projection. We prove both
\eqref{eq:main} and \eqref{eq:arr} using the same deformation
and residue calculation, independently of the general trace.
Fix \(v:Y'\to Y\). For a \(Y\)-scheme \(R\) put \(R'=R\times_Y Y'\)
and write
\[
 C_K(R)=K(R,R'),\qquad C_H(R)=
     \bigoplus_{a\in\Z}\Gamma_{v_R}(H_R\tw a).
\]
For either functor and \(A\to R\) put \(C(R,A)=\fib(C(R)\to C(A))\).
Taking \(Y'=\varnothing\) includes the absolute case.
All direct images on \(C_K\) use base change on perfect complexes.
Both functors carry the action of their respective absolute theories.
By \eqref{eq:ch}, \(\ch:C_K\otimes\Q\to C_H\) is an equivalence.
Both \(\ch\) and the operation \(\psi^k\) on \(C_K[1/k]\) act on
the diagrams of restrictions since their coefficient maps come
from \(\Spec\Z\). We use integral \(K\) until applying one of
these operations.

\point{The immersion}
Use \(B,A_0,D,D_\infty,N\) from \eqref{eq:dnc}, and let \(c=\rk N\).
Work on one rank locus of the source at a time.
For \(c=0\) the immersion is open and closed and the assertion
is extension by zero. Otherwise the two blowup squares give
\[
 C(M\times\PP^1,M\times0)\longrightarrow C(B,A_0)
       \xrightarrow{\rho} C(D,D_\infty).
\]
This is a cofiber sequence for \(C_K\) by \cite[Th.~A]{Blow}
applied before and after base change, followed by taking fibers.
It follows for \(C_H\) by the character. Evaluation
\(e:C(B,A_0)\to C(M)\) at \(1\) kills the first term.
Indeed the projective line formula identifies the first term
with the reduced summand generated by
\([\cO(1)]-1\), which restricts to zero at \(1\).
The same trivializations at \(0,1\) over \(\Z\) work on both rows.

We claim that \(\rho\) is a split epimorphism of spectra. To see this for
\(K\), take the strict transform \(j:X\times\PP^1\hookrightarrow B\)
of \(X\times\PP^1\). It misses \(A_0\), cuts out the zero section
\(z:X\to D\) on \(D\) and restricts to \(i\) at \(1\).
These are derived intersections. In the universal blowup of
\((a_1,\ldots,a_c,t)\) the transform near zero lies in the
\(t\)-chart \(a_s=t b_s\) and is cut out by the \(b_s\).
Here \(D\) has equation \(t=0\) and \(A_0\) is outside the chart.
The sequence \(b_1,\ldots,b_c\) remains regular modulo \(t\).
This proves the claim in the universal model, and the resulting
cartesian squares pull back by derived base change
\cite[Th.~4.1.5]{KR}, cf.~\cite[Th.~4.9]{Tang}.

Pull back from \(X\) and push along \(j\), with the zero
restriction on \(A_0\). This defines
\(\ell:C_K(X)\to C_K(B,A_0)\) satisfying
\[
       e_K\ell=K(\RR i_*),\qquad \rho_K\ell=t_{\kk}(N).
\]
Indeed the second composite is \(z_*\) with zero restriction at
infinity by base change. After forgetting infinity it is multiplication
of pullback by the absolute Koszul class \([z_*\cO_X]\) by projection.
This is the Thom operation by the identification of
\(\ell_N\) in \eqref{eq:korientation} with the periodic Thom class.
Forgetting infinity is split injective even on the relative spectra,
since the projective bundle bases split restriction to \(D_\infty\) and commute with pullback to \(X'\).
Thus the second equality holds in the pair. In particular
\(\ell\,t_{\kk}(N)^{-1}\) splits \(\rho_K\).

For each theory there is now a unique map
\(q:C(D,D_\infty)\to C(M)\) in the homotopy category with
\(q\rho=e\). Existence follows from the cofiber sequence and
uniqueness from the splitting, transported by \(\ch\) for \(H\).
Hence \(q_H\ch=\ch q_K\) and, after inverting \(k\),
\(q_K\psi^k=\psi^k q_K\). Also \(q_H\) preserves weights and
commutes with multiplication by absolute classes on \(M\) pulled
back to the pair. In each case precompose with the split epimorphism
\(\rho\) on the source and use naturality of the restrictions.

Define \(i_!^H=q_H t_H(N)\) using the periodized Thom isomorphism.
It raises weight by \(c\) and satisfies the projection formula
because the action from \(M\) on \(D\) factors through \(X\).
The two Thom comparisons apply by multiplying pullbacks of
relative inputs by the absolute Thom classes. Thus
\(q_K t_{\kk}(N)=e_K\ell\) gives
\begin{equation}\label{eq:imm}
 \begin{aligned}
     \ch(\RR i_* x)&=i_!^H\big(\td(N)^{-1}\ch(x)\big),\\
     \psi^k(\RR i_*x)&=\RR i_*\big(\theta^k(N^\vee)\psi^k(x)\big).
 \end{aligned}
\end{equation}

\point{The projection}
Put \(u=[\cO(-1)]\), \(h=c_1^H(\cO(1))\), and let \(p_!^H\)
extract the coefficient of \(h^n\). The projective bundle bases
commute with pullback and so pass to fibers. Test on \(p^*y\,u^a\),
\(0\le a\le n\), in each degree. Since \(\RR p_*\cO(-a)\) is
\(\cO_Y\) for \(a=0\) and zero otherwise, compatibly with base
change, the \(K\)-theoretic integral on the basis is
\[
       \RR p_*(u^a)=\delta_{a0}
          =[t^n](1-t)^{a-1}.
\]
Thus for any scalar polynomial \(g\), projection gives
\(\RR p_*(p^*y\,g(u))=y\,[s^n]\big(g(1-s)/(1-s)\big)\).
This extends to series in \(s=1-u\) since \(s^{n+1}=0\).

For the character, the Euler sequence gives
\(\td(T_p)=(h/(1-e^{-h}))^{n+1}\).
For Adams, \([L_{M/Y}]=(n+1)u-1\) in \(K_0\), hence
\(\theta^k(L_{M/Y})^{-1}=k/P_k(u)^{n+1}\).
The two corrected integrals on the basis are respectively
\[
 \begin{aligned}
 \operatorname*{res}_{h=0}
    \frac{e^{-ah}\,dh}{(1-e^{-h})^{n+1}}
      &=[t^n](1-t)^{a-1} &&(t=1-e^{-h}),\\
 \operatorname*{res}_{s=0}
    \frac{k(1-s)^{ka-1}\,ds}{(1-(1-s)^k)^{n+1}}
      &=[t^n](1-t)^{a-1} &&(t=1-(1-s)^k).
 \end{aligned}
\]
The second identity is over \(\Z[1/k]\). Indeed its scalar
coefficients lie there since \(P_k(1)=k\), and the residue can be
computed in \(\Q\) before acting on any \(K\)-group. Thus the calculation preserves
the torsion that survives inverting \(k\). Multiplying by \(\ch(y)\)
or \(\psi^k(y)\) proves both identities for \(p\).

\point{Composition}
Using \eqref{eq:imm} and projection for \(i_!^H\) gives
\[
 \begin{aligned}
 \ch(\RR f_*x)
   &=p_!^H\!\left(\td(T_p)\,i_!^H(\td(N)^{-1}\ch(x))\right)\\
   &=p_!^H i_!^H\!\left(\td(i^*T_p-N)\ch(x)\right).
 \end{aligned}
\]
The cotangent triangle gives \(T_f=i^*T_p-N\). For Adams the
same projection step for \(\RR i_*\) combines the two factors as
\[
    i^*\theta^k(L_{M/Y})^{-1}\theta^k(N^\vee)
           =\theta^k(L_{X/Y})^{-1}.
\]
This proves both identities in all degrees. For smaller supports
first enlarge them as in Corollary~\ref{cor:support}.

Since \(\td(T_f)\ch\) is an isomorphism on rational groups, the
formula uniquely determines \(p_!^H i_!^H\), independently of the
embedding. Comparison with Corollaries~\ref{thm:kgrr}
and \ref{cor:support} identifies it with \(f_*^H\).
This last identification is the only use here of the general trace.
Section~\ref{sec:chow} gives the extension to proper maps.

\Needspace{24\baselineskip}
\point{Degree zero and SGA~6}
Suppose \(X,Y\) are classical and \(f\) is projective lci of constant
virtual dimension \(d\), with \(Y\) admitting an ample line bundle.
Both schemes then have ample line bundles, so \(K_0\) is generated
by vector bundles \cite[Exp.~II, 2.2.9]{SGA6}.
Write \(K_0^{(j)}\) for the rational weight summand in
\eqref{eq:ch}. On either scheme we claim
\[
      F_\gamma^p K_{0,\Q}=\bigoplus_{j\ge p} K_0^{(j)} .
\]
Indeed on a flag bundle for a vector bundle \(V\) with line
quotients \(L_s\), the class \(\gamma^i(V-\rk V)\) is the
\(i\)-th elementary symmetric function of \(u_s=[L_s]-1\).
Each \(u_s\) starts in weight one. Flag pullback is injective
by the projective bundle formula. This gives the forward inclusion,
also for virtual differences by division of total \(\gamma\)-classes.
Conversely the weight \(j>0\)
component of \([V]\) pulls back to
\[
             \frac1{j!}\sum_s\big(\log(1+u_s)\big)^j .
\]
The \(u_s\) are nilpotent by compactness and
\cite[Th.~5.3 and \S6]{CF}. Truncate the symmetric series above
in total degree beyond the nilpotence bound. Its homogeneous
pieces are polynomials in the elementary symmetric functions
of weighted degree at least \(j\). Substitution of the \(\gamma^i\)
on the base therefore gives this component in \(F_\gamma^j\)
by injectivity. Weight zero is rank.

Under this identification the graded first Chern class of \(L\)
is the leading term of \([L]-1\), namely \(x_L\).
Splitting therefore identifies the Chern and Todd characters with
those of \cite[Exp.~VIII, 3.3]{SGA6}. Since \(\td_0=1\),
\eqref{eq:weights} sends filtration \(p\) into \(p-d\) and its
leading map is \(f_*^H\). Thus \(f_*^H=f_{\mathrm{gr}}\) on
these groups and \eqref{eq:main} gives exactly
\cite[Exp.~VIII, Th.~3.6]{SGA6}.

\Needspace{13\baselineskip}
\point{A nilpotent test}
Let \(S=\Spec(\Q[\varepsilon]/\varepsilon^2)\) and
\(a=[1+\varepsilon]\in K_1(S)_\Q\). The determinant detects this nonzero
class. The line automorphism description gives \(\psi^k(a)=ka\),
so \(b=\ch_1(a)\in H^{1,1}(S)\) is nonzero and the other weights vanish.
For \(p:\PP^1_S\to S\) put \(x=[\cO(1)]p^*a\). One obtains
\[
 \RR p_*x=2a,\qquad
 p_*^H\big((1+h)e^h p^*b\big)=p_*^H\big((1+2h)p^*b\big)=2b .
\]
Omitting the Todd class would give \(b\).
This also tests the relative formula for \(v:S_{\mathrm{red}}\to S\).
The retraction \(S\to S_{\mathrm{red}}\) splits restriction on both
theories and on the projective lines. Hence the relative groups
identify with the kernels, and the calculation takes place in those
kernels since \(a\) restricts to zero. In \(KH\) the same class
vanishes because \(1+t\varepsilon\) connects the unit to \(1\).

\clearpage
\section{Chow's lemma and descent for the Adams formula}\label{sec:chow}

We now extend the calculation of Section~\ref{sec:elementary}.
We compare two existing systems of direct images on closed
immersions by the end formula for natural transformations. We
then descend the comparison on a single open cover. We use
Lemma~\ref{lem:exchange}, detection on last terms from
Section~\ref{sec:flags}, Lemma~\ref{lem:pathdetect}
and the periodic module and zero-section
calculations of Section~\ref{sec:lift}. For \(\theta^k\) we use
only its construction on perfect complexes in Section~\ref{sec:character}.
This proof is independent of Lemma~\ref{lem:coherent},
Theorem~\ref{thm:integral} and Corollary~\ref{thm:adams}.

\begin{theorem}[Direct image and Adams weights]\label{thm:chow}
Let \(f:X\to Y\) be proper quasi-smooth, \(k\ge2\), and put
\(d_f=\theta^k(L_{X/Y})^{-1}\).
On absolute and relative \(K\)-theory, with \(k\) inverted,
\[
             \psi^k\RR f_*=\RR f_*\,m_{d_f}\psi^k .
\]
On a locus of virtual dimension \(d\), the morphism
\begin{equation}\label{eq:chowH}
       I_f=\ch_Y\,R_{f,\Q}\,f_*\big(\ch_X^{-1}\,m_{\td(T_f)^{-1}}\big)
            : f_*P H_X\longrightarrow P H_Y
\end{equation}
defined by rational direct image sends the summand \(f_*(H_X\tw a)\)
into \(H_Y\tw{a-d}\) in the motivic homotopy category.
Its restriction to individual weights is a transitive integration extending
Section~\ref{sec:elementary}. Both assertions hold with the
supports of Corollary~\ref{cor:support}.
\end{theorem}

\point{Where Chow's lemma enters}
Here is the local form of \cite[Lemma 4.33]{Zhang} needed in
Lemma~\ref{lem:exchange}. Take \(Y\) affine, \(X\) proper over
\(Y\), and \(U\subset X\) an affine open about the chosen
point. Write \(t_0\) for classical truncation. Apply Conrad's
refined Chow lemma \cite[Cor.~2.6]{Conrad} to the schematic
closure of \(t_0U\) in \(t_0X\), so that the specified open is
dense. We obtain \(C\to t_0X\) projective and isomorphic over
\(t_0U\), with \(C\) proper and quasi-projective over \(t_0Y\).
Choose a closed embedding \(C\hookrightarrow\PP^n_{t_0Y}\).

Lift its restriction on \(t_0U\) to \(U\to\PP^n_Y\). On an
affine the line quotient lifts by lifting the corresponding
projective module and its generating sections, since finite
projectives are retracts of finite free modules and generation
is tested on \(\pi_0\). The graph \(g:U\to D=\PP^n_X\) is
affine, as \(U\) is affine and \(D\) is separated over the
affine base. Put \(\mathcal B=g_*\cO_U\) and
\(\mathcal A=\mathrm{im}(\pi_0\cO_D\to\pi_0\mathcal B)\).
Define the derived closure by
\[
 \widetilde X=\Spec_D\big(\mathcal B
                     \times_{\pi_0\mathcal B}\mathcal A\big).
\]
The algebra is connective with \(\pi_0=\mathcal A\), so this
is closed in \(D\). Over \(U\) it is the graph itself, since
the graph there is closed. Affineness gives
\(\pi_0\mathcal B=(t_0g)_*\cO_{t_0U}\), so \(t_0\widetilde X\)
is the classical schematic image. It is a closed subscheme of
the graph of \(C\to t_0X\) inside \(t_0D\), hence maps by a
closed immersion to \(\PP^n_{t_0Y}\). Closed immersions are
detected on truncations. Thus both \(\widetilde X\to X\) and
\(\widetilde X\to Y\) are projective.

There is no reason in this argument for the modification to be
quasi-smooth. We use it only to invert the smooth--proper exchange
map on generators. The descent below is for an open cover of
\(X\). For open descent of \(K\) itself see
\cite[Cor.~2.14]{Khan}. A different result, pro-cdh descent,
uses the entire system of thickenings in the noetherian case
\cite[Th.~A]{KerzST} and formal completions for locally almost
finitely presented modifications of qcqs derived schemes
\cite[Th.~A]{KellyST}. Such a square of restrictions supplies
neither a quasi-smooth Chow modification nor the required
comparison of covariant maps.

\Needspace{16\baselineskip}
\subsection*{Direct images on variable tests}

Set \(E=\kk[1/k]\), write \(A(T)=K(T)[1/k]\), and abbreviate
\(\psi^k\) to \(\psi\). We retain all base changes while working
with the actual functors on perfect complexes.

\begin{lemma}[Evaluation on all tests]\label{lem:alltests}
For an \(E_S\)-module \(C\) put
\[
       \mathcal V_S C(T\xrightarrow{t}S)
           =\operatorname{map}_{\MS(T)}(\one_T,t^*C).
\]
On the category of all qcqs derived \(S\)-schemes this defines
a fully faithful functor to presheaves of \(A\)-modules.
Multilinear maps between such presheaves are precisely the
corresponding multilinear maps of motivic modules. Pullback is
restriction to tests over the new base. For \(a:Z\to S\) proper,
\[
          \mathcal V_S(a_*D)(T)=\mathcal V_Z D(Z\times_S T).
\]
\end{lemma}
\begin{proof}
Write \(\mathcal P(T)\) for presheaves of \(A\)-modules on smooth
\(T\)-schemes. By Lemma~\ref{lem:periodic}, with \(k\) inverted,
the motivic modules form a full reflective subcategory, with
symmetric monoidal localization. For \(v:T'\to T\), the functor
\[
 v_*^{\rm pre}F(W)=F(W\times_T T')
\]
with scalars restricted to \(A(W)\) sends local modules to local
modules and induces \(v_*\), by smooth adjunction. This works for
arbitrary \(v\). For proper \(a\) the asserted formula on all
tests follows by proper base change followed by adjunction.

To check full faithfulness, use pairs \((W\to T\to S)\) with
\(W/T\) smooth, and all squares over \(S\). Forgetting \(T\)
has left adjoint \(W\mapsto(W\xrightarrow{\id}W)\). Consequently
restriction along the forgetful functor is fully faithful on
presheaves of modules. Indeed its counit projects to the identity
of \(W\), and restriction to identity pairs recovers every map
and every homotopy.

On pairs, a presheaf is a family \(F_T\in\mathcal P(T)\) with
coherent maps \(F_T\to v_*^{\rm pre}F_{T'}\). This is the
description by sections of the Grothendieck construction.
Explicitly, an arrow of pairs over \(v\) factors through
\(W\times_T T'\) as a map of smooth tests over \(T'\) followed
by the pullback square. The same factorization for strings uses
successive pullbacks. For local values the category of these
sections is precisely that of sections with structure maps
\(v^*F_T\to F_{T'}\) in motivic modules. Indeed over each \(v\)
the two mapping spaces agree by adjunction, compatibly with
composition by the composite adjunction. For
\(\mathcal V_SC\) these maps are equivalences, since its value
at \(t:T\to S\) is \(t^*C\). Such sections are determined fully
faithfully at the initial object \(\id_S\) of the opposite test
category. This proves the assertion on maps.

For several inputs, first tensor the presheaves on pairs, then
localize on each smooth site. This computes maps into a local
section. To see that localization of sections is pointwise,
compose \(F_T\to v_*^{\rm pre}F_{T'}\) with localization inside
\(v_*^{\rm pre}\) and factor through the localization of \(F_T\).
The target is local, so these factorizations are compatible on
every string by the mapping-space adjunction. The resulting
section for the tensor is \(t^*(\bigotimes_E C_i)\), by monoidal
localization and monoidality of pullback. Apply the preceding
argument to this section.
\end{proof}

For proper quasi-smooth \(a:Z\to S\), denote the map
\(a_*E_Z\to E_S\) given on these tests by \(K(\RR a_{T*})[1/k]\)
by \(R_a\). We spell out the functoriality used below.
On the presheaves of Lemma~\ref{lem:alltests}, proper direct
image is precomposition with \(T\mapsto Z\times_S T\).
Consequently a diagram of direct images is obtained simply by
applying \(K\) to direct images of perfect complexes on those
fiber products. Pullbacks of tests give the comparisons by
derived base change. In detail the assignment on spans
\[
          (B\xleftarrow{l}D\xrightarrow{r}C)
                    \longmapsto K(\RR r_*Ll^*)[1/k]
\]
uses the right adjoints of pullback on quasi-coherent complexes
with base change and projection \cite[Rem.~1.11]{Khan}.
Use the right-adjoint form of the universal property of spans
\cite[Th.~2.2.7 and Variant 2.2.9]{EH}, or its monoidal form
\cite[Th.~5.17]{CLL}, and restrict to perfect complexes for
proper quasi-smooth right legs
\cite[Rem.~1.14 and Lemma 1.15]{Khan}. Apply multiplicative
nonconnective \(K\)-theory \cite[Cor.~1.6--1.7]{BGT}.
Products with the identity span give module linearity.
The exterior product on tests pulls to the fiber product and
tensors there. On motivic modules the corresponding comparison
\(\boxtimes a_{i*}E\to(\prod a_i)_*E\) is invertible by proper
base change and projection, one factor at a time. The comparison
is the adjoint of the product of the counits, hence induces exactly
that pairing on tests. We use no K\"unneth isomorphism for
individual \(K\)-groups.

Here is an explicit check on strings, including how tests change
along a string. Write it in forward order \(X_0\to\cdots\to X_n\)
with proper quasi-smooth arrows. For \(i\le j\), a test \(T/X_i\),
a test \(U/X_j\) and a map \(U_i=U\times_{X_j}X_i\to T\) over
\(X_i\), use the span
\[
                     T\longleftarrow U_i\longrightarrow U .
\]
For \(j\le l\) and \(W/X_l\) with \(W_j\to U\), the composite
has middle term \(U_i\times_U W_j=W_i\). Thus all these maps
are values of the same span functor, including for repeated
changes of test. Taking \(T=U_i\) gives the edge from the
presheaf at \(i\), transported by precomposition, to the one
at \(j\). General arrows factor through this case by restriction
of tests. This is a section with transport by proper direct
image. Lemma~\ref{lem:alltests} lifts it to motivic modules,
since it identifies the mapping spaces over each base arrow
and their compositions. Taking faces, pulling back a string
and forming products use the same spans and their canonical
fiber products. This gives the required systems directly.

\subsection*{The closed calculation as a comparison of diagrams}

Use the absolute \(E_\infty\)-map \(\psi\) of
\cite[Example 9.6]{AHI}. Let \(\Psi C=E\otimes_{E,\psi} C\)
be extension of scalars.
It is symmetric monoidal and commutes with pullback. For a proper
map \(a\), projection gives \(\Psi a_*C\simeq a_*\Psi C\).
Here one can take the two-sided bar construction of extension of
scalars and apply projection in each degree, since \(a_*\)
preserves colimits. With \(\Psi E\simeq E\) put
\[
       R_a^\psi=\Psi R_a,\qquad
       R_a^d=R_a\circ a_*m_{d_a}.
\]
The projection equivalences on each bar term are adjoint to
tensors of counits. Hence they commute with composition,
base change and external products. This makes \(R^\psi\) a
system. On underlying spectra the unit of scalar extension gives
\(R_a^\psi\,a_*\psi=\psi R_a\). The second convention requires
a multiplicative refinement of \(d\), supplied below.

\begin{lemma}[Closed comparison]\label{lem:closedadams}
There is a path between \(R^\psi\) and \(R^d\) on the systems
of quasi-smooth closed immersions, with the vertices \(E\)
fixed, natural for derived base change.
\end{lemma}
\begin{proof}
\emph{The scalar on a zero section.}
For \(z:S\to D=\operatorname{Tot}(V)\), with projection \(q\),
composition with \(R_z\) gives an equivalence of spaces
\begin{equation}\label{eq:divideR}
 \operatorname{Map}_{E_S}(E_S,E_S)
   \xrightarrow{\ \sim\ }\operatorname{Map}_{E_D}(z_*E_S,E_D),
                 \qquad b\longmapsto R_z\,z_*m_b .
\end{equation}
Indeed smooth adjunction and projection identify this map
with \(b\mapsto m_b\circ r_V\). The adjunct \(r_V\) of
\eqref{eq:korientation} remains an equivalence after inverting
\(k\), by the Bott calculation in Section~\ref{sec:lift}.

Write \(b(V)\) for the inverse image of \(R_z^\psi\)
in \eqref{eq:divideR}. This also specifies the comparison path.
The scalar is a unit since \(\Psi r_V\) is invertible
and \(\Psi\) commutes with \(q_\sh\) by smooth projection.
The equivalences \eqref{eq:divideR} respect external products
of zero sections. On the right take the product of arrows via
proper base change and projection, and on the left multiply
the pulled-back scalars. These operations correspond since
\(R_{z\times z'}\) is the external product of \(R_z,R_{z'}\).
This is the product of the span functor on tests, so the
identification holds for substitution of any finite sets.
The same holds for \(R^\psi\). Thus inversion of
\eqref{eq:divideR} in the category of monoidal families gives
a multiplicative \(b\) and a monoidal path, also under pullback.

The target \(S\mapsto\mathrm{GL}_1(K(S)[1/k])\) is a Zariski
sheaf of grouplike commutative monoids. Thus \(A\mapsto b(A^\vee)\)
extends by Zariski-local group completion \cite[\S7]{CF} to
a multiplicative map \(B_k\) on the \(K\)-theory space.
To identify its class, take \(V=L^\vee\) for a line \(L\).
Apply \(R_z^\psi z_*\psi=\psi R_z\) to \(1\) and pull back by
\(z\). The Koszul resolution gives
\[
       b(L^\vee)(1-[L])=1-[L]^k .
\]
This holds for every finite projective space and hence for the
universal line. Indeed restriction is surjective also in the
adjacent degree by the projective bundle formula. In the power
series ring on \(\mathrm{Pic}\), \(1-[L]\) is regular, giving
\(b(L^\vee)=P_k([L])\). Thus \(B_k(\cO)=k\), and on rank-zero
classes the restrictions to \(\mathrm{Pic}^n\) are
\(k^{-n}\prod_i P_k([L_i])\). These restrictions determine the
rank-zero class by the construction of \(\vartheta_k\) in
Section~\ref{sec:character}. Restoring the factor \(k^{\rk A}\)
gives \([B_k(A)]=\theta^k(A)\) for every perfect \(A\).

\emph{Passing to closed strings.}
Use \(d_a=B_k(-L_a)\) in \(R^d\). For successive arrows \(b,a\)
the triangle for \(L_{ab}\) gives \(d_{ab}=b^*d_a\,d_b\)
with its additivity path. For a longer string the filtration
of the composite cotangent complex gives this identification
on all faces at once, by applying \(B_k\) to its additivity
simplex in \(K\). Projection moves the outer factors past the
inner direct images. Thus the twist defines a system, and
\(d_z=b(V)\) since \(L_z=V^\vee[1]\).
Here the path from \(-L_z\) to \(V^\vee\) is that of the
triangle \(V^\vee\to0\to L_z\), compatible with sums of bundles.
On a split flag the two systems are products of the single
zero-section arrows repeated by identities. Indeed the spans
of the flag are the products of the corresponding switching
spans, and the twists use direct sum on these products.
The monoidal path above therefore compares the two split systems.
More explicitly, for a selected subchain the factors switching
in each successive block combine by direct sum. The constant
source factors are units and the constant target factors pull
the subchain back to the new base. Iterated selection uses the
same block sums and pullbacks by the monoidal compatibility of
\eqref{eq:divideR}. This gives the split path with fixed vertices.

\emph{From split flags to all flags.}
Apply Lemma~\ref{lem:pathdetect} with \(P_a=a_*\). For each \(n\)
multiplication before direct image for the composite \(a\) gives
a commutative square
\[
\begin{tikzcd}[column sep=4em]
 \cB_E(n)\arrow[r,"\sim"]\arrow[d]&
 \cB_E^{\spfl}(n)\arrow[d]\\
 B^n(P)\arrow[r]&B^n_{\spfl}(P).
\end{tikzcd}
\]
The top arrow is Theorem~\ref{thm:detect} for families on the
last term. The right vertical arrow is \eqref{eq:divideR} for
the sum of the bundles. For the left arrow apply
Lemma~\ref{lem:atlas}. On a coordinate flag shrink the ambient
about the center as in Lemma~\ref{lem:divide}. The immersion
is there the restriction of a zero section. Both mapping spaces
are unchanged by shrinking, by open descent and vanishing off
the center. Thus \eqref{eq:divideR} applies again. For empty
center both spaces are contractible, and in degree zero both
vertical maps are identities. Hence the lower restriction is
an equivalence in each degree. Only these restriction maps
must commute with cofaces, as proved in Lemma~\ref{lem:pathdetect}.
The lemma now lifts the specified split path.
\end{proof}

\point{What will be descended}
We use the path of \(E\)-linear systems before composing with
the semilinear operation. On a single closed immersion the
resulting square reads
\begin{equation}\label{eq:psiinter}
             \psi R_a\simeq R_a^d\,a_*\psi .
\end{equation}
For descent the path also compares the two augmentations of a
diagram, with the same comparison on their common restriction.

\Needspace{16\baselineskip}
\subsection*{One diagram of smooth tests}

\begin{proof}[Proof of Theorem~\ref{thm:chow}]
Choose a finite open cover \(j_i:U_i\hookrightarrow X\)
with closed immersions \(U_i\hookrightarrow M_i\) into smooth
separated \(Y\)-schemes. Take affine opens over affine opens of
\(Y\) and relative affine spaces there. For a nonempty subset \(I\)
of indices put
\[
 U_I=\bigcap_{i\in I}U_i,\quad M_I=\prod_{i\in I,Y} M_i,\quad
 i_I:U_I\to M_I,\quad s_I=(j_I,i_I):U_I\to X\times_Y M_I .
\]
Write \(p_I:M_I\to Y\). The \(i_I\) are closed by the separated
diagonal of \(X/Y\), and the graphs \(s_I\) are closed as well.
Both are quasi-smooth by the cotangent triangles, since \(p_I\)
is smooth, \(f j_I\) is quasi-smooth and \(j_I\) is open.

\emph{The diagram before localization.}
Order the indices by reverse inclusion. On smooth tests
\(V\to M_I\) use the presheaf of modules
\[
       F_I(V)= A(Z_I(V)),\qquad Z_I(V)=V\times_{M_I}U_I .
\]
For \(I\supset L\), \(V\to M_L\) is also smooth.
The map \(Z_I(V)\to Z_L(V)\) is a quasi-smooth closed immersion.
Indeed, before base change it is
\(U_I\to M_I\times_{M_L}U_L\), closed since its composite into
\(M_I\) is closed, and quasi-smooth since the target is smooth
over \(U_L\) and \(U_I\) is open in \(U_L\).
At the same test there are two augmentations, pictured here
for one arrow. Write \(X_V=X\times_Y V\).
\begin{equation}\label{eq:testcones}
\begin{tikzcd}[row sep=2.2em,column sep=5em]
 Z_I(V)\arrow[r,hook]\arrow[d,hook,swap,"s_{I,V}"]&
 Z_L(V)\arrow[dl,hook,"s_{L,V}" description]\arrow[d,hook,"i_{L,V}"]\\
 X_V\arrow[r,"f_V"']& V .
\end{tikzcd}
\end{equation}
Here the composite to \(V\) is \(i_{I,V}\).
Subscript \(V\) denotes base change. Only the bottom arrow
can fail to be closed.

\emph{Two linear diagrams.}
Run the construction for each of the systems \(D=R^\psi,R^d\).
Both are defined on proper quasi-smooth strings. Their comparison
is available only on the closed strings. We keep these two facts
separate.

For any such string over \(V\), taking sections gives a diagram
of \(A(V)\)-modules with terms \(A(Z)\) for the schemes \(Z\) in
the string. Indeed for \(a:Z\to Z'\) use
\[
 A(Z)=\operatorname{map}_{\MS(Z')}(\one,a_*E_Z)
        \xrightarrow{D_a} A(Z').
\]
The identifications on subchains are the composite adjunction
identifications. In particular dropping a terminal scheme gives
the same diagram on the preceding terms with the original
\(A(V)\)-action. Changes of \(V\) act on these diagrams by base
change, by Lemma~\ref{lem:alltests}.

For a chain \(I_0\supset\cdots\supset I_l\) and a single
\(V\) smooth over \(M_{I_0}\), take the string
\begin{equation}\label{eq:twotails}
 Z_{I_0}(V)\longrightarrow\cdots\longrightarrow Z_{I_l}(V)
             \longrightarrow X_V\xrightarrow{f_V}V .
\end{equation}
Omitting \(V\) or \(X_V\) gives the two closed augmentations
of the same top flag in \eqref{eq:testcones}. Omitting the first
index views \(V\) as smooth over the next ambient. All these
operations commute with pulling the flag back along a map of
tests over \(M_{I_0}\).

To put the terms on the smooth site of \(Y\), left Kan extend
\(F_I\) along smooth composition \(\mathrm{Sm}_{M_I}\to
\mathrm{Sm}_Y\) on presheaves of modules and localize as in
Lemma~\ref{lem:periodic}. The resulting object is
\[
                  P_I=p_{I\sh}i_{I*}E .
\]
Indeed the right adjoint on a local module \(C\) evaluates it on
the same \(V\) viewed over \(Y\), which is \(p_I^*C\) by smooth
adjunction. The objects are independent of \(D\), but the
arrows need not be.

Explicitly, before localization the term at a smooth \(Y\)-test
\(W\) is
\[
   \colim_{(V,\,W\to V)^{\rm op}}
                A(W)\otimes_{A(V)}F_I(V) ,
\]
where \(V\) is smooth over \(M_I\) and \(W\to V\) is over \(Y\).
For \(I\supset L\) forget coordinates in the indexing category
and apply \(D\) to \(Z_I(V)\to Z_L(V)\). A change of \(V\)
uses the same pullback square before and after forgetting.
For the last two terms of \eqref{eq:twotails} use restriction
from \(V\) to \(W\), with the scalar action of \(A(W)\). They
give the presheaves of \(f_*E_X\) and \(E_Y\). Thus each simplex
of \eqref{eq:twotails} gives the corresponding simplex of the
Kan extensions with these targets. This describes the two
augmentations and their comparison before taking the colimit
over \(I\).

Write \(P^D=\colim_I P_I^D\) with the indicated arrows. The
full string \eqref{eq:twotails} gives
\begin{equation}\label{eq:bigcone}
 f_*E_X\xleftarrow{\ B^D\ }P^D\xrightarrow{\ A^D\ }E_Y,
               \qquad D_f B^D\simeq A^D .
\end{equation}
For the equality we used composition in each system separately,
including the possibly nonclosed \(f_V\). For the comparison
delete that edge by taking the two faces specified above.
Lemma~\ref{lem:closedadams} applies to both. Their restrictions
agree on the top flag by the common face omitting both last
terms. Hence, writing superscripts \(\psi,d\) for the two choices
of system, we obtain a single equivalence
\begin{equation}\label{eq:samecone}
 c:P^\psi\simeq P^d,\qquad B^d c\simeq B^\psi,\qquad
                          A^d c\simeq A^\psi .
\end{equation}
The two targets have identity comparisons. This uses only
\(E\)-linear maps and makes no Adams assertion for \(f_V\).

\emph{Cancellation by open descent.}
We show \(B^\psi\) is invertible. Take \(D=R^\psi\) and put
\(q_I:X\times_Y M_I\to X\). Over \(X\) make the same construction
with ambients \(X\times_Y M_I\), graphs \(s_I\) and the single
augmentation
\[
      Q_I=q_{I\sh}s_{I*}E
         \xrightarrow{\epsilon_{q_I}\,q_{I\sh}D_{s_I}} E_X .
\]
There is a map of augmented diagrams \(P^\psi_\bullet\to
f_*Q_\bullet\) over \(f_*E_X\). To give its component by
adjunction, evaluate \(Q_I\) at the smooth \(X\)-test \(X_V\).
Use the Kan extension unit at \(X_V\) over \(X\times_Y M_I\)
and the identification
\[
        X_V\times_{X\times_Y M_I}U_I=Z_I(V) .
\]
For every chain, this is the identity on the entire string in
\eqref{eq:twotails} ending at \(X_V\), followed by the Kan units.
It is therefore compatible with all face maps, including the
augmentation. At \(I\), if \(g_I:X\times_Y M_I\to M_I\), the
adjunct just described is
\[
 i_{I*}E=g_{I*}s_{I*}E
 \longrightarrow g_{I*}q_I^*q_{I\sh}s_{I*}E
 \simeq p_I^* f_*Q_I .
\]
This is the unit followed by inverse base change, so the
component is exactly the exchange equivalence of
Lemma~\ref{lem:exchange}.

Over \(U_I\) the map \(q_I\) is projection from a trivial affine
space, by the choice of the \(M_i\). Translation takes the graph
to the zero section. The smooth adjunct of \(D_z\) there is
\(\Psi r_{V_0}\) for the corresponding trivial bundle \(V_0\), hence invertible.
Exchange for the open immersion over \(U_I\) and the closed
graph identifies \(Q_I\to E_X\) with the open counit
\(j_{I\sh}E_{U_I}\to E_X\). The assertion about the arrow follows
by adjunction from its restriction to \(U_I\).

Restrict the diagram to \(U_i\). The arrow
\(Q_{I\cup\{i\}}\to Q_I\) becomes an equivalence, since both
terms over \(E_{U_i}\) are the open counit for \(U_I\cap U_i\).
Any arrow over \(E_{U_i}\) between these is invertible by open
adjunction and full faithfulness of extension by zero. The
functor \(I\mapsto I\cup\{i\}\) to subsets containing \(i\)
is right adjoint to the inclusion in reverse inclusion order,
hence final. Its natural arrow to \(I\) gives the equivalences
just verified. The smaller poset has terminal object \(\{i\}\).
Thus \(\colim_I Q_I\to E_X\) is an equivalence on every \(U_i\),
hence globally. The poset has finitely many nondegenerate
simplices, so exactness of \(f_*\) suffices to preserve this
colimit. This proves the claim about \(B^\psi\).

Finally \eqref{eq:bigcone} and \eqref{eq:samecone} give
\[
 R_f^\psi B^\psi \simeq A^\psi \simeq A^d c
           \simeq R_f^d B^d c\simeq R_f^d B^\psi .
\]
Cancel \(B^\psi\), then precompose with \(f_*\psi_X\).
The scalar extension square gives
\(\psi_Y R_f=R_f^d f_*\psi_X\) in \(\mathrm h\MS(Y)\).
Apply \eqref{eq:relsections} to the equality there. The test
description identifies the map on the fiber with derived direct
image and its base change comparison. For smaller supports use
the enlargement in the proof of Corollary~\ref{cor:support}.

\Needspace{39\baselineskip}
\emph{Recovering the grading.}
Let \(D_k\) act on weight \(a\) by \(k^a\). By
\cite[Prop.~9.13]{AHI}, \(\ch\psi=D_k\ch\). We have
\begin{equation}\label{eq:chowtheta}
        \ch(d_f)=k^{-d}\,\frac{D_k\td(T_f)}{\td(T_f)} .
\end{equation}
Indeed compare the Thom ratios of \(\ch\psi\) and \(D_k\ch\)
on \(-T_f\). The ratio of \(D_k\) on a periodic Thom class
of rank \(r\) is \(k^r\), because the unperiodized orientation
is in \(H\) and the period has weight one. Thus
\(\td(T_f)\ch(d_f)=k^{-d}D_k\td(T_f)\) by the perfect-complex
Thom comparisons. This argument also covers negative ranks.

Precompose the internal Adams formula, rationalized, with
\(f_*(\ch_X^{-1}m_{\td(T_f)^{-1}})\) and postcompose with
\(\ch_Y\). By \eqref{eq:chowtheta} the factor \(\ch(d_f)\)
cancels the transformed inverse Todd class up to \(k^{-d}\).
Thus in the motivic homotopy category
\[
                   D_k I_f=k^{-d} I_f\, f_*D_k .
\]
Restrict to \(f_*(H_X\tw a)\). On the sum of the target weights
\(b\ne a-d\), the operator \(D_k-k^{a-d}\) has inverse the
direct sum of the scalars \((k^b-k^{a-d})^{-1}\).
The projection to this whole complement therefore vanishes.
This uses only the coproduct decomposition of \eqref{eq:ch},
with no finiteness hypothesis on Krull dimension. Applying
sections or \(\Gamma_v\) now gives the asserted integration
on absolute or relative groups, respectively. In absolute notation it is
\[
 H^{b,a}(X)\longrightarrow H^{b-2d,a-d}(Y)
 \quad\text{by restricting }I_f\text{ in degree }2a-b .
\]
Transitivity follows from \(T_{gf}=T_f+f^*T_g\), projection for
perfect complexes and composition of direct images. The same
calculation gives projection, and derived base change follows
from base change on perfect complexes. Sum over rank loci if
necessary. Substituting \(\td(T_f)\ch(x)\) in \eqref{eq:chowH}
gives the Chern character formula with integral input. For a
projective-space factorization the answer agrees with
Section~\ref{sec:elementary} by its uniqueness argument.
\end{proof}

\point{Comparison with the first proof}
The substantive assertion about \eqref{eq:chowH} is its degree
on individual weights. Conjugating direct image by the character
alone gives no such assertion. The proof above constructs graded
integration in the motivic homotopy category without identifying
a sphere trace.
Once the first construction is available, \eqref{eq:internal}
and invertibility of the rational character identify this
integration with \(f_*^H\), also on relative groups. The argument
does not construct traces for general coefficients. Its coherence
input is the closed comparison of Lemma~\ref{lem:closedadams}.

\clearpage
\section{Duality, virtual genera and cobordism operations}\label{sec:examples}

Throughout this section \(f:X\to Y\) is proper quasi-smooth,
\(L_f=L_{X/Y}\) and \(d=\rk L_f\). All formulas are applied on
constant rank loci. We use \(K\)-theory with its period absorbed.

\subsection*{Integral duality}

\begin{corollary}[Duality on higher \(K\)-groups]\label{cor:dual}
Let \(D_X\) be the involution of nonconnective \(K\)-theory induced
by \(P\mapsto P^\vee=\RR\mathcal Hom(P,\cO_X)\), and write
\(x^\vee=D_X(x)\). For every \(m\in\Z\) and \(x\in K_m(X)\),
\begin{equation}\label{eq:dualK}
       (\RR f_*x)^\vee
       =(-1)^d\RR f_*\bigl([\det L_f]\,x^\vee\bigr).
\end{equation}
This holds integrally, also on the relative groups and groups
with supports of Corollary~\ref{cor:support}.
\end{corollary}
\begin{proof}
We first identify the operation as a map of spectra. For a small
idempotent-complete stable category \(\mathcal C\), passage to
opposites gives a natural multiplicative equivalence
\(K(\mathcal C)\simeq K(\mathcal C^{\rm op})\).
Indeed, taking opposites is a symmetric monoidal involution
on such categories. It preserves exact sequences, and the tensor
comparison follows by the universal property for biexact
functors. Thus it acts on localizing motives, fixing the tensor
unit by duality of finite spectra. Apply it to maps out of the
unit, using \cite[Ths.~8.7 and 9.8]{BGTU} and
\cite[Th.~1.4 and Cors.~1.6--1.7]{BGT}.
On the core this sends an object to the same object and an
isomorphism to its inverse viewed in the opposite category.
Indeed the point of \(K(\mathcal C)\) associated to \(P\) is
induced by the functor on finite spectra taking the sphere to
\(P\). Passing to opposites and precomposing with finite duality
gives the stated point in \(K(\mathcal C^{\rm op})\), also for
families of equivalences.

Thus the operation on spectra is the composite
\[
 D_X:K(\Perf(X))\xrightarrow{\sim} K(\Perf(X)^{\rm op})
                  \xrightarrow{K((-)^\vee)} K(\Perf(X)).
\]
This natural multiplicative involution restricts on
\(\mathrm{Pic}\) to \(L\mapsto L^{-1}\), including its action on
isomorphisms. On \(\PP^1\) it sends \(1-[\cO(-1)]\) to
\(1-[\cO(1)]=-\beta\). By Lemma~\ref{lem:periodic} the adjoint
map \(\Sigma^\infty_T A_X\to\kk_X\) therefore factors through
Bott inversion. In the presentation of \(\kk_X\) by the
Bott-inverted suspension spectrum of \(\mathrm{Pic}_+\),
this endomorphism and \(\psi^{-1}\) are induced by the same
map of commutative monoids
\cite[5.3.2 and Th.~5.3.3]{AI}, \cite[Ex.~9.6]{AHI}.
Taking zeroth levels identifies the two operations on the
entire nonconnective spectrum.

Now \(P_{-1}(t)=-t^{-1}\), so
\(\theta^{-1}(A)=(-1)^{\rk A}[\det A]^{-1}\), where the
superscript on \(\theta\) indexes the operation. For a perfect
complex this follows by the universal rank-zero detection
used to construct \(\vartheta_k\) in Section~\ref{sec:character}. The determinant character
on \(K\) is induced by the graded determinant of bundles under
group completion, so on \(A-n\) the two normalized classes both
restrict to \(\prod_i[L_i]^{-1}\). Taking the reciprocal of this class in
\eqref{eq:arr} now gives \eqref{eq:dualK}. Duality commutes with
pullback of perfect complexes and preserves their supports.
\end{proof}

For a smooth proper map over a noetherian scheme this is the
identity on classes coming from
\[
 (\RR f_*P)^\vee\simeq
     \RR f_*\big(P^\vee\otimes\Omega^d_{X/Y}[d]\big)
\]
by \cite[Tags 0A9Q and 0BRT]{Stacks}. The shift accounts for
the sign. For a closed immersion of codimension \(c\) with
normal bundle \(N\), the multiplier is \((-1)^c[\det N]\).
The assertion for general \(f\) concerns \(K\)-theory. It does
not construct the duality equivalence of complexes.

\subsection*{A virtual Hirzebruch genus}

Use the polynomial ring spectrum
\(\kk[s]=\bigoplus_{n\ge0}\kk\,s^n\) with \(s\) in degree zero.
This is the monoid algebra of the discrete additive monoid
\(\mathbb N\). It commutes with change of base and its groups on
a qcqs scheme are polynomial groups by compactness of the unit.
We will specialize \(s=y/(1+y)\). This gives a meaning to
inversion of \(y\) even for virtual bundles.

\point{The exterior class on perfect complexes}
For \(A\) perfect of rank \(r\) put
\[
 \lambda_y(A)=(1+y)^r\,q_{y/(1+y)}([A]-r),\qquad
 q_s\Big(\sum_{i=1}^n [M_i]-n\Big)
       =\prod_{i=1}^n\big(1+s([M_i]-1)\big),
\]
where \(M_i\) are universal lines. Here \(q_s\) is a unit on the
rank-zero \(K\)-space with coefficients in \(\kk[s]\).
The product and its inverse are symmetric series in the
\([M_i]-1\) with polynomial coefficients in \(s\), so descend
uniquely to \(\Vect_n\) by \cite[Th.~6.3]{CF}. The factor for
a trivial line is one. The surjective restriction maps in this
degree and the adjacent degree and \cite[Prop.~7.1]{CF} give
the class on the rank-zero space as in Lemma~\ref{lem:thom}.
The same argument for two lists gives multiplicativity for
addition in \(K\), hence for triangles. For a bundle this is
\(\sum_i[\bigwedge^i A]y^i\) by the splitting principle.
In particular for \(A=[A^{-1}\to A^0]\) the answer is the
quotient \(\lambda_y(A^0)/\lambda_y(A^{-1})\).
The universal definition works without such a global presentation
and gives \(\lambda_y(A)\in K_0(X)[y,(1+y)^{-1}]\).

\begin{proposition}[Hirzebruch--Riemann--Roch with parameter \(y\)]
\label{prop:hirz}
There is a unital ring map \(\Phi:\MGL\to\kk[s]\) with the
following property. Write \(\Phi_y\) for its specialization
at \(s=y/(1+y)\). For every bigraded cobordism class \(z\) on \(X\),
\begin{equation}\label{eq:hirz}
 (1+y)^d\Phi_y(f_*^{\MGL}z)=
     \RR f_*\bigl(\lambda_y(L_f)\,\Phi_y(z)\bigr).
\end{equation}
For \(z\) of bidegree \((b,a)\) the equality is in
\(K_{2a-b}(Y)[y,(1+y)^{-1}]\). For \(Y=\Spec k\) and \(z=1\) the
right side defines the virtual genus \(\chi_y^{\rm vir}(X)\).
\end{proposition}
\begin{proof}
Write \(x=1-[L^\vee]\) for the geometric Euler coordinate in
\(\kk\). Prescribe the new Euler coordinate
\[
 \Psi_s(x)=\frac{x}{1-sx}=\sum_{n\ge0}s^n x^{n+1}.
\]
It is normalized since its linear coefficient is one.
In terms of the orientation coordinate \(c(L)=[L]-1\), the
new orientation is \(-\Psi_s(-c(L))\), with the grading
restored by the Bott period. The series is taken in the line
coordinate on \(\mathrm{Pic}\), so is defined by
\cite[Th.~6.3]{CF}. It agrees with \(c\) on \(\PP^1\) since
\(c^2=0\) there. By \cite[Th.~7.5]{CF} it determines \(\Phi\).
Use the original orientation on the
target when applying Theorem~\ref{thm:change}. Formula
\eqref{eq:series} gives
\[
       \td_\Phi(L)=\frac{x}{\Psi_s(x)}
                     =1+s([L^\vee]-1).
\]
For any perfect \(W\) of rank \(r\) the factor is therefore
\(q_s([W^\vee]-r)\). Indeed on the universal
rank-zero Thom spectrum the image orientation is the usual
\(K\)-orientation multiplied via the Thom diagonal by \(q_s^{-1}\)
on the quotient bundle \(\xi\). These two classes agree after
restriction to each split universal bundle by the line computation,
hence agree by the detection argument of \eqref{eq:univthom}
with coefficients in \(\kk[s]\). Evaluate on \(\xi=W^\vee-r\).
The trace on \(\kk[s]\) acts coefficientwise by
\eqref{eq:oriented} and preservation of sums by \(f_*\).
Apply Theorems~\ref{thm:change} and \ref{thm:integral}, specialize
\(s=y/(1+y)\) and use \(T_f^\vee=L_f\).
\end{proof}

For a smooth proper \(X/k\) we obtain the usual unnormalized
genus
\[
 \chi_y(X)=\sum_{i=0}^d\sum_j(-1)^j
                 \dim_k H^j(X,\Omega^i_{X/k})\,y^i .
\]
For example \(\chi_y(\PP^1)=1-y\), since
\(\Omega^1_{\PP^1}=\cO(-2)\) has Euler characteristic \(-1\).
Thus the value of \(\Phi_y\) on the cobordism class of \(\PP^1\)
is \((1-y)/(1+y)\). At \(y=0\) one recovers the direct image
of the structure sheaf.

For the obstruction-theoretic convention compare
\cite[Defs.~4.1--4.2]{FG}, replacing their \(y\) by \(-y\).
The comparison can be read directly for the derived zero locus
\(i:X\to M\) of a section of a bundle \(V\) on a smooth proper
\(M/k\). The cotangent triangle gives
\([L_{X/k}]=i^*([\Omega^1_{M/k}]-[V^\vee])\).
The Koszul resolution and projection give
\[
 \chi_y^{\rm vir}(X)=
 \chi\left(M,\lambda_{-1}(V^\vee)
                  \frac{\lambda_y(\Omega^1_{M/k})}{\lambda_y(V^\vee)}
     \right).
\]
Indeed the pushforward of the virtual structure sheaf of the
zero locus is the alternating sum of the Koszul homology sheaves,
which equals the alternating sum of the terms. This computation
requires no regularity of the section.

\point{Reciprocity}
For \(x\in K_m(X)\) put \(\chi_y(f,x)=\RR f_*(\lambda_y(L_f)x)\).
In \(K_m(Y)[y,y^{-1},(1+y)^{-1}]\) we have
\[
       \chi_y(f,x)^\vee=(-y)^d\chi_{1/y}(f,x^\vee).
\]
Duality acts on coefficients and fixes \(y\). To prove the formula,
observe that \(1+s(u^{-1}-1)=u^{-1}(1+(1-s)(u-1))\)
for \(u=[L]\). Multiplication over the universal lines and
rank-zero detection as above give
\[
 D_X\big(q_s([A]-r)\big)=[\det A]^{-1}q_{1-s}([A]-r).
\]
Here duality on the polynomial coefficients is the extension
of the spectrum map in Corollary~\ref{cor:dual}. Since
\(1-s=(1/y)/(1+1/y)\), this yields
\(\lambda_y(A)^\vee=y^r[\det A]^{-1}\lambda_{1/y}(A)\).
Apply \eqref{eq:dualK} to cancel the determinant of \(L_f\).
The localization in the statement permits negative virtual
dimensions and avoids substituting \(1/y\) into a formal series.

\subsection*{Landweber--Novikov operations}

Put \(M=\MGL\), and orient \(M\otimes M\) by the first factor.
Write \(\eta_L(a)=a\otimes1\) and \(\eta_R(a)=1\otimes a\).
In the coordinate \(c\) of \cite[\S6]{CF} the coefficients \(a_i\)
of the universal strict change of coordinate satisfy
\[
  \eta_R c=\eta_L c+\sum_{i\ge1}a_i(\eta_L c)^{i+1}.
\]
By \cite[Prop.~7.9(ii), Cor.~7.10 and the discussion after
Lemma~8.7]{CF} there is an isomorphism of left \(M\)-algebras
\[
       M\otimes M\simeq M[a_1,a_2,\ldots]
       =\bigoplus_\nu M\tw{|\nu|}\,a^\nu,\qquad
       |\nu|=\sum_{i\ge1}i\nu_i .
\]
The indices are finitely supported multi-indices. We put
\(b_i=(-1)^i a_i\), so in the geometric convention
\(x(L)=-c(L^\vee)\) we have
\begin{equation}\label{eq:LNseries}
 \eta_R x=\Psi(\eta_L x),\qquad
 \Psi(t)=t+\sum_{i\ge1} b_i t^{i+1}.
\end{equation}
Define \(S=\sum_\nu b^\nu S_\nu\) by \(\eta_R\) in this
presentation. Thus \(S_\nu\) raises bidegree by
\((2|\nu|,|\nu|)\) and \(S_0=\id\) by multiplication of
the two factors. The total operation is multiplicative, giving
the Cartan formula by taking coefficients. For the classical
operation on algebraic cobordism of smooth varieties compare
\cite[Th.~2.6, Def.~2.8 and Prop.~2.10]{Sechin}, in the
first Chern coordinate. The sign in \eqref{eq:LNseries}
comes from evaluating the change of coordinate at \(L^\vee\)
and multiplying by \(-1\). In particular the operation
indexed by \(b_1\) is the negative of the one indexed by \(a_1\).

\Needspace{34\baselineskip}
\begin{theorem}[Riemann--Roch for cobordism operations]\label{thm:LN}
Let \(Q_b\) be the multiplicative characteristic class with
\[
                   Q_b(L)=\left(1+\sum_{i\ge1}b_i x(L)^i\right)^{-1}.
\]
For every \(z\in M^{*,*}(X)\),
\begin{equation}\label{eq:LN}
 S(f_*^M z)=f_*^M\big(Q_b(T_f)\,S(z)\big).
\end{equation}
In particular, if \(S_1=[b_1]S\), then
\[
 S_1(f_*^M z)
    = f_*^M\big(S_1(z)+c_1^M(L_f)\,z\big).
\]
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:change} to \(\eta_R\).
The left orientation makes the trace on \(M\otimes M\)
the trace of \(M\) tensored with the second factor, by
\eqref{eq:oriented}. Equivalently, in the displayed polynomial
decomposition it acts coefficientwise. Indeed the Thom map is
extended along \(\eta_L\), and the sphere trace commutes with
each inclusion of an \(M\)-summand. The projection formula
and preservation of sums by \(f_*\) give the assertion for
the full sum.

By \eqref{eq:series} and \eqref{eq:LNseries} the inverse Thom
ratio on a line is \(Q_b(L)\). To evaluate on a perfect
complex \(W\), take each coefficient of \(\prod_j Q_b(L_j)\)
on the universal sum of geometric lines. It is a symmetric
polynomial in the Euler roots, unchanged by adding a trivial
line. Equivalently the variables are the negatives of the
Chern roots of \(W^\vee\). The restriction tower of
Lemma~\ref{lem:thom} defines that coefficient on the rank-zero
space, and testing on two lists proves multiplicativity.
Applying the Thom diagonal to the inverse series and testing
on \(\MGL(n)\) as in \eqref{eq:univthom} identifies these
coefficients with those of \(\td_{\eta_R}(W)\).
This also specifies the meaning of \(Q_b\) on virtual differences.
All coefficients in a fixed monomial require only finite sums.
In fact the total class on a qcqs scheme has finite support in
the monomials by compactness of the unit and the displayed
coproduct decomposition. This proves \eqref{eq:LN}.

The coefficient of \(b_1\) in \(Q_b(W)\) is
\(-\sum_j x(L_j)=c_1^M(W^\vee)\) by the Whitney sum formula
in the quotient convention. Taking this coefficient in
\eqref{eq:LN} gives the last identity. For a closed immersion
with normal bundle \(N\), the factor is \(Q_b(N)^{-1}\).
on a normal line it is \(\Psi(x)/x\), as also follows directly
from the zero section.
\end{proof}

\point{The two operations of weight two}
Put \(S_2=[b_2]S\), \(S_{11}=[b_1^2]S\), and
\(c_i=c_i^M(L_f)\). Then
\[
\begin{aligned}
 S_2(f_*^M z)&=f_*^M\big(S_2(z)+(2c_2-c_1^2)z\big),\\
 S_{11}(f_*^M z)&=f_*^M\big(S_{11}(z)+c_1 S_1(z)
                                      +(c_1^2-c_2)z\big).
\end{aligned}
\]
Indeed, for roots \(t_j\) of \(L_f\) the factor for the
dual line, through weight two, is
\(1+b_1t_j+(b_1^2-b_2)t_j^2\).
The two coefficients in the product are
\(-\sum_j t_j^2\) and
\(\sum_j t_j^2+\sum_{i<j}t_it_j\), respectively.
The same identities for perfect complexes follow by the
universal restriction argument above. Multiplication by
\(S(z)\) gives the additional term \(c_1S_1(z)\) in the
second identity.

\clearpage
\section{The cyclotomic trace and categorical transfer}\label{sec:tc}

For a qcqs derived scheme \(Z\) let
\[
 \TC(Z)=\TC(\Perf(Z)),\qquad \TC_p(Z)=\TC(Z)^\wedge_p,
 \qquad \tr_c:K(Z)\longrightarrow\TC(Z).
\]
Completion is derived. An exact functor on perfect complexes
induces a map on \(\TC\). In particular a proper quasi-smooth
\(f:X\to Y\) gives the categorical transfer
\(C_f=\TC(\RR f_*):\TC(X)\to\TC(Y)\).
The square with \(\tr_c\) and \(\RR f_*\) already commutes by
naturality on stable categories. The comparison below identifies
the transfer on the entire source and gives a filtered lift.

We distinguish the spectrum \(C_S\in\MS(S)\) representing
\(\TC\) on smooth \(S\)-schemes from its pullback to another
base. Write \(C_{p,S}\) for the corresponding \(p\)-complete
spectrum. On periodic coefficients use the orientation induced
from \(\kk\) by \(\tr_c\). For a morphism \(v:S'\to S\) the
restriction map
\[
             \rho_v:v^*C_S\longrightarrow C_{S'}
\]
is adjoint to pullback on all smooth tests. The same notation
will be used for other coefficient systems. All transfers in
this section are maps of spectra.

A \emph{linear system} consists of module maps on smooth tests
over the target, with the composition and cartesian change data
of Section~\ref{sec:systems}. We use all injective face maps,
including both outer faces, with no additional degeneracy data.
Use the algebra \(\TC_p\) for the underlying system and
\(\Fil^\bullet\TC_p\) for the filtered system, with the shifts
of Lemma~\ref{lem:filmod}. An enhancement includes a specified
identification with the categorical system after forgetting
the filtration. This identification includes the homotopies
for all flags and changes of base.

\begin{theorem}[Comparison and filtered transfer]\label{thm:TC}
Let \(f:X\to Y\) be proper quasi-smooth of virtual dimension \(d\).
\begin{enumerate}
\item In \(\MS(Y)\), with periods absorbed, the following
triangle commutes.
\begin{equation}\label{eq:tccomp}
\begin{tikzcd}[column sep=5em,row sep=1.6em]
 f_*f^*C_Y\arrow[r,"f_*\rho_f"]\arrow[dr,swap,"G_f^{C_Y}"]&
 f_*C_X\arrow[d,"C_f"]\\
 &C_Y .
\end{tikzcd}
\end{equation}
Here \(C_f\) on a smooth \(Y\)-test \(U\) is
\(\TC(\RR f_{U*})\). The analogous statement holds for \(C_p\).
For every \(r\ge1\), \(\rho_f\) is invertible modulo \(p^r\).
Consequently after \(p\)-completion the geometric transfer agrees
with the categorical one on all of \(\TC_p(X)\).
\item The \(p\)-completed categorical transfers, for all proper
quasi-smooth morphisms together, have a contractible space of
enhancements to a linear system for the motivic filtration.
At \(f\) this gives
\begin{equation}\label{eq:filteredTC}
 G_f^{\tc}:\Fil^\bullet\TC_p(X)\longrightarrow
                        \Fil^{\bullet-d}\TC_p(Y).
\end{equation}
On the \(a\)-th graded piece it is integration for the induced
syntomic orientation,
\[
 \RR\Gamma_{\rm syn}(\widehat X_p,\Z_p(a))[2a]
 \longrightarrow
 \RR\Gamma_{\rm syn}(\widehat Y_p,\Z_p(a-d))[2a-2d].
\]
Here one takes zero graded pieces at negative indices.
\item Integrally, \(C_f\) on all of \(\TC(X)\) is obtained
by a limit of geometric transfers on absolute \(\kk\)-modules
as in \eqref{eq:TCsquare}. The triangle above is the direct
comparison with the ordinary pullback of \(C_Y\).
\end{enumerate}
\end{theorem}

For a single map even linear lifts can have a noncontractible
space of choices. Propositions~\ref{prop:tcsingle} and
\ref{prop:tcstrong} separate two sources of ambiguity.
Remark~\ref{rem:tcbare} treats the further loss of linearity.
We first compare the periodic transfers and recover the integral
arrow. The filtered argument uses two further facts. A compatible
proper system with invertible section adjuncts is determined by
its closed restriction (Lemma~\ref{lem:restricttc}). On closed
flags the comparison reduces to filtration zero by \eqref{eq:tclong}.

\Needspace{16\baselineskip}
\subsection*{The comparison with variable coefficients}

\begin{lemma}[Extension of the \(K\)-theory transfer]\label{lem:tcmodule}
Let \(D_S\) be a family of \(\kk_S\)-modules with linear pullback
comparisons \(\rho_v\) compatible with composition and identities.
Suppose it has \(\kk_Y\)-linear transfers
\(D_f:f_*D_X\to D_Y\) satisfying the mixed projection formula
\[
  D_f\big(x\cdot\rho_f(f^*u)\big)=R_f(x)\cdot u
\]
as a homotopy of \(A_Y\)-balanced pairings of sheaves of
spectra on smooth tests over \(Y\). The notation denotes the two
maps on
\(\omega_Y(f_*\kk_X)\otimes_{A_Y}\omega_YD_Y\), where
\(A_Y(U)=K(U)\). On \(U\) the variables \(x,u\) stand for the
factors \(K(X_U),D(U)\). For a diagram require this homotopy
in the diagram category. Let \(R_f\) be the transfer of
Proposition~\ref{prop:perf}. Then
\[
 D_f\circ f_*\rho_f=G_f^{D_Y}:
                   f_*f^*D_Y\longrightarrow D_Y .
\]
On a module, \(G_f\) denotes the extension of the periodic
\(K\)-oriented trace. The comparison is natural in diagrams of
such modules with their pairings.
\end{lemma}
\begin{proof}
The projection formula gives
\[
 (f_*\kk_X)\otimes_{\kk_Y}D_Y
                       \xrightarrow{\sim} f_*f^*D_Y .
\]
It holds on free modules by Lemma~\ref{lem:exchange} and
then by bar resolutions since \(f_*\) preserves colimits.
Follow this equivalence by \(f_*\rho_f\) and \(D_f\).
Under \eqref{eq:multilinear} the resulting pairing is exactly
the left side of the hypothesis. Indeed the projection map
is adjoint to the counit on the first factor and the identity
on the pulled-back second factor. The hypothesis identifies
this composite with \(R_f\otimes_{\kk_Y}\id\).

The comparison of Theorem~\ref{thm:integral} takes place in
\(\kk_Y\)-modules. The path on closed flags there is linear,
the graph comparisons are linear after extension of scalars,
and a class determining a Thom map on a free module determines
its linear extension. Choose this comparison for \(R_f\) once.
Tensoring it with \(D_Y\) gives the required identification
by \eqref{eq:oriented}. For diagrams use the same comparison
tensored with the diagram, and the given natural homotopy of
pairings. This last observation lets us take limits of the
comparisons without choosing separate homotopies at each level.
\end{proof}

\point{Checking the hypotheses for the cyclotomic trace}
We give the categorical input in detail. Use topological
Hochschild homology \(\THH\) valued in cyclotomic spectra and
\(\TC=\operatorname{map}_{\mathrm{CycSp}}(\one,\THH(-))\).
See \cite[Def.~II.1.8 and Constr.~IV.2.1]{NS},
\cite[\S\S1.1.1--1.1.2]{HN} and \cite[Cors.~6.8 and 6.10]{Nik}.
The cyclic tensor construction pairs the factors of two cyclic
words term by term. It is compatible with the circle action and
Frobenius by the lax symmetric monoidal Tate diagonal. This gives
the external products on \(\THH\) and on \(\TC\), natural in
exact functors in each variable. For the monoidal construction
see \cite[\S III.3 and \S IV.2]{NS} and \cite[\S6]{BGT}.
For its formulation over a field see also
\cite[\S4, before Example~4.5]{AMN}. Only external products
are used here, so no K\"unneth isomorphism for \(\TC\) is needed.
Localization for \(\THH\) passes to \(\TC\) by exactness of
mapping out of the unit.

For clarity about nonconnective \(K\)-theory, \(\THH\) with its
cyclotomic structure factors through localizing motives.
Colimits of cyclotomic spectra are computed on underlying
circle spectra, and the cyclic tensor construction commutes
with filtered colimits. Use \cite[Ths.~8.7 and 9.8]{BGTU}
and \cite[Ths.~1.4 and 1.8]{BGT}. Mapping from the unit in
motives to a motive and then applying this realization gives
\[
 \operatorname{map}_{\mathrm{Mot}_{\rm loc}}(\one,U\mathcal A)
   \longrightarrow
 \operatorname{map}_{\mathrm{CycSp}}(\one,\THH(\mathcal A)).
\]
This is the multiplicative cyclotomic trace of
\cite[\S1.1.2]{HN}. The argument uses preservation of filtered
colimits by \(\THH\) with values in cyclotomic spectra. It
imposes no such requirement on \(\TC\).

For \(D=\TC,\THH\) the resulting \(K\)-module on smooth tests
represents a periodic motivic module by
\cite[Remark~5.2.4]{AI}, \cite[Ex.~6.4]{AHI} and
Lemma~\ref{lem:periodic}. Indeed localization gives Nisnevich
excision and the projective bundle decomposition gives the
Bott equivalence. On \(\PP^1_U\) the two summands are induced
by tensor with \(\cO\) and \(\cO(-1)\). Replacing the second by
their difference is an invertible change of basis. The same
arguments work for limits and cofibers of these modules.
Equation~\eqref{eq:zerodirect} identifies the source of the
categorical transfer on \(U\) with \(D(X_U)\).

To see the mixed projection formula, take the square of
biexact functors
\[
\begin{tikzcd}[column sep=8.5em,row sep=2.6em]
 \Perf(X_U)\times\Perf(U)
    \arrow[r,"{(P,Q)\mapsto P\otimes f_U^*Q}"]
    \arrow[d,swap,"{\RR f_{U*}\times\id}"]&
 \Perf(X_U)\arrow[d,"{\RR f_{U*}}"]\\
 \Perf(U)\times\Perf(U)\arrow[r,swap,"\otimes"]&\Perf(U).
\end{tikzcd}
\]
Its commutation is the projection equivalence for perfect
complexes. Apply the external pairing for \(D\) with the
trace on the first variable. By naturality of the trace for
\(\RR f_{U*}\) the bottom pairing now uses \(K(\RR f_{U*})\).
This proves the identity of pairings, including its naturality
on changing \(U\) by derived base change. More explicitly, in simplicial degree \(n\) insert
\(n\) factors of \(\Perf(U)\) between the two input factors.
Use the trace on the first \(n+1\) factors and the product for
\(D\) on the last. The projection equivalence for their tensor
product is compatible with multiplying adjacent factors and
inserting the unit by the module structure on \(\RR f_{U*}\).
This is a homotopy on the two-sided bar construction over
\(A_Y\). Realization and localization give the balanced
homotopy of Lemma~\ref{lem:tcmodule}. An equality on homotopy
groups alone would not suffice. For \(\THH\) they are equivariant for
the circle, with trivial action on \(K\) via
\(\TC\to\THH^{h\mathbb T}\), where \(\mathbb T=S^1\).
They commute with \(\TC\to\THH^{h\mathbb T}\) and passage to
cofibers of multiplication by integers. This proves the
hypotheses of Lemma~\ref{lem:tcmodule} for the diagrams used below.
In particular \eqref{eq:tccomp} follows. The square
\[
\begin{tikzcd}[column sep=4.5em]
 K(X)\arrow[r,"\tr_c"]\arrow[d,swap,"{\RR f_*}"]&
 \TC(X)\arrow[d,"{C_f}"]\\
 K(Y)\arrow[r,swap,"\tr_c"]&\TC(Y)
\end{tikzcd}
\]
is the restriction to the unit of the second factor.
That square alone would only compute the transfer on classes
in the image of the trace.

\subsection*{Pullback of the coefficients}

\begin{lemma}[Polynomial tests]\label{lem:polynomial}
Suppose \(D_S\) is presented by strict \(T\)-spectra
with comparisons \(D_S\to v_*D_{S'}\) compatible with composition.
On the smooth affine tests \(\Spec B\) of an affine base
\(\Spec R\), suppose level \(j\) is functorially \(H_j(B)\),
independent of the base, and the comparison is the canonical
map induced by \(B\to B\otimes_R R'\). Require the analogous
restriction on open subschemes. Suppose each \(H_j\) on animated rings preserves sifted
colimits. Then \(v^*D_S\to D_{S'}\) is an equivalence for
every \(v:S'\to S\). The conclusion holds modulo \(p^r\) if
the hypotheses hold after taking these cofibers levelwise.
\end{lemma}
\begin{proof}
The question is local on source and target. Restrictions to
opens are computed by restriction of tests, so take
\(S=\Spec R\), \(S'=\Spec R'\). Smooth affines form a basis.
On the ring side let \(\mathcal P_R\) be the finite polynomial
\(R\)-algebras, a full subcategory of the smooth \(R\)-algebras.
An animated \(R\)-algebra \(B\) is the sifted colimit of
\(\mathcal P_R/B\) with its tautological diagram. Indeed these
free algebras represent the finite powers of the underlying
space functor. They are compact projective generators, and
\(\mathcal P_R/B\) is sifted since it has finite coproducts.
Equivalently this is the description by product-preserving
presheaves on the category of finite free algebras
\cite[Props.~5.5.8.15 and 5.5.8.22]{HTT}.
The forgetful functor to animated rings preserves these colimits.

Consequently \(H_j\) on smooth \(R\)-algebras is already left
Kan extended from \(\mathcal P_R\). To pull back a level,
left Kan extend along \(A\mapsto R'\otimes_R A\). By composition
of left Kan extensions its value at a smooth \(R'\)-algebra \(B\)
is
\[
 \colim_{\substack{P\in\mathcal P_R\\ R'\otimes_R P\to B}}H_j(P)
       \simeq\colim_{P\in\mathcal P_R/B}H_j(P)
       \simeq H_j(B).
\]
The middle index uses \(B\) as an \(R\)-algebra, which need not
be smooth. The equivalence of indices is the extension of
scalars adjunction. The maps in the display are the actual
restriction maps.

For the passage to spectra first work on the affine basis.
The inverse image on Nisnevich sheaves is left Kan extension
followed by sheafification, by adjunction with restriction of
tests. It is symmetric monoidal, since base change preserves
products of affines and the tensor product preserves colimits
in each variable. It takes \(T\) to \(T\) by the two affine
charts of the projective line. It induces the functor on
elementary blowup localizations because the defining squares
are preserved by base change. Our level comparison is already
an equivalence before imposing the latter localization.
On lax symmetric \(T\)-spectra the induced left adjoint acts
levelwise. These are modules over the free symmetric sequence
algebra on \(T\), which is carried to the corresponding algebra.
Then localize to strict spectra
\cite[Defs.~1.3.4, 1.3.8 and Lemma~1.3.9]{AI}.
This computes motivic pullback since the right adjoint is
restriction on tests. The actual comparison respects bonding
maps by hypothesis, and its target is already strict.
Finite cofibers are levelwise by stability. This gives the
assertion modulo \(p^r\) as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:TC}, first assertion]
It remains to pass from the triangle to the comparison on the
intrinsic source. In the \(T\)-periodic motivic presentation
of \(\THH\) each level on \(\Spec B\) is \(\THH(B)\).
For \(C/p\) each level is \(\TC(B)/p\).
The former commute with sifted
colimits by the cyclic bar construction, the latter by
\cite[Cor.~2.15]{CMM}. Here the underlying connective associative
ring spectrum functor on animated rings preserves sifted colimits,
as these are computed on the underlying connective modules.
The cofiber sequences for successive powers of \(p\) give the
assertion for \(C/p^r\). Thus Lemma~\ref{lem:polynomial} applies
to \(\THH\) and every \(C/p^r\).

Apply Lemma~\ref{lem:tcmodule} to this tower. By the projection
formula its source at level \(r\) is both
\((f_*\kk_X)\otimes_{\kk_Y}(C_Y/p^r)\) and \(f_*(C_X/p^r)\).
Under these identifications \(R_f\otimes\id\) is \(C_f/p^r\).
The identifications are compatible with the reduction maps.
Taking limits and then sections gives the assertion on all
\(p\)-completed classes, since right adjoints preserve limits
and completion is \(\lim_r(-)/p^r\). Equivalently,
\((f^*C_{p,Y})^\wedge_p\simeq C_{p,X}\). We use completed
pullback here, with no interchange of ordinary pullback
and infinite limits.
\end{proof}
\point{Completion and base change}
For use below write \(\MS(S)^\wedge_p\) for localization at the
maps invertible modulo \(p\). Its tensor product and left adjoints
are followed by completion. Indeed this is a tensor ideal
localization, and every exact functor preserves mod \(p\)
equivalences. The reflector is \(A\mapsto\lim_r A/p^r\).
Indeed the fiber is the inverse limit along multiplication by \(p\)
and is uniquely \(p\)-divisible, while maps from such objects
to \(A/p^r\) vanish by the cofiber sequence. Right adjoints
preserve complete objects, since they preserve limits and finite
cofibers. Thus proper projection and exchange, smooth adjunction,
and Zariski descent used above pass to these categories.
In particular all the flag arguments involving limits of mapping
spaces apply there. Sections of a completed object on tests are
the completed sections, by exactness and preservation of limits.

For any \(v:Z'\to Z\) the first assertion modulo all \(p^r\)
gives \((v^*C_{p,Z})^\wedge_p\simeq C_{p,Z'}\). Thus \(C_p\)
is absolute in the completed categories. There the categorical
transfer is a system of \(C_p\)-linear maps on proper flags,
with the periods absorbed. More precisely, extending the system
\(R\) of Proposition~\ref{prop:perf} along \(\kk\to C_p\)
identifies it with that system. To see the coherence, the exact
functors \(\RR f_{U*}\) on the tests are module functors over
\(\Perf(U)\). Their projection equivalences are the mates of
the monoidal pullbacks and paste for a chain of maps.
Apply the multiplicative trace and the external products to the
span diagrams of Proposition~\ref{prop:perf}. This gives the
trace as a transformation of diagrams of \(\kk\)-modules from
\(R\) to the restricted categorical system, with the latter
linear over \(C_p\). In detail, on each interval of a flag
the square is naturality for the exact pushforward functor.
With any number of additional coefficient variables the same
square is obtained by tensoring their pullbacks before applying
that functor. Multiplying adjacent variables and inserting a
unit are the bar faces and degeneracies for module linearity.
These squares are natural in the entire span diagram, hence
also under deleting or composing intervals. Completion is
monoidal for the completed tensor product. Taking the mate
under extension and restriction of scalars now gives the desired
transformation. Indeed extension commutes with every transport
by proper projection and absoluteness, with the same mates for
composites. At a vertex the mate is
\(C_p\otimes_{\kk}\kk\to C_p\), the identity.
It is therefore an equivalence of systems.

\Needspace{10\baselineskip}
\subsection*{Recovering the integral transfer}

\begin{proof}[Proof of Theorem~\ref{thm:TC}, third assertion]
In this proof write \(H(Z)=\THH(\Perf(Z))\), with its
\(\mathbb T\)-action, and \(B(Z)=H(Z)^{h\mathbb T}\).
There is a cartesian square of functors, natural also for exact
pushforward functors,
\begin{equation}\label{eq:TCsquare}
\begin{tikzcd}[column sep=4.2em,row sep=2em]
 \TC(Z)\arrow[r]\arrow[d]&B(Z)\arrow[d]\\
 \displaystyle\prod_p\TC_p(Z)\arrow[r]&
 \displaystyle\prod_p B(Z)^\wedge_p .
\end{tikzcd}
\end{equation}
By \cite[Prop.~II.1.9(i)]{NS} the top horizontal cofiber is
\[
        Q(Z)=\prod_p\big(H(Z)^{tC_p}\big)^{h(\mathbb T/C_p)},
\]
where \(C_p\) in the Tate construction is the cyclic group.
On affines \(H\) is connective. The \(p\)-factor is therefore
\(p\)-complete by \cite[Lemma~I.2.9]{NS} and closure under
limits. Completion at \(q\) of \(Q\) is projection to its
\(q\)-factor, since reduction modulo \(q^r\) commutes with products
and \(q\) acts invertibly on the other factors. The comparison of
the two horizontal cofibers is the completion map
\(Q\to\prod_q Q^\wedge_q\), an equivalence. The four corners
satisfy Zariski descent by localization and preservation of
limits by completion and homotopy fixed points. Thus the
square is cartesian on all qcqs derived schemes. This argument
only uses boundedness on affines.

Here is the precise limit of transfers used in the statement.
For a variable \(Z\), take an object \(H\) with its circle
action and, for every prime, the two towers
\[
       \underline{\TC/p^r}\ \xrightarrow{\ e_r\ }\ H/p^r
                     \ \longleftarrow\ H
                    \quad\text{in }\mathrm{Fun}(B\mathbb T,\Sp).
\]
The underline means trivial action. Keep the objects \(\TC/p^r\)
also as ordinary spectra. The map \(e_r\) is reduction of the
equivariant evaluation adjoint to \(\TC\to H^{h\mathbb T}\).
To form the lower arrow in \eqref{eq:TCsquare}, first use the
constant cone
\[
      \TC/p^r\longrightarrow(\underline{\TC/p^r})^{h\mathbb T}
                 \xrightarrow{e_r^{h\mathbb T}}(H/p^r)^{h\mathbb T}.
\]
The first arrow is essential. The composite is the reduction
of the top arrow since finite cofibers commute with limits in
spectra. Take limits over \(r\) and products over \(p\).
The right vertical arrow comes from the reductions of \(H\)
by the same operations.

Every input of this construction before taking fixed points
is absolute by Lemma~\ref{lem:polynomial}. This includes the
circle diagram objectwise. On it and on the two towers apply
the geometric transfer in \(\kk\)-modules. The mixed pairings
above respect equivariant evaluation, reduction and the maps
of the towers. Lemma~\ref{lem:tcmodule} therefore gives one
comparison of the diagrams of arrows, including these maps.
Form the three corners just described and their pullback in
the arrow category. Naturality of \eqref{eq:TCsquare} identifies
the resulting arrow on the full integral spectra with \(C_f\).
The same construction on smooth \(Y\)-tests computes
\(f_*C_X\to C_Y\) since \(f_*\) preserves limits. The cone from
\(C\) to the input diagram recovers \eqref{eq:tccomp} after
precomposition with \(f_*\rho_f\).
Thus the integral formula takes a limit of geometric transfers.
No interchange of ordinary pullback with this limit is required.
For smooth \(f\) one can identify \(f^*C_Y\) with \(C_X\)
integrally, since smooth pullback is restriction to smooth
\(X\)-tests by smooth adjunction. We do not claim this
identification for a general \(f\).
\end{proof}

\Needspace{15\baselineskip}
\subsection*{Recovering a proper system from closed immersions}

We need a statement about spaces, since equality of the maps on
individual proper arrows does not compare their composition homotopies.
Use the Thom-twisted transports \(a_\act\) of \eqref{eq:compose}.
For an absolute commutative algebra \(E\), let
\(\Sys_E^{\rm pr}\) and \(\Sys_E^{\rm cl}\) denote the two spaces
of Section~\ref{sec:systems}. Require the adjunct
\[
             q_\sh s_\act E_S\longrightarrow E_S
\]
to be an equivalence for each closed section \(s\) of a smooth
separated \(q:D\to S\). Here \(E_S\) is on the source of \(s\).
We denote this condition by a superscript \(+\). These are unions
of components. This condition asks for invertibility and specifies
no choice of inverse.

\begin{lemma}[Restriction to closed flags]\label{lem:restricttc}
Restriction induces an equivalence
\[
         (\Sys_E^{\rm pr})^+\ \xrightarrow{\ \sim\ }\
         (\Sys_E^{\rm cl})^+ .
\]
The same holds in the categories completed at \(p\).
\end{lemma}
\begin{proof}
Write \(r\) for restriction. Given a closed system satisfying
the section condition, apply the construction of
Proposition~\ref{prop:tower} in \(E\)-modules. The section
condition gives the equivalence in Lemma~\ref{lem:open} needed
for open descent. This defines an extension \(e\) into
\(\Sys_E^{\rm pr}\). We check its closed restriction below.
All constructions apply to families parametrized by a space.

\emph{Unaugmented diagrams.}
Let \(R\) be a proper system satisfying the section condition.
We need only the underlying diagram of Lemma~\ref{lem:chartdiagram},
now allowing proper quasi-smooth vertical maps and graphs.
In \eqref{eq:common}, \(h_{ji}\) is proper since \(T_j\) is
proper and \(W_{ji}\) separated over \(M_j\). Both are locally
of finite presentation over \(T_i\), and the same cotangent
calculation gives quasi-smoothness.

In the slice at \(j\), apply \(R\) just to
\[
                 D_{j/}\longrightarrow\mathrm{Sch},
                 \qquad (j\to i)\longmapsto W_{ji}.
\]
Transport the resulting diagram to \(M_j\) by the structural
maps \(W_{ji}\to M_j\). This uses the transport functors along
these maps and requires no chosen edges to an extra vertex.
On closed diagrams it recovers the underlying construction for
\(rR\) by the face deleting the extra vertex. The slice
restrictions and \eqref{eq:graphdiag} hold with their iterated
comparisons by the proof of Lemma~\ref{lem:chartdiagram}.
Indeed the graphs give the same \(W_{ji}\) and only factor their
structural maps.

\emph{Adjoining the empty subset.}
Fix a flag \(\sigma=(X_0\to\cdots\to X_n)\) with presentation
\(P\) as in \eqref{eq:rows}. Use nonempty lists, allowing empty
opens. Concatenation with a fixed nonempty presentation still
contracts \(B\mathcal R(\sigma)\). In reverse inclusion adjoin
a terminal object \(\varnothing\) to \(\pq_P\) and put
\[
 \widehat\pq_P=\pq_P\cup\{\varnothing\},\qquad
 U_{\varnothing,i}=X_i,\qquad M_{\varnothing,i}=X_n .
\]
Use the preceding construction over \(X_k\) on the graphs
\eqref{eq:rows} indexed by \(\widehat\pq_P\times[k]\).
The new vertical maps are \(f_{ik}:X_i\to X_k\), the ambient
projections are smooth separated and the maps of opens restrict
the quasi-smooth arrows of \(\sigma\). Denote the result by
\(Q^k\). Restriction to nonempty indices gives the diagram
defining \(e(rR)\), since all chains there are closed.
On the empty row every ambient is \(X_k\) and the slice at
\((\varnothing,i)\) is the given tail \(X_i\to\cdots\to X_k\).
Thus the empty row is the entire lift of \(R\) transported to
\(X_k\). The arrows into that row give a map of diagrams on \([k]\)
\begin{equation}\label{eq:emptyrow}
 D^k(P)=\colim_{I\ne\varnothing} Q^k_{I,\bullet}
 \longrightarrow Q^k_{\varnothing,\bullet}
 \simeq\big((f_{ik})_\act E_{X_i}\big)_{i\le k}.
\end{equation}

\emph{The vertex identification.}
At \(i=k\), fix a nonempty \(I\) and write
\(B_J=X_k\times_{X_n}M_{J,k}\). The slice starting at \((I,k)\)
is precisely the diagram
\[
   \big(U_{J,k}\times_{B_J} B_I\big)_{\varnothing\ne J\subseteq I}
                        \longrightarrow B_I .
\]
Its last term, at \(J=\varnothing\), is \(X_k\times_{X_k}B_I\).
It thus coincides with the augmented slice used in open descent.
Transport of the last term uses the identity \emph{functor}.
The empty index supplies the terminal vertex itself.
We append no further copy of \(B_I\), so no degeneracy
axiom on \(R\) enters. These equalities
of cones commute with restriction of slices. Under transport to
\(X_k\) the arrows to the empty index use the counit for
\(B_I\to X_k\), exactly as for the augmentation in
Lemma~\ref{lem:chartdiagram}. Thus \eqref{eq:emptyrow} at \(k\)
is the prescribed last augmentation, including its homotopies.
It is an equivalence by open descent.

\emph{All faces.}
For \(k\le l\) the graphs over \(X_k\) of the first \(k+1\)
rows at \(l\) recover the rows at \(k\), including \(f_{ik}\)
at the empty index. Hence \eqref{eq:prefix} holds on the whole
diagram before the colimit. On the empty row it is composition
of the transports of \(R\). Iteration of \eqref{eq:graphdiag}
gives this assertion for every string of prefixes. By
\eqref{eq:sections}, \eqref{eq:emptyrow} is a map of sections.
The calculation at each last vertex makes it an equivalence
with the specified vertex identifications.

For an injection \(\delta:[m]\hookrightarrow[n]\) and a
cartesian change \(v_j:Y_j\to X_{\delta j}\), the two identities
preceding \eqref{eq:allfaces} still hold. At the empty index
they are
\[
 Y_i\simeq Y_k\times_{X_{\delta k}}X_{\delta i},
 \qquad Y_k\simeq Y_k\times_{X_{\delta k}}X_{\delta k}
                       \qquad(i\le k).
\]
Initial and inner omissions select rows and composites.
A terminal omission takes the graph over \(X_{\delta m}\)
before base change. This preserves the vertex cone above
and commutes with every prefix comparison by proper base
change. Inclusions of lists preserve the empty subset and
its incoming arrows. For any string of these operations
the comparisons are consequently induced by the same iterated
pullbacks \eqref{eq:facecharts} on the full diagram, followed
by functoriality of the colimit over nonempty subsets.

Descending \eqref{eq:emptyrow} along \(B\mathcal R\to *\)
gives \(er\simeq\id\). For a closed system use the natural
one-label presentation \(U_i=X_i,\ M_i=X_n\) on closed flags.
All arrows used in the enlarged slices are then closed, so
the very same comparison gives \(re\simeq\id\) using only
the given closed system. This also proves that \(e\) lands
in the indicated components. Both homotopies are natural in
the input system.
\end{proof}

\subsection*{The filtered lift and its uniqueness}

Fix \(p\), and work in the completed categories just described.
Put \(F_Z^a=\Fil^a\TC_p\) on smooth \(Z\)-schemes and write
\(D_Z=\tc_{p,Z}\), \(P_Z=C_{p,Z}\). By
\cite[Th.~1.12 and \S7.4]{BMS}, \cite[Prop.~5.37]{TangSyn}
the filtration is exhaustive and constant in indices \(a\le0\).
Its graded pieces are the syntomic complexes in the theorem.
The stages on animated rings preserve sifted colimits in
\(p\)-complete spectra. In particular their reductions modulo
\(p^r\) preserve sifted colimits in ordinary spectra, because
completion does not change these reductions.

By \cite[Constr.~6.5, Remark~6.6 and Prop.~6.7]{AHI} the
filtered ring \(F_Z\) gives the commutative motivic algebra
\(D_Z\), with a filtered algebra of invertible \(D_Z\)-modules
\[
       L_{Z,a}=D_Z\tw a,\qquad
       L_{Z,a+1}\xrightarrow{\beta}L_{Z,a},\qquad
       L_{Z,a}\otimes_{D_Z}L_{Z,b}\simeq L_{Z,a+b}.
\]
Here invertibility refers to the individual modules.
The zeroth \(T\)-level of this diagram is \(F_Z\).
The filtered algebra structure uses the shifted filtration
of \cite[Remark~6.6]{AHI}, including its permutation coherences.
Periodization \(D_Z[\beta^{-1}]\simeq P_Z\) comes from the
constant filtration on \(\TC_p\). Its structure map is
multiplication by \(\tr_c(1-[\cO(-1)])\) on \(\PP^1\).
Consequently it is the periodic presentation used above and
the periods coherently identify all the \(P_Z\tw a\) with \(P_Z\).
Applying Lemma~\ref{lem:polynomial} to the levels \(F_Z^j/p^r\)
gives
\begin{equation}\label{eq:tcbchange}
       (v^*D_Z)/p^r\simeq D_{Z'}/p^r
       \quad\text{and hence}\quad
       (v^*D_Z)^\wedge_p\simeq D_{Z'} .
\end{equation}
The comparisons come from the filtered algebra maps on tests.
In particular \(D\to P\) is a map of absolute algebras in the
completed categories.

\point{Filtered linearity}
Use decreasing diagrams indexed by \(\Z^{\rm op}\) with Day
convolution for addition. Thus \(F_Y\)-linearity includes the
action of every filtration degree. Write \(N\{b\}^a=N^{a+b}\).
On smooth \(Y\)-tests the transport for \(f:X\to Y\) sends
\(N\) to \(f_*(N\{d_f\})\), with scalars restricted along
\(F_Y\to f_*F_X\). Here \(f_*N(U)=N(X_U)\). A locally constant
shift is taken on the open and closed rank loci before direct
image. For example the two shifts in a composite add by moving
a shift on the intermediate scheme to its pullback on the source.

\Needspace{12\baselineskip}
\begin{lemma}[Filtered modules on smooth tests]\label{lem:filmod}
For proper \(f:X\to Y\) and any integer \(d\) there is a natural
equivalence of mapping spaces
\begin{equation}\label{eq:filmodules}
 \Map_{F_Y}\big(f_*(F_X\{d\}),F_Y\big)
      \simeq
 \Map_{D_Y}\big(f_*(D_X\tw d),D_Y\big).
\end{equation}
It identifies systems for the transports just defined with
systems for \(N\mapsto f_*(L_{X,d_f}\otimes_{D_X}N)\), compatibly
with forgetting the filtration and periodizing.
\end{lemma}
\begin{proof}
\emph{The adjunction and its unit.}
Suppress the base and let \(\mathcal B\) be the Nisnevich
sheaves of \(p\)-complete spectra on smooth tests. For a filtered
\(F\)-module \(N\) take the lax symmetric \(T\)-spectrum with
level \(N^{|I|}\) at a finite set \(I\), using the action of
\(z:T\to F^1\) from \(\cO(1)\). Write \(A(N)\) for its motivic
localization and stabilization. This is a \(D\)-module by the
lax symmetric monoidal construction of \cite[Constr.~6.5]{AHI}
and symmetric monoidal localization
\cite[1.3.4, 1.3.9--1.3.10]{AI}. If \(N\) satisfies the projective
bundle formula in all degrees, the input is already strict and
satisfies elementary blowup excision by \cite[Constr.~6.5]{AHI}.

The functor \(A\) preserves colimits, since colimits of modules
before localization are computed on the underlying levels.
Let \(R\) be its right adjoint, which exists by presentability.
We compute the unit of this adjunction. For \(a\in\Z\) the
left adjoint of evaluation in degree \(a\) is
\[
 G_a(V)=F\{-a\}\otimes V,\qquad
 A(G_a(V))\simeq L_{-a}\otimes\Sigma_T^\infty V
                \qquad(V\in\mathcal B).
\]
Indeed the free filtered generator has \(V\) in degrees
\(\le a\) and zero above, so the first tensor with \(V\) is
levelwise. The second formula follows by tensoring the lax
spectrum of \(F\{-a\}\) with the free spectrum on \(V\) in
level zero and localizing. Thus, writing \(\omega\) for zeroth
level, adjunction and duality give
\[
 \Map_{\mathcal B}(V,R(M)^a)
 \simeq \Map_D(L_{-a}\otimes\Sigma_T^\infty V,M)
 \simeq \Map_{\mathcal B}(V,\omega(L_a\otimes_D M)).
\]

To compute the unit we need the natural map of shifted modules
\begin{equation}\label{eq:shiftlinear}
       L_b\otimes_D A(N)\longrightarrow A(N\{b\}).
\end{equation}
It is induced by multiplication and is an equivalence. Indeed
the \(G_a(V)\) generate by Yoneda and free module resolutions,
and both sides preserve colimits. On these generators
the map is \(L_b\otimes_D L_{-a}\to L_{b-a}\) tensored with
\(\Sigma_T^\infty V\). For \(b=1\) precomposition with
\(T\otimes D\to L_1\) induced by \(z\) gives the structure
equivalence \(T\otimes L_{-a}\simeq L_{1-a}\) of the strict
spectrum \cite[1.3.7--1.3.8 and Lemma~1.3.13]{AI}. Taking
\(a=0\) shows that \(T\otimes D\to L_1\) is invertible.
This proves the claim for \(b=1\) and all \(a\). In particular
\(L_1\otimes_D L_{-1}\simeq D\), so associativity gives all
integers.
The pairings are defined on the entire shifted action diagram
of \cite[Remark~6.6]{AHI}, so they include the transitions
and the comparisons for successive shifts.

Under these identifications the unit in degree \(a\) is
\begin{equation}\label{eq:unitfil}
 N^a\longrightarrow\omega A(N\{a\})
       \simeq\omega(L_a\otimes_D A(N))\simeq R(A(N))^a ,
\end{equation}
with first arrow the localization unit at level zero.
Indeed, by the defining adjunction this component corresponds
to \(A\) applied to \(G_a(N^a)\to N\). Tensoring by \(L_a\)
and using \eqref{eq:shiftlinear} gives \(A\) applied to
\(G_0(N^a)\to N\{a\}\). On the free level-zero generator the
latter map is the identity of \(N^a\) before localization.
This proves \eqref{eq:unitfil} for the actual unit in filtered
modules. When the projective bundle formula holds in every
degree, each shift is already local and strict. The unit is
then an equivalence degreewise, proving full faithfulness on
this full subcategory.

\emph{Passage to flags.}
For any \(v:Z'\to Z\), evaluation on base-changed tests
preserves the projective bundle formula. On these modules
\(A_Z(v_*N)\simeq v_*A_{Z'}(N)\), since restriction computes
direct image on every strict level by smooth adjunction.
The action and bonding maps are the original ones on the
base-changed tests, with scalars restricted along \(F_Z\to
v_*F_{Z'}\). Taking \(v=f\) gives \eqref{eq:filmodules}. More generally a
cartesian comparison on tests belongs to the space
\[
 \Map_{F_Z}(N,v_*N')\simeq
 \Map_{D_Z}(A_Z(N),v_*A_{Z'}(N')) .
\]
Here \(N,N'\) satisfy the projective bundle formula, and
\(v_*\) includes restriction of scalars. For the entries below,
the canonical map on the left pulls sections on \(U\) back to
\(U\times_Z Z'\). Its motivic adjoint is proper base change
with \eqref{eq:tcbchange}, since the mate defining proper
base change uses precisely this restriction. Thus one can fix
the cartesian comparisons on both sides and take fibers.

More explicitly, the diagram of a flag at its \(k\)-th vertex
has entries
\[
       (f_{ik})_*(F_{X_i}\{d_{ik}\}),\qquad
                   d_{ik}=\rk T_{f_{ik}},\quad i\le k .
\]
Each satisfies the projective bundle formula. The functor \(A\)
is fully faithful on the whole diagram category with these
entries, and the same holds for the constant filtration.
Omitting an interior vertex uses
\(d_{il}=d_{ij}+f_{ij}^*d_{jl}\) and the shifted action
\eqref{eq:shiftlinear}. The last face uses the prefix comparison
by direct image, and the first face restricts the rows.
For a string of changes the identifications use the same
evaluation on iterated fiber products and the same multiplication
of the \(L\)'s. Thus \eqref{eq:sections} identifies the lift
spaces with their face and base-change maps, and taking limits
identifies the systems.

Finally, making a filtration constant is the colimit of
\(N\to N\{-1\}\to N\{-2\}\to\cdots\). By \eqref{eq:shiftlinear}
its image is \(P\otimes_D A(N)\). On the displayed entries
the colimit is already stationary in each fixed degree.
The equivalence with scalar extension is the natural one from
\(P\otimes_D A(N)\) to the image of the constant filtration,
since the map on every shift comes from its transition to the
colimit.
Constant diagrams are fully faithful and symmetric monoidal for
Day convolution, since the pairs \(i+j\ge a\) form a nonempty
cofiltered poset in reverse order. Thus the comparison also
identifies the underlying ordinary linear systems.
\end{proof}

\Needspace{12\baselineskip}
\point{A coherent Thom identification}
Over \(P\) extend the multiplicative Thom trivialization \(u\)
constructed from \eqref{eq:korientation} in Section~\ref{sec:lift}
along \(\kk\to P\), with the periods just specified. For any perfect
\(W\) of rank \(r\) on \(Z\), extension of scalars gives an
equivalence of spaces
\begin{equation}\label{eq:equalrank}
 \Map_{D_Z}(\Th(W)\otimes D_Z,L_{Z,r})
    \xrightarrow{\ \sim\ }
 \Map_{P_Z}(\Th(W)\otimes P_Z,P_Z\tw r).
\end{equation}
In fact locally \(\Th(W)\simeq T^r\), by a bounded free
presentation and Thom additivity. The displayed map then
becomes \(\Omega^\infty F^0(Z)\to\Omega^\infty\TC_p(Z)\).
This is an equivalence and detects units. Zariski descent
proves the assertion globally, also for the subspaces of
equivalences.

It follows that the periodic Thom identification has a unique
coherent multiplicative lift
\[
           \Th(W)\otimes D_Z\simeq L_{Z,r}.
\]
More explicitly, grade the groupoid of invertible modules by
integers, in degree \(r\) retaining modules locally equivalent to
\(L_{Z,r}\) and only equivalences within that degree. Extension to
\(P\) is fully faithful on these groupoids by the same local
calculation for any two such modules. It respects tensor products
and pullbacks. View the two symmetric monoidal families
\(W\mapsto\Th(W)\otimes D\) and \(W\mapsto L_{\rk W}\)
as maps of commutative monoids in spaces over the rank.
At each finite pointed set the comparison on identifications
is fully faithful by taking products. Taking the limit over
these sets and bases lifts the periodic path with all its
compatibilities. In particular the resulting path respects the additivity
simplices of the cotangent filtrations. It identifies the
displayed transports with the Thom-twisted transports on
\(D\)-modules, compatibly on all faces.

The ordinary orientation of this lift is
\(c(L)=-c_0(L^\vee)\), where \(c_0\) of
\cite[before Prop.~6.7]{AHI} lifts \(\tr_c(1-[L^\vee])\)
to filtration one. Indeed \(c\) lifts \(\tr_c([L]-1)\) and
has the same restriction as \(c_0\) on \(\PP^1\), by the
square-zero relation and the linear term of formal inversion.
Its Thom classes periodize to those used above by
\cite[Th.~7.5]{CF}. Hence \eqref{eq:equalrank} identifies the
individual classes. Full faithfulness supplies the coherences.

\begin{proof}[Proof of Theorem~\ref{thm:TC}, second assertion]
By Lemma~\ref{lem:filmod} and the coherent Thom identification,
forgetting the filtration is identified with extension along
\(D\to P\) on Thom-twisted systems. Indeed an edge
\(f_*(D_X\tw d)\to D_Y\) gives \eqref{eq:filteredTC} by tensoring
with \(L_{Y,a-d}\) and taking sections. The multiplication on
the shifted diagram gives the transitions as well as the
projection formula. In degrees \(a\le\min(0,d)\) both stages
are already the underlying spectra.

\emph{Existence and comparison.}
Extend the sphere system of Proposition~\ref{prop:tower} to
\(D\). Its periodization is the sphere system extended to \(P\).
The proof of Theorem~\ref{thm:integral} identifies the latter
with the twisted categorical system. More precisely, the path
on closed flags in that proof lifts by
Lemma~\ref{lem:restricttc} for \(\kk\), since both systems
satisfy the section condition by Lemma~\ref{lem:section} and
the closed comparison. Extend the path to \(P\) and use the
comparison of systems following the first assertion. This
provides the required identification on the entire proper system.

\emph{Uniqueness.}
Consider the square of spaces
\[
\begin{tikzcd}[column sep=4em,row sep=1.8em]
 (\Sys_D^{\rm pr})^+ \arrow[r]\arrow[d,"\sim"']&
 (\Sys_P^{\rm pr})^+\arrow[d,"\sim"]\\
 (\Sys_D^{\rm cl})^+\arrow[r]&(\Sys_P^{\rm cl})^+ .
\end{tikzcd}
\]
It commutes by restriction of scalar extension on the transport
diagrams. The vertical arrows are equivalences by
Lemma~\ref{lem:restricttc}. For the bottom arrow, on every
closed flag length \(n\) the map of families of long edges is
\begin{equation}\label{eq:tclong}
\begin{tikzcd}[column sep=3.5em]
 \cC_D(n) \arrow[r]&\cC_P(n)\\
 \cB_D(n) \arrow[u,"\sim"]\arrow[r,"\sim"']&
 \cB_P(n) \arrow[u,"\sim"'] .
\end{tikzcd}
\end{equation}
Indeed Lemma~\ref{lem:divide} applies in the completed categories
by the same coordinate charts and smooth adjunction. Its vertical
maps use one sphere trace, so the square is natural in coefficients.
The lower arrow is an equivalence even before taking the limit
over flags, since \(F^0(Z)=\TC_p(Z)\) on every last term \(Z\).

To pass to systems apply \eqref{eq:blocks} to scalar extension.
At each marked ordinal its map is a product of the upper arrows
of \eqref{eq:tclong}, one for each consecutive block. It is
a map of the right Kan extension diagrams because scalar extension
commutes with the transports by proper projection, compatibly with
composition. Thus one takes the limit of an objectwise equivalence.
This argument only uses division by the trace separately for
each \(n\). No compatibility of chosen inverses with the face
maps is needed.

Finally the section condition is reflected as well as preserved.
For a closed section \(s\) of \(q\), the geometric equivalence
\eqref{eq:b} identifies the adjunct of any candidate with an
endomorphism of the unit module on the base of \(q\).
The comparison on these endomorphisms is the filtration-zero
equivalence of rings, so it detects units. The bottom and hence
the top map of the first square are equivalences. Every lift of
the categorical system lies in the indicated components. The
space of enhancements is therefore the homotopy fiber of the
top equivalence over the specified periodic system, which is
contractible.

\emph{Graded pieces.}
Taking the cofiber from index \(a+1\) to \(a\) is extension to
\(D/\beta\) by \cite[Constr.~6.5 and Remark~6.6]{AHI}.
Proper direct image is exact, so the same operation on the
transfer gives the stated syntomic integration. In filtration
one the two coordinates satisfy
\[
        c_0(L)-c(L)=c_0(L)+c_0(L^\vee)
                     =\beta\,c_0(L)c_0(L^\vee).
\]
Indeed after forgetting the filtration this is the trace of
\((1-u^{-1})+(1-u)=(1-u^{-1})(1-u)\) for \(u=[L]\).
The equality lifts because the weight-zero quotient is
\'etale \(\Z_p\) on the \(p\)-completion and hence has vanishing
\(\pi_1\) of sections, also on the universal line stack by limits
\cite[before Prop.~6.7]{AHI}. Thus the two induced orientations
on the graded agree. After periodization the geometric Euler
coordinates for \(c_0,c\) have ratio \(\tr_c([L])\).
By Theorem~\ref{thm:change} this gives
\[
       G_f^{c_0}(u)=G_f^c\big(\tr_c([\det L_f])u\big)
\]
on periodic coefficients. The determinant calculation is the
rank-zero calculation of Corollary~\ref{cor:dual} applied before
the trace.
\end{proof}

For closed immersions the natural lift takes values in sections
with support by restriction to the open complement, where the
source is zero. Its periodic identification has the same support
by the cartesian comparison with the empty source. To apply
\cite[Th.~5.38]{TangSyn}, first take the supported maps on
affine regular pairs. For a regular immersion of stacks in
Tang's sense, pull it back to each affine point of the ambient
and take the limit as in \cite[Remark~3.4]{TangSyn}.
These affine pullbacks are regular pairs. Their sources present
the closed stack by universality of colimits, and the same is
true for the complements. Taking the support fiber commutes
with these limits. This extends the affine comparison with
the underlying transfer to the family in Tang's theorem.
By his uniqueness our lift on these immersions agrees with
his, and there the graded map is his syntomic Gysin map.
His result does not require our linearity
hypothesis for that class of immersions. The filtered cyclotomic
trace from \(\mathrm{kgl}\) of \cite[Prop.~6.12 and Cor.~6.13]{AHI}
is a separate comparison and is not used here.

\Needspace{18\baselineskip}
\point{The projective line in every filtration degree}
Let \(\pi:\PP^1_Y\to Y\) and \(z=c_0(\cO(1))\) in filtration one.
Write \(\iota_a:\Fil^a\TC_p(Y)\to\Fil^{a-1}\TC_p(Y)\) for the
transition. With the projective bundle decomposition of
\cite[Prop.~6.7]{AHI} the map in \eqref{eq:filteredTC} is
\[
 \Fil^a\TC_p(Y)\oplus\Fil^{a-1}\TC_p(Y)
       \longrightarrow\Fil^{a-1}\TC_p(Y),\qquad
 (u,v)\longmapsto\iota_a(u)+v .
\]
Indeed the two summands map to \(\pi^*u+z\,\pi^*v\).
The images of \(1\) in filtration zero and of \(z\) in filtration
one land in filtrations \(-1\) and zero, respectively. Both
target stages are the full \(\TC_p(Y)\), so we may compute these
images by the categorical transfer. Both are \(1\), since
\(\RR\pi_*\cO=\cO_Y\) and \(\RR\pi_*\cO(-1)=0\).
The filtered projection formula now gives the stated map.
It holds as a map of spectra because the construction tensors
one \(D\)-linear map with all the twists of \(D\).
On associated graded the first summand vanishes and the second
maps by the identity. This also checks the choice of orientation.
Keeping \(c_0\) would give \(-1\) for the periodic integral of
\(1\), since \(\det L_\pi=\cO(-2)\) and
\(\RR\pi_*\cO(-2)=\cO_Y[-1]\).

\Needspace{31\baselineskip}
\subsection*{The space of lifts for one morphism}

Fix a proper quasi-smooth \(f:X\to Y\) of virtual dimension
\(d\). Consider the forgetful map
\[
 \Map_{F_Y}\big(f_*(F_X\{d\}),F_Y\big)
       \longrightarrow \Map_{\TC_p|_Y}\big(f_*(\TC_p|_X),\TC_p|_Y\big).
\]
Both sides use modules on smooth tests. Here \(\TC_p|_Z\)
denotes the sheaf \(U\mapsto\TC_p(U)\) over \(Z\).
Let \(\mathcal E_f\) be the homotopy fiber over the
\(p\)-completion of \(C_f\). A point includes the identification
after forgetting the filtration. No compositions with other
transfers are specified. Write \(F^a(W)=\Fil^a\TC_p(W)\) and
\(M_f(E)=\operatorname{map}_{\MS(Y)}(f_*\Th(T_f),E)\), where
\(\operatorname{map}\) denotes the mapping spectrum.

\begin{proposition}[A single proper quasi-smooth morphism]\label{prop:tcsingle}
Put \(Q_Y=\operatorname{cofib}(D_Y\to P_Y)\).
With the lift of Theorem~\ref{thm:TC} as origin there is an equivalence
\begin{equation}\label{eq:singlefiber}
 \mathcal E_f\simeq\Omega^\infty\Omega\,
      \operatorname{map}_{\MS(Y)}(f_*\Th(T_f),Q_Y).
\end{equation}
In particular, \(\mathcal E_f\) is contractible if, locally
on \(Y\), both \(X\) and \(Y\) are smooth over a common base
and \(f\) is a map over that base. In general there are
projective quasi-smooth examples in every virtual dimension
for which \(\pi_0\mathcal E_f\) contains \(\Z_p\) as a direct
summand.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:filmod} and the lifted Thom identification,
the forgetful map is \(\Omega^\infty\) of
\(M_f(D_Y)\to M_f(P_Y)\). Indeed for \(E=D,P\), proper projection
identifies \(f_*(\Th(T_f)\otimes E_X)\) with the free
\(E_Y\)-module on this source in the completed category.
Mapping into complete coefficients lets us use the original
source in \(\MS(Y)\). The comparison also holds on mapping
spectra, by applying the same argument to all suspensions.
Translation by the chosen lift identifies the desired fiber
with the fiber at zero. The latter is
\(\Omega^\infty\Omega M_f(Q_Y)\) by exactness and preservation
of limits by \(\Omega^\infty\). Thus uniqueness is equivalent to
vanishing of the strictly positive homotopy groups of the
mapping spectrum on the right.

\emph{Smooth source and target over a common base.}
The spectrum \(M_f(Q_Y)\) satisfies descent on \(Y\) by
proper base change and descent in \(\MS\). The hypothesis
persists on intersections of the chosen opens. We can therefore
work with \(g:Y\to B\) and \(h=gf:X\to B\) smooth. Smooth purity
and proper comparison \cite[Cor.~4.30 and Prop.~4.32]{Zhang}
give
\[
 \begin{aligned}
 g_\sh f_*\Th(T_f)
  &\simeq g_!\big(\Th(T_g)\otimes f_!\Th(T_f)\big)\\
  &\simeq h_!\Th(f^*T_g+T_f)
   \simeq h_!\Th(T_h)\simeq h_\sh\one_X .
 \end{aligned}
\]
Here \(\Th(T_g)\) corresponds to the cotangent twist in
the quotient convention. In particular \(f\) itself need
not be smooth. By absoluteness in the completed categories
and smooth adjunction twice, the coefficient comparison becomes
\[
 \operatorname{map}_{\MS(X)}(\one_X,D_X)
 \longrightarrow\operatorname{map}_{\MS(X)}(\one_X,P_X),
 \qquad F_X^0(X)\xrightarrow{\sim}\TC_p(X).
\]
The calculation with smooth left adjoints passes to completion
since they preserve equivalences modulo \(p\). This proves
contractibility, for instance for any proper map between smooth
schemes over a field.

\emph{A free summand over any base.}
For any qcqs \(Y\) and \(c\ge1\), take both maps to
\(\A^c_Y\) to be the zero section. Put
\[
 Z=Y\times_{\A^c_Y}Y,\qquad i:Z\to Y,\qquad
 f:\PP^m_Z\xrightarrow{\pi} Z\xrightarrow{i}Y
                         \quad(m\ge0).
\]
The projection \(i\) is a quasi-smooth closed immersion of
virtual codimension \(c\), with diagonal section \(s:Y\to Z\).
The map \(f\) is projective, since \(\PP^m_Z\) is closed
in \(\PP^m_Y\), and has virtual dimension \(d=m-c\).

The projective bundle formula \cite[Prop.~6.7]{AHI}
applied on each smooth test gives
a decomposition of filtered \(F_Y\)-modules
\[
     f_*(F_{\PP^m_Z}\{m-c\})
        \simeq\bigoplus_{j=0}^m i_*(F_Z\{m-c-j\}).
\]
The inclusions multiply by \(c_0(\cO(1))^j\) after pullback,
so this is compatible with the filtered action and with
forgetting the filtration. For the last summand we have a splitting
\[
 F_Y\{-c\}\xrightarrow{i^*} i_*(F_Z\{-c\})
                  \xrightarrow{s^*}F_Y\{-c\}
\]
by pullback on tests, since \(is=\id_Y\). No transfer for
\(s\) enters. Applying \(\operatorname{map}_{F_Y}(-,F_Y)\)
shows that the forgetful map on mapping spectra has the direct summand
\begin{equation}\label{eq:freeretract}
 \operatorname{map}_{F_Y}(F_Y\{-c\},F_Y)
   \simeq F^c(Y)\longrightarrow F^0(Y)=\TC_p(Y).
\end{equation}
Indeed \(F_Y\{-c\}\) is free on the unit in degree \(c\).
By filtered Yoneda one evaluates at the terminal test \(Y\)
in this degree. After forgetting, one evaluates the underlying
free module in \(F^0(Y)\). The arrow carries a generator's
image to its image in the colimit of the filtration, hence
is precisely the transition to degree zero. Both the inclusion
and the retraction commute with this arrow.

\emph{An ambiguity in the identifying homotopy.}
Now let \(Y=\Spec\mathbb F_p[t,t^{-1}]\) and \(c\ge2\).
For this smooth curve, \cite[Th.~1.12(5), Prop.~8.4 and
Cor.~8.21]{BMS} gives
\[
             \gr^j F_Y(Y)\simeq
             \RR\Gamma_{\mathrm{pro\acute et}}(Y,W\Omega^j_{Y,\log})[j]
                        \qquad(j\ge0).
\]
The terms for \(j>1\) vanish by \cite[I, Prop.~3.7(a)]{Ill},
so \(F^c(Y)=0\) by completeness. Weight zero has vanishing
\(\pi_2\) and \(\pi_1\), hence \(\pi_1\TC_p(Y)\) is
\(\pi_1\gr^1 F(Y)\). In weight one, the Kummer description
\cite[Remark~8.22]{BMS} gives
\[
 \begin{aligned}
 \pi_1\TC_p(Y)
   &\simeq H^0(Y,W\Omega^1_{Y,\log})
       \simeq\lim_r H^1_{\rm fppf}(Y,\mu_{p^r})\\
   &\simeq\lim_r \mathbb F_p[t,t^{-1}]^\times/
                         (\mathbb F_p[t,t^{-1}]^\times)^{p^r}
       \simeq\Z_p .
 \end{aligned}
\]
The second identification uses the inverse limit of the
degree-zero sections of the finite logarithmic Witt sheaves.
The last two use \(\operatorname{Pic}(Y)=0\) and the exponent
of \(t\), respectively, with transition given by reduction.
After translation, the retract therefore contributes
\(\Omega^\infty\Omega\TC_p(Y)\) to \(\mathcal E_f\).
Taking \(c\ge\max(2,-d)\) and \(m=d+c\) realizes any \(d\).
\end{proof}

\point{What the counterexample detects}
If one retains only the homotopy class of the filtered map,
the possible differences form the group
\[
 \ker\big(\pi_0 M_f(D_Y)\to\pi_0 M_f(P_Y)\big)
    \simeq \operatorname{coker}\big(\pi_1 M_f(P_Y)
                         \to\pi_1 M_f(Q_Y)\big).
\]
This follows from the cofiber sequence defining \(Q_Y\).
The summand \(\Z_p\) above comes entirely from \(\pi_1 M_f(P_Y)\).
It varies the identification of one filtered map with its
underlying transfer and contributes zero to this cokernel.
Proposition~\ref{prop:tcstrong} below gives a nonzero cokernel
by changing the base of the self-intersection.

The same ambiguity persists if one specifies compatible lifts
on the pullbacks of this fixed \(f\) indexed by \(Y'\to Y\).
Indeed Lemma~\ref{lem:filmod} identifies their transition maps
with motivic pullback, and \((\mathrm{Sch}_{/Y})^{\rm op}\)
has initial object \(\id_Y\). The limit of these lift spaces
is therefore \(\mathcal E_f\) itself. Theorem~\ref{thm:TC}
requires a system on all flags, including composition data.

\Needspace{14\baselineskip}
\begin{proposition}[Distinct filtered homotopy classes]\label{prop:tcstrong}
For every prime \(p\) there is a quasi-smooth closed immersion
of virtual codimension three whose categorical transfer on
\(\TC_p\) admits at least \(p\) pairwise nonhomotopic filtered
linear lifts on smooth tests. There are projective examples
in every virtual dimension.
\end{proposition}
\begin{proof}
Write \(F^j(W)=\Fil^j\TC_p(W)\). The free summand of
\eqref{eq:freeretract} for \(c=3,\ m=0\) reduces the problem
to finding a qcqs scheme \(Y\) with an element of order \(p\) in
\begin{equation}\label{eq:kerfil}
             \ker\big(\pi_0F^3(Y)\to\pi_0F^0(Y)\big).
\end{equation}
We first construct such an element on cochains. We then realize
the entire filtered cochain spectrum as a retract of \(F^\bullet(Y)\).

\emph{The coefficients.}
Let \(A=\mathcal O_{\mathbb C_p}\) be the valuation ring of the
completed algebraic closure of \(\Q_p\), and set
\(E^\bullet=F^\bullet(\Spec A)\). There are equivalences
\[
 E^0\simeq ku^\wedge_p,\qquad E^j\simeq\tau_{\ge 2j}E^0
                           \quad(j\ge0),
\]
where \(ku\) denotes connective complex topological \(K\)-theory.
For the first, use the equivalences of spectra in
\cite[Th.~1.3.6, Lemma~1.3.7 and proof of Cor.~1.3.8]{HN}.
Since \(A\) is perfectoid, \(\gr^j E\) is the Postnikov
interval \(\tau_{[2j-1,2j]}\TC_p(A)\)
by \cite[Th.~1.12 and \S7.4]{BMS}. Odd groups vanish.
Consequently \(E^0/E^j\) is \((2j-2)\)-truncated for \(j>0\)
and \(E^j=\lim_{r>j}E^j/E^r\) is \(2j\)-connective by
completeness and eventual constancy in each homotopy degree.
This identifies the filtration maps with the connective cover maps.
Fix a generator to identify \(\gr^2 E\simeq\Sigma^4\mathrm H\Z_p\).

\emph{An obstruction at every prime.}
Take a finite triangulation \(K\) of \(L\times L\), where
\(L=S^{2p+1}/(\Z/p)\) is the lens space for the scalar action
by \(p\)-th roots of unity on the unit sphere in \(\mathbb C^{p+1}\).
Let \(\partial\) be the integral Bockstein for
\(0\to\Z_p\xrightarrow{p}\Z_p\to\mathbb F_p\to0\), and write
\(B\) for its reduction modulo \(p\). For the degree-one
generators \(a,b\) modulo \(p\) from the two factors put
\[
 u=Ba,\quad v=Bb,\qquad x=\partial(ab)\in H^3(K;\Z_p),
              \qquad \bar x=ub-av .
\]
In each factor the powers of its degree-two generator through
exponent \(p\) are nonzero \cite[Examples 3.41 and 3E.2]{Hatcher}.
Put \(\mathcal P=P^1\) for odd \(p\) and
\(\mathcal P=\mathrm{Sq}^2\) for \(p=2\).
By instability and the Cartan formula \cite[\S4.L]{Hatcher},
\begin{equation}\label{eq:powerobstruction}
    \mathcal P(\bar x)=u^p b-a v^p,\qquad
    B\mathcal P(\bar x)=u^p v-u v^p\ne0 .
\end{equation}
Indeed \(\mathcal P\) kills \(a,b\) and sends \(u,v\) to
their \(p\)-th powers. At two the extra Cartan terms vanish
since \(\mathrm{Sq}^1=B\) kills \(u,v\). The last two
monomials are nonzero in distinct K\"unneth summands.

Write \(C^*(K,V)=\operatorname{map}_{\Sp}(\Sigma^\infty_+|K|,V)\).
Every class in the image of
\begin{equation}\label{eq:edgeku}
 \pi_1 C^*(K,E^2)\longrightarrow
 \pi_1 C^*(K,\gr^2 E)=H^3(K;\Z_p)
\end{equation}
has reduction killed by \(B\mathcal P\).
To prove this first precompose with the map from cochains
in \(\tau_{\ge4}ku\). An integral source class is represented
by a map from \(|K|\) to
\[
             \Omega^\infty\Sigma^{-1}\tau_{\ge4}ku\simeq SU .
\]
Indeed \(\Omega^\infty\Sigma^{-1}ku\simeq U\) by Bott
periodicity, and the determinant fiber gives its \(2\)-connected
cover. Reduction of \eqref{eq:edgeku} on these classes thus
pulls back a class of \(H^3(SU;\mathbb F_p)\).
The Bockstein \(B\) vanishes on \emph{all} classes of \(SU\),
including the result of applying \(\mathcal P\). The integral
cohomology of \(SU(n)\) is exterior on generators of degrees
\(3,5,\ldots,2n-1\) and stabilizes in each degree
\cite[Cor.~4D.3(b) and its proof]{Hatcher}.

Finally, \(K\) is finite, so cochains commute with completion,
and the integral homotopy groups are finitely generated by
cellular induction. The source of \eqref{eq:edgeku} is therefore
the ordinary \(p\)-adic completion of the integral source.
Every element agrees modulo \(p\) with an integral one.
This proves the vanishing for the whole image.

By \eqref{eq:powerobstruction}, \(x\) is outside this image.
Its boundary for \(E^3\to E^2\to\gr^2 E\) is a nonzero class
\(\delta x\in\pi_0C^*(K,E^3)\) killed by passage to \(E^2\),
hence also to \(E^0\). It has order \(p\) since \(px=0\).
This argument uses only the first projection of the connective
cover and requires no identification of a spectral sequence
differential.

\emph{Realizing cochains on a scheme.}
The next construction works for any nonempty finite simplicial
complex \(K\). Number its vertices from \(1\) to \(n\).
In \([0,1]^n\) the locus
\[
       \max_i t_i=1,\qquad \{i:t_i>0\}\in K
\]
is a union of closed cube faces. Division by \(\sum_i t_i\)
identifies it with \(|K|\), with inverse division by the maximum.
Write \(\Pi\) for the nonempty cube faces in this locus ordered
by inclusion. Its nerve is the barycentric subdivision of this
cubical complex, so \(\lim_\Pi E^\bullet\simeq C^*(K,E^\bullet)\).

Replace the entries \(0,1,[0,1]\) in a face \(\sigma\) by the
sections \(0,\infty\) and the whole \(\PP^1_A\), respectively.
Denote the product over \(A\) by \(B_\sigma\) and take for \(Y\)
their ordinary scheme-theoretic union in \((\PP^1_A)^n\).
This is a qcqs scheme. In describing the opens below we use
intersections of the underlying closed sets. For each point
\(y\in Y\) the smallest face \(w(y)\) containing it fixes
precisely the coordinates equal to \(0\) or \(\infty\).
For \(\rho\in\Pi\) put
\[
     U_\rho=\{y:\rho\le w(y)\},\qquad
     V_{\rho,\sigma}=U_\rho\times_Y B_\sigma\quad(\rho\le\sigma).
\]
The \(U_\rho\) are quasi-compact opens. In each fixed coordinate
of \(\rho\) exclude the opposite endpoint, and in each free
coordinate exclude both endpoints. They cover \(Y\), and
their nonempty intersections are the opens for the least
common containing faces. The \(V_{\rho,\sigma}\), \(\rho\le\sigma\),
give the induced cover of \(B_\sigma\) with the same property
since \(w(y)\le\sigma\) there.

Writing \(F=F^\bullet\) for the duration of the construction,
open descent gives
\begin{equation}\label{eq:openstar}
 F(Y)\simeq\lim_{\rho\in\Pi} F(U_\rho),\qquad
 F(B_\sigma)\simeq\lim_{\rho\le\sigma}F(V_{\rho,\sigma}).
\end{equation}
Indeed, order the opens by reverse face inclusion. On the basis
of nonempty opens the colimit of their representables is the
covering sieve. For each test open in the sieve, the members
containing it have their intersection as initial object.
Sheafification gives the represented union, so mapping into
\(F\) gives \eqref{eq:openstar}.

\emph{All face maps.}
Use the poset \(I\) of intervals with projections
\(r:I\to\Pi,\ t:I\to\Pi^{\rm op}\) to the first and second
endpoints. Its arrows are
\[
   (\rho,\sigma)\longrightarrow(\rho',\sigma')
           \quad\Longleftrightarrow\quad
            \rho\le\rho'\le\sigma'\le\sigma .
\]
There is an inclusion \(V_{\rho',\sigma'}\to V_{\rho,\sigma}\).
Shrinking the open and passing to the smaller closed face
commute because both orders restrict the same map into \(Y\).
More precisely all these opens of closed faces are the
pullbacks of the diagrams \(U_\rho\to Y\leftarrow B_\sigma\)
on \(I^{\rm op}\). Applying \(F\) gives the two restriction
maps to \(F(V)\) as natural transformations on the whole nerve.
Taking limits gives the commutative diagram
\begin{equation}\label{eq:cubical}
\begin{tikzcd}[column sep=4.3em,row sep=1.7em]
 \displaystyle\lim_{\Pi} E^\bullet
       \arrow[r]\arrow[d,"r^*"',"\sim"]&
 \displaystyle\lim_{\rho\in\Pi}F(U_\rho)\arrow[d]\\
 \displaystyle\lim_I E^\bullet \arrow[r]&
 \displaystyle\lim_{(\rho,\sigma)\in I}F(V_{\rho,\sigma})\\
 \displaystyle\lim_{\Pi^{\rm op}} E^\bullet
       \arrow[r]\arrow[u,"t^*","\sim"']&
 \displaystyle\lim_{\sigma\in\Pi^{\rm op}}F(B_\sigma)
       \arrow[u,"\sim"'] .
\end{tikzcd}
\end{equation}
The horizontal maps pull back constants.

Here is a direct check of the three equivalences. Right Kan
extension along either projection is computed on its fibers.
For \(t\) at \(\sigma\), the inclusion of the fiber into
\((\sigma\downarrow t)\) has right adjoint
\((\rho,\tau)\mapsto(\rho,\sigma)\), since \(\tau\le\sigma\).
For \(r\) at \(\rho\) the corresponding right adjoint sends
\((\eta,\sigma)\) to \((\rho,\sigma)\) for \(\rho\le\eta\).
Thus both inclusions are initial. The fibers
\(\Pi_{\le\sigma}\) and \((\Pi_{\ge\rho})^{\rm op}\) have
terminal objects. This proves both assertions on constants.
For the lower right arrow, the map from \(F(B_\sigma)\) to
the right Kan extension along \(t\) is exactly the second
map in \eqref{eq:openstar}. Its transition to \(\tau\le\sigma\)
keeps \(\rho\le\tau\) and restricts to \(V_{\rho,\tau}\).
This proves the equivalence on limits using only open descent.

\emph{A retraction on the diagram of closed faces.}
For one coordinate the diagram on the opposite face poset is
\[
       E^\bullet \longleftarrow F(\PP^1_A)
                              \longrightarrow E^\bullet .
\]
In filtered \(E^\bullet\)-modules the projective bundle formula
\cite[Prop.~6.7]{AHI} identifies the middle term with
\(E^\bullet\oplus E^\bullet\{-1\}\) by the basis \(1,c_0(\cO(1))\).
The two restrictions are identity on constants and null on
the second summand, with nullhomotopies given by trivializations
of \(\cO(1)\) at the endpoints. Indeed a map from the shifted
free summand is specified by its generator in filtration one.
The two homotopies therefore identify this span, under the
constant span, with the span of two first projections.
There are no composable nonidentity arrows in this index.
Projection at the middle and identity at the ends split the
constant span as a diagram.

Take the external tensor product of these splittings over
\(E^\bullet\) in all \(n\) coordinates. For a product of
coordinate faces \(B_\sigma=\prod_{i,A} C_i\) the map
\[
             \bigotimes_{i,E^\bullet} F(C_i)\longrightarrow F(B_\sigma)
\]
is given by pullback along the projections and multiplication.
It is natural on the product of the opposite face posets and
is an equivalence by repeated projective bundle decomposition.
It identifies the tensor of the constant inclusions with pullback
from \(A\). Restricting this diagram to \(\Pi^{\rm op}\)
therefore gives a retraction compatible with simultaneous changes
of coordinates and every composite of face maps. No compatible
choice of a point of every \(B_\sigma\) is required.

After taking limits this splits the bottom arrow of
\eqref{eq:cubical}. To retract the top arrow, go down on the
right, invert the lower right equivalence, apply the bottom
retraction and return along the two equivalences on the left.
The two squares verify the retraction identity in filtered
spectra. By \eqref{eq:openstar} this proves
\[
        C^*(K,E^\bullet)\longrightarrow F^\bullet(Y)
                    \longrightarrow C^*(K,E^\bullet),
              \qquad \text{composite}\simeq\id .
\]

\emph{Distinct lifts.}
The image of \(\delta x\) now has order \(p\) in
\eqref{eq:kerfil}, since the retraction respects the transition
to degree zero. Via \eqref{eq:freeretract} it gives a filtered
linear map of order \(p\) in the kernel on homotopy classes.
Adding its \(p\) multiples to the lift in Theorem~\ref{thm:TC}
gives pairwise distinct classes with the same underlying
transfer. Each admits an identification with that transfer.

For \(c\ge3\) replace \(Y\) by \(\PP^{c-3}_Y\). In the
projective bundle decomposition the top summand of the
transition from degree \(c\) to degree zero is
\(F^3(Y)\to F^{3-c}(Y)=F^0(Y)\). Using this new base in
\eqref{eq:freeretract} with \(c\ge\max(3,-d)\) and \(m=d+c\)
gives the assertion in every virtual dimension.
\end{proof}

\Needspace{22\baselineskip}
\begin{remark}[The need to specify the lifting problem]\label{rem:tcbare}
Even for an identity map, the homotopy fiber of the forgetful
map for \emph{bare filtered spectra} need not be contractible.
Take \(Z=\PP^1_{\mathbb F_p}\), \(A=\TC_p(\mathbb F_p)\).
By \cite[Th.~1.12(5) and Cor.~8.21]{BMS}, the positive weights
on \(\mathbb F_p\) vanish and
\[
       A\simeq \RR\Gamma_{\mathrm{\acute et}}
                 (\mathbb F_p,\Z_p)
         \simeq \mathrm H\Z_p\oplus\Sigma^{-1}\mathrm H\Z_p .
\]
Indeed the positive logarithmic de Rham--Witt sheaves vanish
over perfect fields, and in weight zero the procyclic calculation
uses Frobenius minus one on the trivial module. Equivalently,
in the syntomic fiber formula on \(W(\mathbb F_p)=\Z_p\)
one has \(p^i\Z_p\to\Z_p\), \(p^ix\mapsto (1-p^i)x\).
Completeness gives \(F^1(\mathbb F_p)=0\).
Write \(A[j]_{\rm fil}\) for \(A\) in indices \(\le j\) with
identity transitions, zero above. The projective bundle formula
gives \(F^\bullet(Z)\simeq A[0]_{\rm fil}\oplus A[1]_{\rm fil}\).

Maps out of \(A[j]_{\rm fil}\) are maps from \(A\) to the
\(j\)-th stage by left Kan extension. Thus on endomorphism
spectra forgetting the filtration is inclusion of the triangular
matrices in all matrices, with missing entry from the second
summand to the first. Translating by the filtered identity,
the homotopy fiber on mapping spaces over the identity is
\(\Omega^\infty\Omega\operatorname{map}_{\Sp}(A,A)\).
Its components contain a copy of \(\Z_p\), using the summand
of maps \(\Sigma(\Sigma^{-1}\mathrm H\Z_p)\to\mathrm H\Z_p\).
The ambiguity here is in the identification with the underlying
map. The example does not produce different filtered homotopy
classes after forgetting that identification.
\end{remark}

\clearpage
\section{Closed--open excision and the affine line}\label{sec:excision}

Nisnevich excision and elementary blowup excision hold in \(\MS\).
They allow \(1+t\varepsilon\) in the example of
Section~\ref{sec:elementary}, whose values at \(0\) and \(1\)
differ by the determinant test. We ask instead when the
Borel--Moore theory of a closed subscheme computes the fiber
of restriction to its open complement.

Let \(p:X\to S\) be separated and classically locally of finite
type, \(i:Z\hookrightarrow X\) a closed immersion and
\(j:U\hookrightarrow X\) its quasi-compact open complement.
Write \(\operatorname{map}\) for a mapping spectrum and set
\[
 B_E(X/S;n)=\operatorname{map}_{\MS(S)}(p_!\one_X,E(n)),
 \qquad
 \delta_i:\operatorname{cofib}(j_!\one_U\to\one_X)
                        \longrightarrow i_*\one_Z .
\]
The pullback unit defines \(\delta_i\) since \(j^*i_*=0\).
This specifies the comparison with supports. Defining supports
as a fiber alone would impose no condition on \(E\).

\begin{theorem}[Excision criterion]\label{thm:excision}
For any \(E\in\MS(S)\) the following are equivalent.
\begin{enumerate}
\item \(E\) is \(\A^1\)-invariant in all Tate twists.
\item For every \(p,i,j\) as above and \(n\in\Z\), the canonical
sequence
\[
 B_E(Z/S;n)\longrightarrow B_E(X/S;n)
                 \longrightarrow B_E(U/S;n)
\]
is a fiber sequence.
\item The same holds for the zero sections \(Y\hookrightarrow
\A^1_Y\) over smooth separated \(Y/S\).
\end{enumerate}
Thus localization at the maps \(p_!\delta_i\) and their Tate
twists gives \(\mathrm{SH}(S)\). No quasi-smoothness of the
closed immersion is required.
\end{theorem}

\begin{proof}
Write \(L_X\dashv R_X\) as in Section~\ref{sec:orient}.
Let \(M_X(V)\) denote the suspension spectrum of \(V_+\)
over \(X\), and put
\[
 C_X=\operatorname{cofib}(M_X(\A^1_X)\to\one_X)=p^*C_S.
\]
The kernel of \(L_X\) is generated as a localizing subcategory by
\(C_X\otimes A\) for Tate twists \(A\) of smooth generators.
These are the cofibers of the defining affine-line projections.
Condition (2) says precisely that mapping \(p_!\delta_i\) into
each \(E(n)\) gives an equivalence, since \(i_!=i_*\).

\emph{Proper direct image.}
The functor \(p_!\) preserves affine-line equivalences. Indeed
it preserves colimits and sends \(C_X\otimes A\) to
\(C_S\otimes p_!A\) by projection \cite[Cor.~4.30]{Zhang}.
For proper \(p\) this applies to \(p_*\) by
\cite[Prop.~4.32]{Zhang}. Moreover \(p_*\) always preserves
local objects, since \(L_Xp^*\simeq p^*_{\mathrm{SH}}L_S\)
gives \(p_*R_X\simeq R_Sp_*^{\mathrm{SH}}\) by adjunction.
Consequently for proper \(p\) the canonical mate
\begin{equation}\label{eq:properlocal}
 L_Sp_*A\longrightarrow p_*^{\mathrm{SH}}L_XA
\end{equation}
is invertible. Indeed it is obtained by applying \(L_Sp_*\)
to \(A\to R_XL_XA\) and using the preceding adjunction.
Its pullback adjoint is the localized counit, so it carries
the pullback unit to the pullback unit.

Apply \eqref{eq:properlocal} to \(i\). For \(j\), localization
commutes with \(j_!=j_\sh\) since open extension sends smooth
generators and their affine-line projections to the corresponding
ones over \(X\). This is the left adjoint comparison, so it
preserves the open counit. Thus \(L_X\delta_i\) is the closed--open
localization map in \(\mathrm{SH}(X)\), an equivalence by
\cite[Th.~A.1(v)]{KhanBM}. The nullhomotopy is fixed by
\(j^*i_*=0\). Hence \(L_S p_!\delta_i\) is invertible.
This proves (1) implies (2), and (2) implies (3).

\Needspace{16\baselineskip}
\emph{The zero section.}
For \(q:\A^1_Y\to Y\) and \(i=0\) we claim
\begin{equation}\label{eq:linefiber}
                  \fib(q_\sh\delta_0)\simeq C_Y .
\end{equation}
Write \(M(V,W)=\operatorname{cofib}(M_Y(W)\to M_Y(V))\).
For \(P=\PP^1_Y\), consider the factorization
\[
 M(P,\infty_Y)\xrightarrow{u}M(P,P-0_Y)
 \simeq M(\A^1_Y,\mathbb G_{m,Y})
           \xrightarrow{q_\sh\delta_0}q_\sh i_*\one_Y ,
\]
where the middle equivalence is Zariski excision. Both the
unit and its zero restriction off the section agree on the
affine chart with their compactified versions. The composite
is therefore \(\Theta_{\cO_Y}\), an equivalence by
\cite[Rem.~4.37 and Prop.~4.38]{Zhang}. This splits
\(q_\sh\delta_0\), identifying its fiber with \(\operatorname{cofib}(u)\).
Taking cofibers with common middle term \(M_Y(P)\) gives
\[
 \operatorname{cofib}(u)\simeq
 \Sigma\operatorname{cofib}\bigl(\one_Y\to M_Y(P-0_Y)\bigr)
 \simeq C_Y .
\]
The last map uses the reciprocal coordinate, in which \(\infty_Y\)
is the zero section, split by the projection. Compare
\cite[Rem.~2.5]{AHI}.

For \(p=yq\) with \(y:Y\to S\) smooth separated, smooth purity
\(q_!=q_\sh(-)\tw{-1}\) and projection give
\(\fib(p_!\delta_0)\simeq C_S\otimes y_!\one_Y\tw{-1}\).
Where \(T_y\) is trivial of rank \(d\),
\(y_!\one_Y\simeq M_S(Y)\tw{-d}\). Such charts generate with
their Tate twists by Zariski descent. Thus (3) makes \(E\)
right orthogonal to generators of \(\ker L_S\), proving (1).
\end{proof}

\point{An objectwise test for rings}
For a unital ring \(E\) in \(\mathrm h\MS(S)\), exactness of
the closed--open triangle at zero for \(q^*E\) on \(\A^1_S\)
already suffices. It inverts \(\delta_0\otimes q^*E\), so
\(C_S\otimes E=0\) by projection and \eqref{eq:linefiber}.
Every map \(C_S\otimes A\to E\) then factors through
\(E\otimes C_S\otimes A=0\) by the unit and multiplication.

\Needspace{10\baselineskip}
\begin{corollary}[Comparison of Borel--Moore modules]\label{cor:bmcompare}
For every separated, classically locally finite type \(p:X\to S\)
there are equivalences of functors
\[
 L_S p_!^{\MS}\simeq p_!^{\mathrm{SH}}L_X,\qquad
 p^!_{\MS}R_S\simeq R_Xp^!_{\mathrm{SH}} .
\]
In particular, for an \(\A^1\)-local ring \(E\) over \(S\),
the two \(E_X\)-modules in Section~\ref{sec:orient} agree.
For proper maps the comparison is canonical and respects composition.
\end{corollary}
\begin{proof}
For proper maps use \eqref{eq:properlocal} under \(p_!\simeq p_*\)
in both theories \cite[Prop.~4.32]{Zhang}, \cite[Th.~A.1(iv)]{KhanBM}.
These mates compose by adjunction. Open immersions were treated above.

For general \(p\), the truncation \(t:X_0\hookrightarrow X\)
has empty complement. Thus \(A\to t_*t^*A\) is an affine-line
equivalence by \(L_X\delta_t\) and projection. Choose a Nagata
compactification of \(X_0\to S_0\) \cite[Th.~4.1]{Conrad}.
Composing with \(S_0\to S\) gives \(pt=bj\) with \(j\) open
and \(b\) proper. Hence
\[
 \begin{aligned}
 L_Sp_!A &\simeq L_Sp_!t_*t^*A
          \simeq L_S b_*j_!t^*A\\
         &\simeq b_*^{\mathrm{SH}}j_!^{\mathrm{SH}}
                    t^*_{\mathrm{SH}} L_X A
          \simeq p_!^{\mathrm{SH}} L_X A .
 \end{aligned}
\]
Here \(p_!\) preserves affine-line equivalences and
\(t_*t^*\simeq\id\) in \(\mathrm{SH}\) \cite[Th.~A.1(v)]{KhanBM}.

All comparisons respect projection. Under pullback adjunction
both routes for the proper mate tensor the counit with the
pulled-back factor. The dual unit calculation handles open
extension, and projection identifies the truncation unit with
\(\delta_t\otimes A\). Taking right adjoints gives the second
equivalence with the action of Proposition~\ref{prop:module}.
\end{proof}

Over a field \(k\), \(\kk_k\) is local \cite[Rem.~9.12]{AHI}.
For \(X\) separated and classically of finite type over \(k\),
truncation invariance and \cite[Cor.~3.3.7]{JinG} thus give
\(\kk^{\rm BM}_{m,n}(X/k)\simeq G_{m-2n}(X_0)\) without
assuming locality of \(\kk_X\).

\clearpage
\section{Comparison with Khan after excision}\label{sec:khan}

Let \(L\) be the localization of Theorem~\ref{thm:excision}.
We use the derived six operations of \cite[Appendix~A]{KhanBM}.
Write \(\kappa_f\) in this section for Khan's \emph{sphere class}
\cite[Constructions 3.1, 3.4 and 3.6]{KhanBM}, in adjoint form
\[
           \kappa_f:f_!\Th(T_f)\longrightarrow\one_Y .
\]
The twist denoted by \(L_{X/Y}\) there is our geometric
\(\Th(T_f)\). For proper \(f\), let \(\ell_f\) mean
applying \(L_Y\) to a representing map and identifying its source
by the proper mate \eqref{eq:properlocal}.

\begin{theorem}[Thom-twisted comparison]\label{thm:khancompare}
For every proper quasi-smooth \(f:X\to Y\) of derived schemes,
\begin{equation}\label{eq:khanS}
 \boxed{\quad\ell_f(\Tr_f)=\kappa_f
           \quad\text{in }[f_!\Th(T_f),\one_Y]_{\mathrm{SH}(Y)} .\quad}
\end{equation}
In particular, for oriented \(E\) as in Theorem~\ref{thm:change},
\(\bar E=L_SE\) and \(d=\rk T_f\),
\begin{equation}\label{eq:khanequality}
 \ell_f(\eta_f^E)=[X/Y]^{\rm Khan}_{\bar E}
       \qquad\text{in }\bar E^{\rm BM}_{2d,d}(X/Y).
\end{equation}
The resulting cohomological pushforward and virtual pullback
on Borel--Moore homology agree with Khan's.
\end{theorem}

We deform the finite diagram of Theorem~\ref{thm:proper}.
At zero its two augmentations come from flags of subbundles
with a common subflag. We compare them there, then use
localization on the line over \(Y\) to recover the trace at \(1\).

In \(\mathrm{SH}\) set \(a_\act C=a_!(\Th(T_a)\otimes C)\)
in the order of \eqref{eq:compose}. For quasi-smooth closed
immersions use the localized system of Proposition~\ref{prop:system}.
Indeed \eqref{eq:properlocal} respects composition, projection
and base change, since the pullback adjoints are the same
localized counit on pasted squares. Localization preserves
smooth \(\sharp\) on generators. The Thom comparison with
\cite[Th.~A.1(vii)]{KhanBM} is \(L\Theta\) of
Lemma~\ref{lem:section} on bundles, with our dual convention.
It extends monoidally to perfect complexes by group completion
on affines and descent of the target \cite[\S7]{CF}.

\subsection*{Purity on flags of subbundles}

For a smooth map \(v:V\to U\) from a derived Artin stack to a derived scheme set
\(D_V=v^!\one_U\simeq\Th(T_v)\). For \(a:V\to W\) over \(U\)
with \(v=wa\) and \(w\) smooth, transitivity and projection give
\begin{equation}\label{eq:pairpure}
 D_V\simeq a^*D_W\otimes\Th(T_a),\qquad
 D_W\otimes a_\act C\simeq a_!(D_V\otimes C).
\end{equation}
Define \(P^U_a:a_\act\one\to\one\) by the counit
\(a_!D_V\simeq a_!a^!D_W\to D_W\) under this identification.
We will use this for the last arrow at zero.

\begin{lemma}[Flags of subbundles]\label{lem:purityflags}
On flags \(V_0\subset\cdots\subset V_n\) of vector subbundles
over a derived scheme \(U\) there is a path from the localized
closed system to \(P^U\), compatible with every subflag, change of base
and inverse image along a linear surjection of ambient bundles.
The first bundle \(V_0\) is arbitrary.
\end{lemma}

\begin{proof}
\emph{The counit system.}
Tensoring each vertex by \(D_V\) changes every transport to
\(a_!\) by \eqref{eq:pairpure}, compatibly on subintervals
by the cotangent filtration. The identifications \(D_V\simeq a^!D_W\)
come from exceptional pullback of the single object \(\one_U\).
Taking mates gives all the composition homotopies for \(P^U\).

For \(U'\to U\), exchange for \(a\) pasted with exchange for
\(w\) gives exchange for \(v\). Since \(v,w\) are smooth, this
gives compatibility on \(D_W\). For a cartesian square over
\(U\) from \(a':V'\to W'\) to \(a:V\to W\) with smooth
vertical maps \(l,r\), the chart formula
\cite[(A.6) and the next sentence, Th.~A.13 and Cor.~A.15]{KhanBM}
identifies \(D_{V'}\simeq(a')^!D_{W'}\) with
\[
 l^*a^!D_W\otimes\Th(T_l)
       \simeq (a')^!\big(r^*D_W\otimes\Th(T_r)\big).
\]
Move the invertible twist through \((a')^!\) and cancel it
using \(T_l=(a')^*T_r\). This gives smooth exchange. For a
tower the whole vertical cotangent filtration pulls back,
so cancellation respects every subinterval. Taking mates
gives the required compatibility, both for linear surjections
and for smooth charts of the stack at zero.

\emph{Reduction to split flags.}
Let \(D=\Delta_{\rm inj}^{\rm op}\) on nonempty ordinals.
Allow repeated bundles. In \(\mathcal V_n\) an arrow \(\sigma\to\sigma'\) of flags
over \(U,U'\) consists of \(U'\to U\) and a linear surjection
\(V_n'\to V_n|_{U'}\) pulling each \(V_i\) back to \(V_i'\).
Let \(j:\mathcal S_n\to\mathcal V_n\) forget a splitting
\(V_i=C\oplus K_1\oplus\cdots\oplus K_i\). In \(\mathcal S_n\)
use block maps, surjective on \(C\) and invertible on each \(K_i\).
For a face, absorb the initial blocks into \(C\), sum the
intervening blocks and discard the final ones. Thus \(j\)
commutes with every face.

For \(\alpha:[n]\to[m]\) in \(D\) put
\(H_\alpha(\sigma)=\mathcal L(\sigma|_\alpha)\), the lift space
of the selected subflag with fixed unit vertices
(Section~\ref{sec:systems}). The space of systems is
\[
 \lim_{\big(\alpha:[n]\to[m]\big)\in\mathrm{Tw}(D)^{\rm op}}
          \ \lim_{\sigma\in\mathcal V_n} H_\alpha(\sigma).
\]
Indeed \cite[Th.~7.4, p.~1245]{GHN} presents the total flag
category as the colimit over \(\mathrm{Tw}(D)\) of
\(\mathcal V_n\times D_{[m]/}\), with
\((\sigma,\beta)\mapsto\sigma|_{\beta\alpha}\).
Functor categories turn this colimit into a limit, so a cone
amounts to compatible cones on these pieces. On each piece
\(\id_{[m]}\) is initial in the second factor.
For \(\alpha'=\gamma\alpha\delta\) the transition takes
\(x\) to \(\sigma'\mapsto x(\sigma'|_\delta)|_\gamma\).
Restriction along \(j\) therefore compares the outer diagrams.
It suffices to prove equivalence for each inner limit.

Fix \(n\). The functor \(j\) has a left adjoint \(s\).
Put \(Q_i=V_i/V_{i-1}\) and form the fiber product over \(U\)
\[
 S_\sigma=\prod_{i=1}^n\operatorname{Spl}_U(V_i\twoheadrightarrow Q_i).
\]
Take \(s\sigma\) to be the split flag with blocks \(V_0,Q_1,\ldots,Q_n\)
over \(S_\sigma\). The universal splittings give
\(\sigma\to js\sigma\). Indeed, in a map \(\sigma\to j\tau\)
the ambient surjection from the last bundle of \(\tau\) induces
isomorphisms on the successive quotients. Its restrictions to
the positive blocks of \(\tau\) thus give splittings over the
base of \(\tau\). Together with the map on first bundles
and the quotient isomorphisms this is precisely a block map
\(s\sigma\to\tau\). The constructions are inverse on mapping
spaces by the universal property of direct sums.

Each factor is a Zariski locally trivial torsor under
\(\underline{\mathrm{Hom}}(Q_i,V_{i-1})\). Thus pullback along
\(S_\sigma\to U\) is fully faithful in \(\mathrm{SH}\) after any
base change by descent and \cite[Th.~A.1(vi)]{KhanBM}. It commutes
with transport by base change. Hence
\(H_\alpha\to H_\alpha js\) is an equivalence. Indeed on a
single simplex restriction to the spine identifies lifts with
the product of the consecutive edge mapping spaces, the empty
product for a singleton. Thus in
\[
 \lim_{\mathcal V_n}H_\alpha\longrightarrow
 \lim_{\mathcal S_n}H_\alpha j\xrightarrow{s^*}
 \lim_{\mathcal V_n}H_\alpha js
\]
the composite is an equivalence by naturality in the unit,
and \(s^*\) is one since a left adjoint is initial.
This proves the assertion on systems and hence on paths.
Only \(j\) needs to commute with faces.

\emph{The split comparison.}
For the zero section \(e\) of \(q:V\to U\) the normalization
of \cite[Th.~A.1(vii) and Ex.~A.14]{KhanBM} is
\[
 \Th(V)\xrightarrow{L\Theta_V}q_\sh e_*\one\simeq e^*q^!\one_U .
\]
Indeed \(q_\sh=q_!(D_V\otimes-)\) and \(qe=\id\).
The counit for \(qe\) is the identity, so the smooth adjunct
of \(P^U_e\) after moving the twist is \((L\Theta_V)^{-1}\).
This is the switch in Proposition~\ref{prop:system}.
For the classical zero-section formula see also
\cite[Ex.~3.2.18]{DJK}.

By Lemma~\ref{lem:section} and the product formula for counits,
this identification is monoidal. Both lifts are therefore the
product of the identity on \(C\) and the switches in the order
of \eqref{eq:compose}. Its faces are the three block operations
above, also for singletons. Substitution respects nested faces
and base change respects surjections on \(C\). The resulting
split path lifts by the equivalence just proved.
\end{proof}

\Needspace{16\baselineskip}
\begin{lemma}[Two cones for one arrow]\label{lem:exceptionalgraphs}
Let \(a:P\to B\) be quasi-smooth from a scheme to a derived
Artin stack. Index the intersections \(j_I:T_I\hookrightarrow P\)
of a finite open cover by nonempty subsets in reverse inclusion
order, forming the poset \(\pq\). Suppose given a diagram
over \(\pq\)
\[
\begin{tikzcd}[column sep=3em,row sep=1.4em]
 T_I\arrow[r,hook,"e_I"]\arrow[dr,swap,"d_I"]
   \arrow[rr,bend left=25,"j_I"]&
 H_I=P\times_B C_I\arrow[r,"q_I"]\arrow[d,"a_I"]&P\arrow[d,"a"]\\
 &C_I\arrow[r,"p_I"]&B .
\end{tikzcd}
\]
Assume \(C_I,H_I\) are schemes, \(p_I\) is smooth, \(q_I\)
and the transitions \(C_J\to C_I\) are smooth separated, and
\(d_I,e_I\) are quasi-smooth closed immersions. This diagram
defines a trace \(t(a):a_\act\one\to\one\), compatible
with base changes preserving the hypotheses. For the charts
of a proper scheme map in Theorem~\ref{thm:proper} it is
\(\ell_a(\Tr_a)\).
\end{lemma}

\begin{proof}
On the slice \(\pq_{J/}\) use the common diagram
\begin{equation}\label{eq:sharedslice}
 W_{JI}=C_J\times_{C_I}T_I\simeq H_J\times_{H_I}T_I
                    \qquad(J\supseteq I).
\end{equation}
Adjoin either \(H_J\) or \(C_J\) as terminal vertex.
The arrows are quasi-smooth closed immersions by
\eqref{eq:common}, since the ambient transitions are smooth
separated and \(T_J\to T_I\) is open. Apply the localized
closed system and transport as in Lemma~\ref{lem:chartdiagram}
to obtain
\begin{equation}\label{eq:exceptionalcones}
 a_\act\one_P\xleftarrow{a_\act\alpha^P}
 a_\act Q^P\simeq Q^B\xrightarrow{\alpha^B}\one_B,\qquad
 Q^P_I=q_{I\sh}(e_I)_\act\one,\quad
 Q^B_I=p_{I\sh}(d_I)_\act\one .
\end{equation}
Indeed deleting the terminal vertices gives the same lift,
and transport to \(C_J\) factors through \(H_J\) by
\eqref{eq:compose}. The proof of Lemma~\ref{lem:chartdiagram}
works here with exceptional base change and the invertible mate
\[
 r_\sh(a_J)_!\iso(a_I)_!\bar r_\sh ,
 \qquad r:C_J\to C_I,\quad \bar r:H_J\to H_I .
\]
This is left adjoint to smooth exchange
\cite[Cor.~A.15]{KhanBM}, also for \(p_J,q_J\) at the last
step. Projection moves the twist across. These mates paste
and commute with base change. For proper scheme maps they
agree with the localized mates by \eqref{eq:properlocal}.

Lemma~\ref{lem:open} identifies \(Q^P_I\) over the unit with
\(j_{I\sh}\one\). For \(J\supseteq I\), mapping \(Q^P_J\) into the open
counit for \(I\) gives an equivalence by open adjunction.
Taking the end as in Theorem~\ref{thm:proper} identifies the
whole cone with the open cone. Thus \(\colim\alpha^P\) is
invertible by descent.
Take colimits in \eqref{eq:exceptionalcones} and invert the
left arrow to obtain \(t(a)\).
\end{proof}

\point{Comparing the two cones}
Let \(\rho:a_\act\one_P\to\one_B\). To show \(t(a)=\rho\),
it suffices to lift, compatibly under slice restriction,
\[
 \pq_{J/}\star[1]\colon\qquad
       (W_{JI})_I\longrightarrow H_J\xrightarrow{a_J} C_J
\]
with last edge \(p_J^*\rho\) under base change. Require a
\emph{single} identification of the two restrictions with the
given pair of lifts, in their fiber product over the lift
space of \eqref{eq:sharedslice}.

Indeed each face selects a subchain and a subset of the two
last vertices, with at least one vertex retained in total.
After transport to \(C_J\), keeping neither gives the common
source, keeping just \(H_J\) or just \(C_J\) gives respectively
the transported first cone or the second cone, and keeping both
compares them. This includes the empty subchain and is preserved
under further selection. Thus \eqref{eq:sections} and smooth
adjunction give a triangle of diagrams
\[
\begin{tikzcd}[column sep=3em,row sep=1.8em]
 a_\act Q^P\simeq Q^B\arrow[r,"a_\act\alpha^P"]
       \arrow[dr,swap,"\alpha^B"]&
 a_\act\one_P\arrow[d,"\rho"]\\
 &\one_B .
\end{tikzcd}
\]
Indeed the mate above identifies the counit on
\(p_{J\sh}p_J^*a_\act\one_P\) with \(a_\act\) applied to
the counit on \(q_{J\sh}\one_{H_J}\). Take colimits.

\subsection*{Deforming a finite diagram of charts}

\begin{proof}[Proof of Theorem~\ref{thm:khancompare}]
Let \(D=D_{X/Y}\) and \(N=\mathbb V_X(L_{X/Y}[-1])\)
with smooth projection \(\pi:N\to X\). Normal deformation
gives cartesian squares
\begin{equation}\label{eq:deformends}
\begin{tikzcd}[column sep=3em,row sep=1.6em]
 X\arrow[r,"0"]\arrow[d,swap,"z"]&
 X\times\A^1\arrow[d,"s"]&
 X\arrow[l,swap,"1"]\arrow[d,"f"]\\
 N\arrow[r]\arrow[d,swap,"f\pi"]&D\arrow[d,"h"] & Y\arrow[l]\arrow[d,equal]\\
 Y\arrow[r,"0"]&Y\times\A^1&Y\arrow[l,swap,"1"]
\end{tikzcd}
\end{equation}
where \(z\) is the zero section, \(hs=f\times\id\) and both
\(s,h\) are quasi-smooth \cite[Th.~1.3]{KhanBM},
\cite[(3.15)--(3.16)]{HKR}. See also \cite[(6.6)]{Khan}
and, for classical lci morphisms, \cite[Th.~2, (1.1)--(1.2)]{KhanEt}.

\emph{The charts.}
For the embeddings \(U_I\hookrightarrow M_I\) of
Theorem~\ref{thm:proper} set
\[
 T_I=U_I\times\A^1,\qquad C_I=D_{U_I/M_I},\qquad
 H_I=(X\times\A^1)\times_D C_I
             \simeq D_{U_I/(X\times_Y M_I)} .
\]
The last equivalence follows by pulling back the arrow
\(U_I\to M_I\) along \(\id_X\to f\)
and using \cite[Cor.~3.11]{HKR}. Thus \(d_I,e_I\) deform
the embedding and its graph. Both are quasi-smooth closed
immersions by \cite[Th.~4.1.13(ii) and Rem.~4.1.14]{KR}.
The deformation spaces are affine over the respective ambient
schemes times \(\A^1\) by \cite[Th.~3.19]{HKR}, so \(q_I\)
and \(C_J\to C_I\) are separated. The maps \(C_I\to D\)
and \(C_J\to C_I\) are smooth by \cite[Rem.~3.27]{HKR}
applied to the smooth maps on sources and targets. Thus
Lemma~\ref{lem:exceptionalgraphs} gives \(t(s)\) with
\(t(s)|_1=\ell_f(\Tr_f)\).

\emph{The two ambient vertices at zero.}
Write \(A_I=H_I|_0,\ B_I=C_I|_0\). We have
\[
 B_I=N_{U_I/M_I},\qquad
 A_I=X\times_N B_I\simeq N_{U_I/(X\times_Y M_I)}
                    \simeq T_{M_I/Y}|_{U_I},
\]
since the graph over \(U_I\) is a section of a smooth map.
The embeddings become zero sections. The last arrow
\(a_I:A_I\to B_I\) presents \(N|_{U_I}=[B_I/A_I]\)
\cite[Def.~1.1]{KhanBM}. It need not be a closed immersion.

For \(J\supseteq I\), the tangent and normal sequences of
\(M_J\to M_I\) give linear surjections over \(U_J\).
By \eqref{eq:sharedslice} and functoriality of the normal bundle
\cite[Prop.~3.16 and Ex.~3.17]{HKR} their kernels agree,
\[
 K_{JI}=\ker(A_J\to A_I|_{U_J})
      \xrightarrow[\sim]{a_J}\ker(B_J\to B_I|_{U_J})
      \simeq T_{M_J/M_I}|_{U_J}.
\]
For a chain \(J\supseteq I_0\supsetneq\cdots\supsetneq I_m\)
the diagram in the cone comparison is therefore
\[
 K_{JI_0}\subset\cdots\subset K_{JI_m}
                \lhook\joinrel\longrightarrow A_J
                  \xrightarrow{a_J} B_J .
\]
All vertices are smooth over \(X\), so \(P^X\) lifts the
whole diagram. It restricts over \(U_J\) to \(P^{U_J}\)
since open exceptional pullback is restriction. Deleting
either ambient vertex leaves a flag of subbundles. Restrict
the \emph{same path of systems} from Lemma~\ref{lem:purityflags}
to these two flags. Naturality for the isomorphism of kernel
flags induced by \(a_J\) identifies their restricted paths,
including the endpoint identifications. This is exactly the
homotopy required in the fiber product.

For \(L\supseteq J\), base change along \(B_L\to B_J\)
takes \(A_J\) to \(A_L\) and
\[
 B_L\times_{B_J}K_{JI}\simeq
 B_L\times_{B_I}U_I=K_{LI}
\]
by \eqref{eq:sharedslice}. Thus \(K_{JJ}=0\) can pull back
to a nonzero \(K_{LJ}\), explaining the arbitrary first bundle.
Pasting gives the same formula on every retained index,
even after deleting the first vertex.

\emph{The last edge.}
Set \(\rho=P^X_z\). In the cartesian square over \(u:B_J\to N\)
the map \(w:A_J\to X\) satisfies \(T_w=a_J^*T_u\).
The smooth exchange calculation of Lemma~\ref{lem:purityflags}
therefore gives \(P^X_{a_J}=u^*\rho\) coherently in \(J\).
The cone comparison proves the first equality in
\begin{equation}\label{eq:zeroagree}
                   t(s)|_0=P^X_z=\kappa_z .
\end{equation}
For the second, compose on the right with the smooth class of
\(\pi\). This identifies twisted classes for \(z\) with
endomorphisms of \(\one_X\), since on adjoints it tensors by
\(z^*\Th(T_\pi)\) and uses \(z^!\pi^!\one_X\simeq\one_X\).
Both images are the identity, for \(P^X_z\) by definition
and for \(\kappa_z\) by \(\pi z=\id\) and
\cite[Def.~2.21, Constr.~3.6 and Th.~3.12]{KhanBM}.
This is the only composition of Khan's classes used here.

\emph{The twist on the line.}
Write \(p_W:W\times\A^1\to W\). We claim \(L_s\simeq p_X^*L_f\).
Test on an affine \(b:T\to X\times\A^1\), with derived zero
fiber \(i:T_0\to T\). A point of \(D\) over \(T\) is a map
to \(Y\times\A^1\) together with a lift to \(X\) over \(T_0\)
\cite[Cor.~3.10(ii)]{HKR}. Base change to zero takes a split
square-zero extension by \(M\) to one by \(i^*M\). Thus a
derivation over \(D\) is a derivation over \(Y\times\A^1\)
with a specified nullhomotopy on \(T_0\). Its space is
\[
 \Map_{\mathrm{QCoh}(T)}
    \big(b^*p_X^*L_f,\fib(M\to i_*i^*M)\big).
\]
The fiber is naturally \(M\) by the triangle
\(M\xrightarrow{t}M\to i_*i^*M\), even for a zero divisor.
Testing on connective \(M\) suffices since
\(j_I^*L_s=e_I^*L_{H_I/C_I}\) is connective on each \(T_I\).
For \(F=s_!\Th(T_s)\) this gives
\begin{equation}\label{eq:deftangent}
         h_!F\simeq(f\times\id)_!p_X^*\Th(T_f)
                 \simeq p_Y^*(f_!\Th(T_f)).
\end{equation}

\emph{Detection after exceptional image.}
Let \(i_Y,j_Y\) be zero and its open complement over \(Y\).
For \(G=h_!\one_D\) we have \(j_Y^*G\simeq\one\), since
\(h\) is the identity off zero. Thus
\[
       \fib\big((p_Y)_*G\to i_Y^*G\big)
           \simeq(p_Y)_*(j_Y)_!\one\simeq0 .
\]
The first equivalence is localization. For the second apply
localization to \(\one\) and use that
\((p_Y)_*\one\to i_Y^*\one\) inverts the homotopy invariance unit
\cite[Th.~A.1(v)--(vi)]{KhanBM}. With \(v=f\pi\), base
change gives the square
\begin{equation}\label{eq:spcompare}
\begin{tikzcd}[column sep=3em,row sep=1.8em]
 \Map_D(F,\one_D)\arrow[r,"h_!"]\arrow[d,swap,"0^*"]&
 \Map_{Y\times\A^1}(h_!F,G)\arrow[d,"i_Y^*","\sim"']\\
 \Map_N(z_!\Th(T_z),\one_N)\arrow[r,"v_!"]&
 \Map_Y(f_!\Th(T_z),v_!\one_N).
\end{tikzcd}
\end{equation}
By \eqref{eq:deftangent} and adjunction the right arrow
is obtained by mapping \(f_!\Th(T_f)\) into the equivalence
\((p_Y)_*G\to i_Y^*G\). This uses only that the source is
pulled back, independently of its endpoint identifications.

By \cite[Th.~3.13]{KhanBM}, \(\kappa_s\) restricts to
\(\kappa_z\) and \(\kappa_f\) on the two fibers. Thus
\eqref{eq:zeroagree} and the square imply
\(h_!t(s)=h_!\kappa_s\). Restriction to \(1\), where \(h\)
is the identity, proves \eqref{eq:khanS}. Projection and
the Thom isomorphism in \eqref{eq:biveta}
give \eqref{eq:khanequality}, hence both operations by linear
extension and bivariant multiplication.
\end{proof}

\begin{corollary}[Homological Chern character]\label{cor:khanch}
Over a field \(k\) let \(X,Y\) be separated and of finite type,
and \(f:X\to Y\) proper quasi-smooth. For the Borel--Moore
Chern character \(\tau\) and any \(b\in G_m(Y_0)\) one has
\[
    \tau_X(f^! b)=\td(T_f)\cap f^!\tau_Y(b).
\]
Here the left pullback is the virtual \(G\)-theory operation
for \(f\), transported to the classical truncations. In degree
zero the character agrees with Baum--Fulton--MacPherson on
classical quasi-projective schemes. For \(X\) quasi-smooth over
\(k\) with proper structure map,
\[
       \tau_X(\cO_X^{\rm vir})=\td(T_X)\cap[X]^{\rm vir}.
\]
\end{corollary}
\begin{proof}
Localize \eqref{eq:bivmain} for the character of
Corollary~\ref{thm:kgrr}. Over \(k\) the spectra are already local
\cite[Rems.~9.12 and 9.20]{AHI}. Hence \eqref{eq:ch} gives
the usual Bott-normalized character from \(\mathrm{KGL}\)
to periodic rational motivic cohomology.
Use Theorem~\ref{thm:khancompare} and multiply by any
Borel--Moore class as in \eqref{eq:bmpull}. Identify Borel--Moore \(\mathrm{KGL}\) with
\(G\)-theory by \cite[Cor.~3.3.7]{JinG} and
\cite[Ex.~2.13 and \S3.5, before (3.27)]{KhanBM}.
For the normal stack \(\pi:N_{X/Y}\to X\), the operation
\((\pi^*)^{-1}\mathrm{sp}_{X/Y}\) agrees with derived pullback
on \(G\)-theory by \cite[Prop.~6.8]{Khan}.
In degree zero use \cite[Ch.~III, \S2]{BFM} as in
\cite[after (3.27)]{KhanBM}. For the structure map apply the
formula to \(1\) and use d\'evissage as in \eqref{eq:bmcartan},
recovering \cite[Th.~6.12 and Rem.~6.13]{Khan}.
\end{proof}

\end{document}